\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage{fvextra}
\usepackage[
  colorlinks=true,
  linkcolor=magenta,
  citecolor=cyan,
  urlcolor=magenta,
  pdftitle={The PI=WI conjecture for connected complex reductive groups},
  pdfauthor={Pharos project piwi-reductive}
]{hyperref}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                
\newtheorem{corollary}[theorem]{Corollary}        

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}      
\newtheorem{example}[theorem]{Example}            
\newtheorem{construction}[theorem]{Construction}  
\newtheorem{setup}[theorem]{Set-up}               

\theoremstyle{remark}

\title{The \(\mathrm{PI}=\mathrm{WI}\) conjecture for connected complex reductive groups}
\author{Haoshuo Fu}
\date{22 November 2026}

\providecommand{\QQ}{\mathbb Q} 
\providecommand{\CC}{\mathbb C} 
\providecommand{\IH}{\mathrm{IH}} 
\providecommand{\IC}{\mathrm{IC}} 
\providecommand{\Dol}{M_{\mathrm{Dol}}} 
\providecommand{\Bet}{M_{\mathrm B}} 
\providecommand{\Hit}{\mathcal A_G} 
\providecommand{\Gr}{\operatorname{Gr}} 
\providecommand{\ptau}{{}^{\mathrm p}\!\tau} 
\providecommand{\Weyl}{\mathcal W} 
\providecommand{\Borel}{B_+} 
\providecommand{\Lie}{\operatorname{Lie}} 
\providecommand{\adrep}{\mathrm{ad}} 
\providecommand{\ch}{\operatorname{ch}} 
\providecommand{\pr}{\operatorname{pr}} 
\providecommand{\Pic}{\operatorname{Pic}} 
\providecommand{\id}{\mathrm{id}} 
\providecommand{\Hom}{\operatorname{Hom}} 
\providecommand{\im}{\operatorname{im}} 
\providecommand{\MHM}{\operatorname{MHM}} 

\begin{document}
\maketitle

\begin{abstract}
The nonabelian Hodge homeomorphism compares the coarse moduli of
polystable Higgs bundles on a smooth projective complex curve with its
character variety. For every connected complex reductive structure group
and every flat topological component, we prove that the normalized
perverse Leray filtration of the Hitchin map on rational intersection
cohomology agrees, in every degree, with the even and the adjacent odd
steps of the Betti weight filtration. In higher genus a coroot
translation on a moving full-flag family produces one lowering operator
for both filtrations on the scalar intersection-complex summand.
The main result of this paper was obtained using the Pharos system.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:01-introduction}

Let $C$ be a smooth projective connected complex curve and $G$ a connected
complex reductive group. A semisimple representation of $\pi_1(C)$ in $G$
determines, through its harmonic metric, a polystable $G$-Higgs bundle.
In each flat topological type this correspondence gives a homeomorphism
$\Psi:\Dol\longrightarrow\Bet$, where $\Bet$ is the corresponding component
of $\Hom(\pi_1(C),G)/\!/G$ \cite{simpson1994}.
Its two algebraic structures give different ways to filter rational intersection
cohomology. On $\Dol$ the perverse Leray filtration $P$ records the perverse
truncations of the direct image of the intersection complex under the Hitchin
map $h:\Dol\to\Hit$. On $\Bet$ the filtration $W$ is the weight filtration of
the algebraic mixed Hodge structure. The question is whether the harmonic
homeomorphism identifies the subspaces singled out by these constructions.

De Cataldo, Hausel and Migliorini established the comparison for the smooth
twisted rank-two moduli \cite{decataldo2010}. For general linear groups,
Maulik and Shen proved the coprime-degree theorem by controlling the
perversities of tautological classes. Hausel, Mellit, Minets and Schiffmann
obtained it from Hecke operators \cite{maulik2024,hausel2022}.
Felisetti and Mauri proved the intersection-cohomology comparison for the
untwisted general and special linear moduli that admit a symplectic resolution,
including genus two in rank two \cite{felisetti2022}. The geometric
formulation of Mauri, Mazzon and Stevenson makes both weight cutoffs
explicit \cite{mauri2018}. The decomposition of the general linear Hitchin
complex on the reduced spectral locus is known in arbitrary degree
\cite{mauri2022}. For elliptic curves the residual-torus descriptions in
\cite{franco2019} and the comparison on the neutral component in
\cite{bolognese2026} describe how the Weyl group enters.

A fixed-determinant manuscript uses a moving flag to construct a common
lowering operator in smooth, coprime degree and composite matrix rank
\cite{openai2026}. In a singular component, ordinary cup product still acts
on intersection cohomology, but extracting this cohomology from a flagged
space requires an intersection-complex summand. Its inclusion and projection
must be compared at both endpoints of the Hodge family. For groups with
several root lengths one must also determine the effect of a coroot
translation on the surface class.

We prove the comparison for the untwisted coarse spaces in every flat
topological type. If $n=\dim\Dol$, the normalization on that component uses
the Hitchin defect $d_h=\dim(\Dol\times_{\Hit}\Dol)-n$ and truncates
$Rh_*\IC_{\Dol}$ at perverse degree $k-d_h$.

\begin{theorem}\label{thm:introduction-main}
Let $C$ be a smooth projective connected complex curve and let $G$ be a connected complex reductive group. In each flat topological type, for every $m,k\in\mathbb Z$,
\[
 P_k\IH^m(\Dol)=\Psi^*W_{2k}\IH^m(\Bet)
                 =\Psi^*W_{2k+1}\IH^m(\Bet).
\]
\end{theorem}

Theorem~\ref{thm:introduction-main} is Theorem~\ref{thm:main}, proved in
Section~\ref{sec:10-comparison}. The component convention already matters for
$\mathrm{PGL}_2$ on an elliptic curve. Its two flat components have dimensions
two and zero and defects one and zero. With their respective normalizations,
their degree-zero units both enter the perverse filtration at zero. The
equality of the two Betti steps in the theorem also shows that all odd
weight gradeds vanish.

In genus at least two the theorem has a formulation on a projective
compactification of the character variety. Write $\dim\Bet=2d$ and
$d_h=d$, fix an affine open immersion $j:\Bet\hookrightarrow\overline B$
with $\overline B$ projective, and let $E=\IC_{\Bet}(d)$ be the
weight-zero intersection Hodge module. Under the harmonic homeomorphism,
the degree-$m$ Hitchin step with index $k$, after the Tate twist by $d$,
is the image of
\[
 H^{m-2d}\bigl(\overline B,W_{2k-m}(j_*E)\bigr)
 \longrightarrow \IH^m(\Bet)(d).
\]
The next weight cutoff has the same image. The formula is independent of
the compactification by Corollary~\ref{cor:compactified-images}.

For the proof in higher genus we work with a simply connected simple factor
and fix the central value of the product of commutators. We introduce a
moving marked point with a full Borel flag. For generic regular puncture
monodromy, a root-group stratification reduces the weight calculation to
tori. Mellit's intersection pairing for marked surfaces
\cite{mellit2025} identifies the restriction of the symplectic class on
these tori. At the central value, full flags over the regularly stable
locus give a multiplicity-one scalar summand of a projective semismall
direct image. Its two maps compare the Higgs and Betti realizations,
including at singular points.

An integral coroot acts on the generic flagged space by changing the
logarithmic lattice. This change preserves the Hitchin coefficients and
acts on the Betti realization by monodromy of the ordered residues. We
square the logarithm of a unipotent power of the monodromy on the flagged
space, project to the scalar summand and integrate over the marking curve.
After normalization the resulting operator $f$ lowers $P$ by two and $W$
by four. With $e$ the adjoint determinant cup, integration on the full flag
computes $[[f,e],e]=-2e$. The relative and weight Lefschetz theorems then
identify both filtrations with the same sums of eigenspaces of $[e,f]$.

Sections~\ref{sec:03-cells} and~\ref{sec:04-regular-lefschetz} treat the
regular puncture. Sections~\ref{sec:05-specialization} and~\ref{sec:06-scalar}
construct the scalar summand and establish its Lefschetz and rigidity
properties. Sections~\ref{sec:07-coroot} and~\ref{sec:08-lowering}
construct the common operator. Section~\ref{sec:09-components} treats
low genus and finite central descent. Section~\ref{sec:10-comparison}
combines these results and proves the compactification formula.

\section*{Acknowledgements}

The main result of this paper was obtained using the Pharos system, an
automated mathematical reasoning system built on Rethlas~\cite{Ju+26}.
We thank Bin Dong, Guoxiong Gao, Jiedong Jiang, Shurui Liu, Zeming Sun,
and Bin Wu for developing and refining Pharos. We thank Jihao Liu,
Bohan Fang, Jingjun Han, Guchuan Li, Ruochuan Liu, Yujie Luo, Zhenfu Wang,
and Yijun Yuan for their feedback and suggestions on Pharos.
Appendix~\ref{app:ai} records how the system was used. The authors are
fully responsible for the correctness of the paper.

\section{Notation and conventions}\label{sec:02-notation}

\begin{setup}\label{setup:curve-group}
Let $C$ be a smooth projective connected complex curve of genus $g$ and let $G$ be a connected complex reductive group. In a fixed flat topological type write $\Bet$ for the corresponding component of $\Hom(\pi_1 C,G)/\!/G$, and $\Dol$ for the coarse space of polystable $G$-Higgs bundles in the matched type. We write $\Psi:\Dol\longrightarrow\Bet$ for the harmonic homeomorphism and $h:\Dol\longrightarrow\Hit$ for the Hitchin map. All cohomology has rational coefficients unless specified otherwise.
\end{setup}

For an irreducible equidimensional complex variety $X$ of dimension $n$, write $\IC_X$ for its middle-perversity intersection complex, normalized to $\QQ[n]$ on the regular locus. Put $I_X=\IC_X[-n]$, so $\IH^m(X)=H^m(X,I_X)$. For the Hitchin map on one component of dimension $n$, put $d_h=\dim(\Dol\times_{\Hit}\Dol)-n$. Our normalization is
\[
 P_k\IH^m(\Dol)=\im\!\left[
 H^{m-n}\bigl(\Hit,\ptau_{\leq k-d_h}Rh_*\IC_{\Dol}\bigr)
 \longrightarrow \IH^m(\Dol)\right].
\]
On $\IH^m(\Bet)$, $W$ denotes the increasing weight filtration of its natural mixed Hodge structure. Our Tate convention is that $\QQ(-1)$ has weight two. An isomorphism of stratified spaces induces the usual topological identification of the intersection complexes. Comparisons of filtrations in this paper use $\Psi^*$.

In the sections concerning a simple factor, $G$ is simply connected and simple, $T\subset\Borel\subset G$ is a maximal torus in a Borel subgroup, $r=\dim T$, $b=\dim(G/\Borel)$, $\Weyl=N_G(T)/T$, and $R=(g-1)\dim G$. Fix a point $p\in C$. For a central element $z\in G$ of order $n_z$, let $B_z$ be the quotient by simultaneous conjugation of the tuples in $G^{2g}$ satisfying $\prod_{i=1}^g[A_i,B_i]=z$. Let $X_z$ be its Higgs partner on the gerbe of $n_z$th roots of $\mathcal O_C(p)$, with the central inertia determined by $z$. Choose the generator by the positive peripheral-loop convention. We use the same notation for the harmonic homeomorphism and the Hitchin map on this pair. Central twists act through $H^1(C,Z(G))$. We take complex coefficients when separating individual characters. For regular semisimple $t\in T$, let $D_t\subset G^{2g}$ be the locus of tuples with commutator product $t$ and let $Y_t=D_t/\!/T$ be its ordered punctured character variety. The two-parameter notation $Y_{\lambda,u}$ below denotes a space of flagged logarithmic connections.

\section{Root-group coordinates at a regular puncture}\label{sec:03-cells}

We use the fixed pair \(T\subset\Borel\) and write \(U\) for the unipotent
radical of \(\Borel\). Let \(K(\mathbf A,\mathbf B)=\prod_{i=1}^g[A_i,B_i]\),
with \([A,B]=ABA^{-1}B^{-1}\). We compute the cohomology of \(Y_t\) by
adjoining one variable \(u\in U\). This lets us express the boundary equation
as \(K(\mathbf A,\mathbf B)u=t\) and read its torus component one simple
reflection at a time. We use the following root subgroup and Bruhat
coordinates \cite[Exp.~XXII, 5.5.1--5.5.2, 5.6.5, 5.6.8 and 5.7.3--5.7.4]{demazure1970}.

\begin{proposition}\label{prop:root-coordinates}
In a split connected reductive group, products of the root subgroups give ordered affine coordinates on a unipotent radical. Commutators of root subgroups for nonopposite roots involve only positive integral combinations of the two roots. Bruhat cells admit unipotent and torus coordinates relative to representatives in the normalizer.
\end{proposition}

Let \(U^-\) be the opposite unipotent radical. For \(q\in\Weyl\) and a
representative \(\dot q\), put
\[
 U_{\mathrm L}(q)=U\cap\dot q U^-\dot q^{-1},\qquad
 U_{\mathrm R}(q)=U\cap\dot q^{-1}U^-\dot q .
\]
In the cell \(\Borel\dot q\Borel\) we can use either of the unique
factorizations
\[
 U_{\mathrm L}(q)\,\dot q\,T\,U,\qquad
 U\,\dot q\,T\,U_{\mathrm R}(q).
\]
Both record the same torus element, which we call the \emph{Bruhat diagonal}.
The two inversion subgroups have dimension \(\ell(q)\), the Coxeter length.

\begin{definition}\label{def:cells-word-coordinates}
Fix a pinning with root maps \(x_\alpha:\mathbb A^1\to U_\alpha\). For a simple reflection
\(s=s_\alpha\) let \(\dot s\) be the image of
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\) under the
pinned homomorphism \(\mathrm{SL}_2\to G\), and put
\(f_s(x)=\dot s x_\alpha(x)\).
For each \(q\in\Weyl\) choose a reduced expression \(q=s_1\cdots s_k\).
Its \emph{word coordinates} are given by
\[
 f_q(x_1,\ldots,x_k)=f_{s_1}(x_1)\cdots f_{s_k}(x_k),
 \qquad \dot q=\dot s_1\cdots\dot s_k .
\]
For \(q=1\) both products are the identity.
\end{definition}

Moving all the simple lifts to the left in \(f_q\) gives the root factors
for \((s_{j+1}\cdots s_k)^{-1}\alpha_j\), where \(s_j=s_{\alpha_j}\).
These are the positive roots carried to negative roots by \(q\), each
occurring once. Thus Proposition~\ref{prop:root-coordinates} identifies
\(f_q\) with an affine chart on \(\dot q U_{\mathrm R}(q)\).

\begin{lemma}\label{lem:cells-handle}
Let \(G\) be simply connected and simple and let \(g\geq1\).
Fix \(w_i,v_i\in\Weyl\) for \(1\leq i\leq g\). Concatenate the words of
Definition~\ref{def:cells-word-coordinates} for
\(w_i,v_i,w_i^{-1},v_i^{-1}\) in that order over the handles,
and write \(s_1,\ldots,s_m\) for their letters, with
\(m=2\sum_i(\ell(w_i)+\ell(v_i))\).
On the locus \(A_i\in\Borel\dot w_i\Borel\), \(B_i\in\Borel\dot v_i\Borel\),
\(u\in U\), there are algebraic product coordinates
\[
 (u_*,\mathbf x,\mathbf h,\xi)\in
 U\times\mathbb A^m\times T^{2g}\times\mathbb A^{2gb-m/2}
\]
and a translate \(\eta:T^{2g}\to T\) of a homomorphism such that
\[
 K(\mathbf A,\mathbf B)u
 =u_* f_{s_1}(x_1)\cdots f_{s_m}(x_m)\eta(\mathbf h).
\]
Simultaneous conjugation by \(T\) conjugates \(u_*\), acts by characters
on the entries of \(\mathbf x,\xi\), and translates \(\mathbf h\) by a
homomorphism.
\end{lemma}

The free \(U\) at the left supplies the extra variable for the preceding
handle. The affine coordinates \(\xi\) record the fibers of the two
interior multiplications on each handle.

\begin{proof}
We change the variables of one commutator, retain the coordinates of its
four Bruhat factors, and then iterate from the last handle.

\smallskip\noindent\emph{Independent unipotent variables.}
Write a single handle of labels \(w,v\) in opposite choices of chart,
\[
 A=n_{\mathrm L}\dot w h_1u_1,\qquad
 B=u_2\dot v h_2n_{\mathrm R},
 \qquad n_{\mathrm L}\in U_{\mathrm L}(w),\quad
 n_{\mathrm R}\in U_{\mathrm R}(v),
\]
with \(h_1,h_2\in T\) and \(u_1,u_2\in U\).
Set \(u'=u_1u_2\), \(u''=n_{\mathrm R}u_1^{-1}\), and \(u_0=u_2^{-1}u\).
For each \(n_{\mathrm R}\) these are three independent \(U\)-coordinates,
with inverse
\[
 u_1=(u'')^{-1}n_{\mathrm R},\qquad
 u_2=u_1^{-1}u',\qquad u=u_2u_0 .
\]
In these coordinates the product \([A,B]u\) is
\[
 n_{\mathrm L}\dot w h_1u'\dot v h_2u''h_1^{-1}\dot w^{-1}
 n_{\mathrm L}^{-1}n_{\mathrm R}^{-1}h_2^{-1}\dot v^{-1}u_0 .
\]
For each label \(q\) write \((\dot q)^{-1}=\kappa_q\dot{q^{-1}}\)
with \(\kappa_q\in T\).
Since \(U_{\mathrm R}(v)=U_{\mathrm L}(v^{-1})\), the two charts of
the same Bruhat cell give the unique change
\[
 n_{\mathrm R}^{-1}h_2^{-1}\dot v^{-1}u_0
   =u_3 h_2^{-1}\kappa_v f_{v^{-1}}(\mathbf x_{v^{-1}}).
\]
For fixed \(h_2\) this exchanges \((n_{\mathrm R},u_0)\) with the free
pair \((u_3,\mathbf x_{v^{-1}})\). The change and its inverse are regular
in \(h_2\). We use \(u_4=n_{\mathrm L}^{-1}u_3\) as the free variable.
Its inverse is \(u_3=n_{\mathrm L}u_4\) since we retained \(n_{\mathrm L}\).

\smallskip\noindent\emph{The four word charts.}
For \(d_0\in T\) consider a product \(u_{\mathrm l}d_0\dot q u_{\mathrm r}\)
with both unipotents free. In root coordinates factor \(u_{\mathrm l}=n j\)
with \(n\in U_{\mathrm L}(q)\) and \(j\in U\cap\dot q U\dot q^{-1}\).
Keep \(j\) and multiply \((d_0\dot q)^{-1}j(d_0\dot q)\) into
\(u_{\mathrm r}\). The latter change is a translation with inverse for
each \(j,d_0\). The remaining pair consists of the left Bruhat coordinates
at fixed diagonal and hence can be exchanged for the right ones in
\(U d_0 f_q\). This leaves \(\dim(U\cap\dot q U\dot q^{-1})=b-\ell(q)\)
independent affine coordinates out of the product.

Apply this change first to \(u''h_1^{-1}\dot w^{-1}u_4\)
and then to \(u'\dot v h_2 U\), using the free left \(U\) from the first
change on the right of the second. The two retained factors have
dimensions \(b-\ell(w)\) and \(b-\ell(v)\). The initial
\(n_{\mathrm L}\dot w h_1 U\) already uses \(U_{\mathrm L}(w)\) on the
left. Exchanging its two charts gives the outgoing \(u_*\) and the
coordinates of \(f_w\). With the arguments of the four words suppressed,
the product is now
\[
 u_* f_w\,h_1 f_v\,h_2\,h_1^{-1}\kappa_w f_{w^{-1}}\,
 h_2^{-1}\kappa_v f_{v^{-1}} .
\]
The four sets of word coordinates, both handle tori, the outgoing
\(U\), and the two retained affine factors vary independently.

\smallskip\noindent\emph{Iteration and equivariance.}
For \(\delta_0\in T\) and \(s=s_\alpha\) we have
\[
 \delta_0 f_s(x)
 =f_s\bigl(\alpha(s^{-1}(\delta_0))x\bigr)\,s^{-1}(\delta_0).
\]
We move all torus elements to the right by this rule. Reusing the
outgoing \(U\) on each preceding handle gives the stated
\(\eta(\mathbf h)\). The two retained factors per handle account for
\(2gb-m/2\) coordinates.

To track conjugation by \(k\in T\), consider a Bruhat factor transformed
by left and right multipliers \(k_{\mathrm l},k_{\mathrm r}^{-1}\in T\).
In either chart its left and right unipotents are conjugated by
\(k_{\mathrm l}\) and \(k_{\mathrm r}\), respectively, and its diagonal
is multiplied by \(q^{-1}(k_{\mathrm l})k_{\mathrm r}^{-1}\).
Initially \(k_{\mathrm l}=k_{\mathrm r}=k\). At each change of chart
the intermediate multipliers are Weyl transforms or products of the
previous ones, hence depend homomorphically on \(k\). Adjacent
unipotents that we multiply carry the same conjugation. Splitting \(n j\)
commutes with this conjugation by uniqueness of the root coordinates.
Moving a variable torus element past a root adds the character of its
translation to the weight of that root coordinate. This gives the
claimed actions on all the retained coordinates and on the word.
\end{proof}

\begin{lemma}\label{lem:cells-suffix}
Let \(G\) be simply connected and simple and let \(g\geq1\).
For each choice of handle labels in Lemma~\ref{lem:cells-handle}, read
its simple word of length \(m\) from right to left, starting at \(q=1\) in \(\Weyl\).
At a letter \(s\) pass to \(sq\), with the additional choice to stay at
\(q\) if \(\ell(sq)<\ell(q)\). For each path ending at \(1\), let \(d\)
count its ascents and \(j\) its stays, and put
\[
 a=2gb-m/2+d,\qquad E=T^{2g}\times(\CC^\times)^j .
\]
Then the locus \(K(\mathbf A,\mathbf B)u\in T\) in \(G^{2g}\times U\)
has a finite \(T\)-invariant closed filtration with one difference
\(\mathbb A^a\times E\) for each such choice of labels and path.
On this difference the map to \(T\) is \((\xi',e)\mapsto\tau\Phi(e)\)
for a constant \(\tau\in T\) and a homomorphism \(\Phi:E\to T\).
The conjugation action is diagonal on \(\mathbb A^a\) and translates
\(E\) through a homomorphism \(\rho:T\to(\ker\Phi)^\circ\).
\end{lemma}

Only a stay contributes a new invertible root coordinate to the Bruhat
diagonal.

\begin{proof}
We carry a Bruhat factorization of the processed suffix, then impose the
torus condition on the last such factorization.

\smallskip\noindent\emph{The suffix recurrence.}
Write the current suffix as \(u_{\mathrm l}\dot q\delta u_{\mathrm r}\),
starting with \(\delta=\eta(\mathbf h)\), \(q=1\), and both unipotents
equal to \(1\). For the next letter \(f_s(x)\), let \(s=s_\alpha\) and
write \(U^{(\alpha)}\) for the subgroup generated by the positive root
groups other than \(U_\alpha\). Proposition~\ref{prop:root-coordinates}
gives the simple-root projection
\(\pi_\alpha:U\to U/U^{(\alpha)}\simeq\mathbb G_a\), normalized by
\(\pi_\alpha x_\alpha=\id\). Thus
\[
 x_\alpha(x)u_{\mathrm l}=n' x_\alpha(y),
 \qquad n'\in U^{(\alpha)},\qquad y=x+\pi_\alpha(u_{\mathrm l}).
\]
The reflection \(s\) permutes the other positive roots, so \(n'\) moves
across \(\dot s\) into the left unipotent. The translation \(x\mapsto y\)
has a regular inverse on the current piece since \(u_{\mathrm l}\) uses
only suffix coordinates. We carry the resulting unipotents into the
next step.

Put \(\gamma_{s,q}=(\dot{sq})^{-1}\dot s\dot q\in T\).
If \(q^{-1}\alpha>0\), the root \(x_\alpha(y)\) moves across
\(\dot q\delta\) into the right unipotent. This is an ascent to \(sq\)
with diagonal \(\gamma_{s,q}\delta\) and a free affine coordinate \(y\).
If \(q^{-1}\alpha<0\) and \(y=0\), the product of the two lifts gives
a descent to \(sq\) with the same diagonal rule. If \(q^{-1}\alpha<0\)
and \(y\ne0\), multiplication in the pinned \(\mathrm{SL}_2\) gives
\[
 \dot s x_\alpha(y)=
 x_\alpha(-y^{-1})\,\alpha^\vee(y^{-1})\,x_{-\alpha}(y^{-1}).
\]
Now \(-q^{-1}\alpha>0\), so the last root moves to the right unipotent.
The Weyl element stays at \(q\), the coordinate \(y\) is invertible,
and the diagonal becomes \((q^{-1}\alpha^\vee)(y^{-1})\delta\).
In all three cases the factors are regular on the indicated piece.
For equivariance, let \(k_{\mathrm l}\) be the torus multiplier entering
\(f_s(x)\) from the left in Lemma~\ref{lem:cells-handle} and put
\(k'=s^{-1}(k_{\mathrm l})\). Then
\(k_{\mathrm l}f_s(x)(k')^{-1}=f_s(\alpha(k')x)\), and the suffix
unipotent \(u_{\mathrm l}\) is conjugated by the same \(k'\).
Consequently \(y\) has character \(\alpha(k')\). In the stay case
\(y^{-1}\) has the inverse character, as required by the two root
factors in the rank-one identity. Moving these factors across the
lifts thus preserves the multiplier rule for the next suffix.

\smallskip\noindent\emph{The terminal equation and the filtration.}
The value can lie in \(T\) only for \(q=1\). There the value has diagonal
\(\delta\), and its unipotent equation uniquely fixes the still free
left factor of Lemma~\ref{lem:cells-handle} as
\[
 u_*=(u_{\mathrm l}\delta u_{\mathrm r}\delta^{-1})^{-1}.
\]
The diagonal rules give \(\delta=\tau\Phi(e)\) in the handle tori and
the \(j\) invertible coordinates. Each ascent supplies one affine
coordinate in addition to the \(2gb-m/2\) retained on the handles.
All affine coordinates carry characters and the action on \(E\) is by
translations. Since conjugation by \(T\) fixes the terminal diagonal,
these translations lie in \(\ker\Phi\), and their image is connected.

Order the initial products of Bruhat cells by a linear extension of
the product Bruhat order, taking smaller cells first. The successive
unions are closed. On each piece with a choice at \(q^{-1}\alpha<0\),
the test \(y=0\) is closed and \(y\ne0\) is its open complement.
Adjoining the closed child to the previous closed union again gives a
closed union. Inserting successive refinements in this order, then
restricting to \(K(\mathbf A,\mathbf B)u\in T\), gives the required
filtration.
\end{proof}

A mixed Hodge structure is Hodge--Tate if its odd weight gradeds vanish
and its weight \(2k\) graded has type \((k,k)\) for each \(k\).

\begin{theorem}\label{thm:regular-cells}
Let $g\geq1$, let $G$ be simply connected and simple, and let $t\in T$ be regular semisimple and lie outside $[P,P]$ for every proper parabolic $P$ containing $T$. Let $U$ be the unipotent radical of $\Borel$. The variety $D_t/\!/T$ has Hodge--Tate ordinary and compactly supported cohomology. On a nonempty open in $T$ obtained by removing finitely many translates of proper subtori, the ordinary and compactly supported direct images of this family are local systems with fiberwise base change. On that open $(D_t\times U)/\!/T$ is cohomologically equivalent to $D_t/\!/T$ and admits a finite closed filtration whose successive differences are disjoint unions of
\[
(\CC^\times)^c\times(\mathbb A^a/F),\qquad a+c/2=2gb+(g-1)r,
\]
where $F$ is finite and acts diagonally on $\mathbb A^a$.
\end{theorem}

The extra exclusions for the family come from the terminal maps
\(\tau\Phi\) in Lemma~\ref{lem:cells-suffix} whose images have dimension
less than \(r\).

\begin{proof}
Write \(T^\circ\) for the locus of parameters satisfying the hypotheses
on \(t\). We identify the auxiliary fiber with the level of the word,
take the quotient of its terminal pieces, and use the resulting
filtration and duality to compute the two direct images.

\smallskip\noindent\emph{The auxiliary level.}
Put \(\widetilde Y_t=(D_t\times U)/\!/T\), with simultaneous conjugation
on all factors. In ordered root coordinates \(U\simeq\mathbb A^b\) and
\(T\) acts linearly. Scalar multiplication in these coordinates contracts
\(\widetilde Y_t\) algebraically onto the unit section of
\(\widetilde Y_t\to Y_t\). The projection and section therefore induce
inverse isomorphisms on ordinary cohomology as mixed Hodge structures.
The same contraction works over \(T^\circ\).

For \((\mathbf A,\mathbf B)\in D_t\) and \(n\in U\), conjugate all the
entries by \(n\) and append \(u=n t^{-1}n^{-1}t\). The new commutator
product is \(ntn^{-1}\), so its product with \(u\) is \(t\). In order
of increasing root height, the \(\alpha\)-coordinate of \(u\) is
\((1-\alpha(t)^{-1})\) times that of \(n\), plus a polynomial in lower
coordinates. This follows from the commutator formula of
Proposition~\ref{prop:root-coordinates}. Regularity of \(t\) makes the
diagonal coefficients invertible. Solving in that order recovers \(n\) from \(u\),
and conjugation by \(n^{-1}\) recovers the original tuple. This is a
\(T\)-equivariant isomorphism from \(D_t\times U\) to
\(\{K(\mathbf A,\mathbf B)u=t\}\), algebraic also in \(t\in T^\circ\).

\smallskip\noindent\emph{Closed orbits and the quotient of a piece.}
If a nonzero cocharacter \(\lambda\) of \(T\) has a conjugation limit
on a tuple in \(D_t\), every entry belongs to its parabolic
\[
 P_\lambda=\{x\in G\mid
    \lim_{\epsilon\to0}\lambda(\epsilon)x\lambda(\epsilon)^{-1}
    \text{ exists in }G\}.
\]
This is a proper parabolic containing \(T\), since \(G\) has finite
center. The commutator product would then put \(t\) in
\([P_\lambda,P_\lambda]\). Thus no such cocharacter has a limit, and
the \(T\)-stabilizer is finite. To see that the orbit is closed, embed
the affine tuple space equivariantly in a \(T\)-module. The weights of
the coordinates nonzero at the tuple span the whole real character space
as a cone, since a separating integral cocharacter would give a limit.
There is consequently a relation among these weights with all
coefficients positive integers. The corresponding invariant monomial
keeps all those coordinates nonzero on the orbit closure. In that
coordinate torus the orbit is a translate of a subtorus, hence closed.
The same limit test applies on \(D_t\times U\) by projection. Both affine
quotients are geometric. Invariant closed sets have closed images, and
the restrictions to their invariant differences are geometric quotients.
These assertions also hold over \(T^\circ\), since the action preserves
each parameter.

Restrict the filtration of Lemma~\ref{lem:cells-suffix} to \(t\), and
fix a nonempty piece with equation \(\tau\Phi(e)=t\). Each connected
component of its torus fiber is a torsor for \(J=(\ker\Phi)^\circ\).
The action translates it by \(\rho:T\to J\). Its kernel \(F\) is finite,
since \(F\) is exactly the stabilizer at the origin of the affine
coordinates over any point of this torsor. Put \(S=\rho(T)\). Choose an
origin in the torsor and split \(J\to J/S\) on the cocharacter lattices,
so \(J\simeq S\times (J/S)\). Dividing first by \(F\) leaves the factor
\(\mathbb A^a/F\) with its induced \(T/F\)-action. The residual torus
\(T/F\simeq S\) translates the \(S\)-coordinate freely, so setting this
coordinate equal to \(1\) identifies the quotient with
\[
 (J/S)\times(\mathbb A^a/F).
\]
There are finitely many components and \(T\) preserves each one.
Geometricity now descends the closed filtration to \(\widetilde Y_t\).

\smallskip\noindent\emph{Smooth levels and orientations.}
We verify that the quotients and their fibers have the rational
orientations needed for duality. For one handle put \(J_A=ABA^{-1}\)
and \(K_1=[A,B]\). With \(X_A=dA\,A^{-1}\), \(X_B=dB\,B^{-1}\),
differentiation gives
\[
 dK_1\,K_1^{-1}
 =(1-\operatorname{Ad}_{J_A})X_A
    +(\operatorname{Ad}_A-\operatorname{Ad}_{K_1})X_B .
\]
Use a nondegenerate invariant form on \(\Lie G\). If \(Z\) annihilates
both summands, then \(J_A\) fixes \(Z\) and
\(\operatorname{Ad}_{A^{-1}}Z=\operatorname{Ad}_{K_1^{-1}}Z
=\operatorname{Ad}_B Z\). The left side is fixed by \(B\) because
\(J_A\) fixes \(Z\). Hence \(B\) fixes \(Z\), and then so does \(A\).
In the differential of a product the test vector for the next handle
is transported by the inverse preceding commutator. That commutator
fixes the test vector, so induction gives the common fixed Lie algebra
as the annihilator of \(dK\,K^{-1}\). On \(D_t\) this algebra centralizes
\(t\), hence lies in \(\Lie T\), and the finite \(T\)-stabilizer makes it
zero. Thus \(K\) is submersive there and \(K^{-1}(T^\circ)\to T^\circ\)
is smooth. The same holds after taking its product with \(U\).

At any tuple take \(r\) coordinate functions nonzero there with independent
weights \(\chi_1,\ldots,\chi_r\). The homomorphism
\((\chi_1,\ldots,\chi_r):T\to(\CC^\times)^r\) is an isogeny.
On the common nonvanishing locus, denote the tuple of functions by \(f\).
In the pullback of the isogeny, a pair \((k,x)\) with
\((\chi_1(k),\ldots,\chi_r(k))=f(x)\) maps to \((k,k^{-1}x)\).
This identifies the pullback with \(T\) times the slice \(f^{-1}(1)\).
The geometric quotient on this open is the slice modulo the finite
kernel of the isogeny. The slice
is smooth over \(T^\circ\), since its product with \(T\) is an
étale cover of the original smooth family. This construction applies to
both families. Locally the quotient of a smooth complex space by a finite
group has link a sphere modulo the point stabilizer. Finite averaging
gives the invariant cohomology of the sphere, and the complex action
preserves its orientation. Thus the total spaces and fibers are oriented
rational homology manifolds. In a slice chart the map to \(T^\circ\)
is a submersion and the stabilizer acts trivially on the base. Keeping the base coordinates and
averaging complementary local coordinates equivariantly gives the usual
complex orientation on each fiber by restriction of the relative
orientation.

\smallskip\noindent\emph{Cohomology of an individual fiber.}
The finite quotient map and rational averaging identify
\(H_c^*(\mathbb A^a/F)\) with \(H_c^*(\mathbb A^a)^F\), which is
\(\QQ(-a)\) in degree \(2a\) and zero otherwise. A torus has Hodge--Tate
compactly supported cohomology by localization for
\(\CC^\times\subset\mathbb A^1\) and the Künneth formula. The compactly
supported localization sequences of the closed filtration give the same
property for \(\widetilde Y_t\), since Hodge--Tate mixed Hodge structures
are closed under subquotients and extensions. Poincaré duality gives
Hodge--Tate ordinary cohomology on \(\widetilde Y_t\). The contraction
transfers it to \(Y_t\), and duality there gives Hodge--Tate compactly
supported cohomology. This proves both assertions for every \(t\in T^\circ\).

\smallskip\noindent\emph{The open with a common dimension formula.}
The complement of \(T^\circ\) consists of the root kernels
\(\{\alpha(t)=1\}\) and the sets \(T\cap[P,P]\) for the maximal proper
parabolics containing \(T\). These parabolics are the finitely many Weyl
translates of the standard maximal parabolics. In each case \(T\cap[P,P]\)
is the coroot torus of its Levi containing \(T\), of rank \(r-1\).
Index the finitely many terminal pieces of Lemma~\ref{lem:cells-suffix}
by \(\nu\), with diagonals \(\tau_\nu\Phi_\nu\), and take
\[
 V=T^\circ\ \setminus
   \bigcup_{\dim\im\Phi_\nu<r}\tau_\nu\im\Phi_\nu .
\]
Every excluded set is a finite union of translates of proper subtori.
Their complement is nonempty because \(T\) is irreducible. On \(V\)
every contributing \(\Phi_\nu\) has rank \(r\). A terminal path with \(d\)
ascents also has \(d\) descents since it begins and ends in length zero.
It has \(m-2d\) stays. Consequently
\[
 a=2gb-m/2+d,\qquad c=\dim(J/S)=2gr+(m-2d)-r-r .
\]
The first subtraction of \(r\) fixes the diagonal and the second divides
by the orbit torus \(S\). Since \(m\) is even, \(c\) is even, and these
formulas give \(a+c/2=2gb+(g-1)r\) on every component over \(V\).

\smallskip\noindent\emph{Compact supports over the parameter torus.}
For every full-rank \(\Phi_\nu:E_\nu\to T\), its map on cocharacter
lattices has finite cokernel. Clearing denominators in rational right
inverses gives one integer \(N>0\) and homomorphisms
\(\sigma_\nu:T\to E_\nu\) with \(\Phi_\nu\sigma_\nu=[N]\), the
\(N\)-th power map. Choose \(e_\nu\in E_\nu\) with
\(\Phi_\nu(e_\nu)=\tau_\nu^{-1}\). On the finite étale cover
\([N]^{-1}V\to V\), the parameter \(t=s_0^N\) has torus fiber
\[
 e_\nu\sigma_\nu(s_0)\ker\Phi_\nu .
\]
Translation by \(e_\nu\sigma_\nu(s_0)\) commutes with \(\rho(T)\).
The affine characters and \(F\) are fixed on the piece, so this
trivializes each quotient stratum over the cover, including all its
components.

Write \(\widetilde\pi\) and \(\pi\) for the families over \(V\) with
fibers \(\widetilde Y_t\) and \(Y_t\), respectively. For a product
stratum the compactly supported direct images are constant on the
cover. Localization for the relative closed filtration gives locally
constant finite-rank \(R^i\widetilde\pi_!\QQ\) there, since kernels,
cokernels and extensions of local systems are local systems. This
property descends to \(V\). Compactly supported base change identifies
their stalks with \(H_c^i(\widetilde Y_t)\).

\smallskip\noindent\emph{Ordinary base change.}
The relative complex dimension of \(\widetilde\pi\) is
\(n_{\mathrm{aux}}=(2g-1)\dim G+b-r\).
The orientation shifts on source and base give by Verdier duality
\[
 R\widetilde\pi_*\QQ \simeq
 R\mathcal{H}om\bigl(R\widetilde\pi_!\QQ,\QQ_V\bigr)[-2n_{\mathrm{aux}}].
\]
Since the complex on the compactly supported side has finite-rank local
systems as cohomology sheaves, forming its dual commutes with taking a
stalk. In degree \(i\) this identifies the stalk on the left with
\(H_c^{2n_{\mathrm{aux}}-i}(\widetilde Y_t)^\vee\). The relative
orientation trace restricts in the slice charts to the trace on \(\widetilde Y_t\).
Consequently the ordinary restriction to \(H^i(\widetilde Y_t)\) is
the fiberwise Poincaré duality isomorphism under this identification.
This gives both local constancy and ordinary base change for
\(\widetilde\pi\).

The projection and the unit section are inverse on ordinary cohomology
over every open subset of \(V\) and on each fiber, by the same scalar
contraction. They identify \(R^i\pi_*\QQ\) and its fiber restriction with
the corresponding local system and restriction for \(\widetilde\pi\).
Duality for the oriented total space of \(\pi\) gives local constancy
of \(R^i\pi_!\QQ\) as well, with stalks \(H_c^i(Y_t)\) by compactly
supported base change.
\end{proof}

\section{The symplectic class on the punctured space}\label{sec:04-regular-lefschetz}

Let $U$ be the unipotent radical of $\Borel$. Write $T_{\mathrm{gen}}$
for the nonempty open of Theorem~\ref{thm:regular-cells} on which the
cell dimension formula holds. It lies in the regular locus avoiding the
derived groups of proper parabolics containing $T$.
For $t\in T_{\mathrm{gen}}$ let $\pi_t:\widetilde Y_t=(D_t\times U)/\!/T
\longrightarrow Y_t$ be the projection.
We compute the surface class on the torus factors of the strata of $\widetilde Y_t$.
Their common weight center will then give the Lefschetz isomorphisms on
$Y_t$.

Remove an open disk about $p$ from $C$. For the adjoint local system on
this surface, parabolic first cohomology is the kernel of restriction to
the boundary.

\begin{proposition}\label{prop:surface-pairing}
For an oriented surface with prescribed boundary conjugacy classes and a nondegenerate invariant symmetric form, the corrected closed surface form descends on parabolic first cohomology to the cup pairing evaluated on the relative fundamental class. Pullback to fixed framed boundary holonomy annihilates the conjugacy-class correction.
\end{proposition}

On $D_t$ the boundary generator has fixed value $t^{-1}$, so the full
surface relator has value one. We write $\omega$ for the resulting
class on $Y_t$ with coefficient pairing the adjoint trace form
\cite[Theorems~7.1 and~8.3 and Key Lemma~8.4]{guruprasad1997}.

In the marked permutation model, an oriented surface $\Sigma$ has
alternating black and white marks on its boundary. The black marks form a
labelled set $A$. The torus of the model has cocharacter lattice
$H_1(\Sigma,A;\mathbb Z)$, and its moment is induced by the boundary of a
relative cycle. Matching labelled boundary intervals specifies the gluing,
called convolution on the torus data. Reduction at a fixed moment uses the
subtorus preserving that value.

\begin{proposition}\label{prop:permutation-pairing}
In the marked permutation surface model, concatenating handle words gives convolution of the associated torus data. At a moment in the image the alternating pairing on the kernel of the moment differential modulo the infinitesimal torus action is the intersection form of the capped surface and is nondegenerate.
\end{proposition}

We use the marked disks for transpositions and the marked covers of a
once-punctured torus for handles. The surface in the reduced pairing is
obtained by gluing these pieces and capping each boundary circle by a disk
\cite[Example~6.4 and Propositions~6.5, 6.6 and~7.4]{mellit2025}.

\begin{proposition}\label{prop:weight-strictness}
Morphisms of rational mixed Hodge structures are strict for the weight filtration, and hence taking a weight graded preserves exact sequences.
\end{proposition}

In particular we can apply a fixed weight graded to the compact-support
localization sequence at each closed term of the filtration
\cite[Theorem~2.3.5(iii)]{deligne1971}.

\begin{lemma}\label{lem:regular-lefschetz-cell-form}
Let $G$ be simply connected and simple, let $g\geq1$, and let $t\in T_{\mathrm{gen}}$.
Let $S=(\CC^\times)^c\times(\mathbb A^a/F)$ be a connected piece in the
filtration of $\widetilde Y_t$ in Theorem~\ref{thm:regular-cells}, where
$F$ is a finite group acting diagonally on $\mathbb A^a$. Then
$\pi_t^*\omega|_S$ is pulled back from the class of a
nondegenerate translation-invariant two-form on $(\CC^\times)^c$.
\end{lemma}

\begin{proof}
We compute the surface form on a handle, follow its torus factors through
the Bruhat reduction, and identify the resulting pairing inside the
intersection form of a marked surface.

\smallskip\noindent\emph{The surface form on the enlarged level.}
For group-valued maps $f_i$, write
\[
 (f_1\mid f_2)=
 \langle f_1^{-1}df_1\wedge df_2\,f_2^{-1}\rangle,\qquad
 (f_1\mid\cdots\mid f_N)=
 \sum_{i=1}^{N-1}(f_1\cdots f_i\mid f_{i+1}),
\]
where $\langle\, ,\,\rangle$ is the adjoint trace form. In right
trivializations $X_i=df_i\,f_i^{-1}$, the cup cochain on a triangle
with successive edges $f_1,f_2$ pairs $X_1$ with
$\operatorname{Ad}_{f_1}X_2$. Its antisymmetrization is $(f_1\mid f_2)$
up to the fixed normalization of the alternating product.
Triangulating the fundamental polygon from one vertex therefore gives
the word form
\[
 (A_1\mid B_1\mid A_1^{-1}\mid B_1^{-1}\mid\cdots
       \mid A_g\mid B_g\mid A_g^{-1}\mid B_g^{-1}).
\]
The constant boundary edge contributes zero.
Proposition~\ref{prop:surface-pairing} identifies this form on $D_t$
with the pullback of the surface form, up to the same nonzero scalar.
We keep this normalization throughout the calculation.

The product rule and invariance give
\[
 (f_1\mid f_2)+(f_1f_2\mid f_3)
   =(f_2\mid f_3)+(f_1\mid f_2f_3).
\]
Thus splitting a letter into factors adds its internal word form.
The pair $(f\mid f^{-1})$ vanishes by symmetry, so reversing a word and
inverting all its letters negates its form. A letter in $U$ and one in
$\Borel$ pair to zero in either order, since a positive root space pairs
only with the opposite root space.

Put $K=\prod_i[A_i,B_i]$. In the coordinates of
Theorem~\ref{thm:regular-cells}, simultaneous conjugation of a tuple in
$D_t$ by $n\in U$ changes its product to $ntn^{-1}$. Appending the unique
$u\in U$ with $(ntn^{-1})u=t$ gives the enlarged level $Ku=t$ in the
new handle coordinates. To compute its word form, expand each conjugated
letter as $n\mid f\mid n^{-1}$. Its internal form cancels that of the
inverse letter. Adjacent $n^{-1}\mid n$ cancel, and the remaining outer
term $(n\mid t\mid n^{-1})$ vanishes in $\Borel$. The appended letter
contributes $(K\mid u)=0$ since $K\in\Borel$. Hence the enlarged word
computes the pullback of the same class on every stratum.

\smallskip\noindent\emph{The torus factors of a handle.}
Use the pinned root maps $x_\alpha$ and simple lifts $\dot s_\alpha$ in
the proof of Theorem~\ref{thm:regular-cells}. Its word $f_w$ for a reduced
expression of $w\in\Weyl$ is a product of simple letters
$\dot s_\alpha x_\alpha(\zeta)$ with independent root coordinates.
Moving the constant lifts to the left puts the remaining
letters in positive inversion root groups. Thus $f_w$ has zero internal
form. For a Bruhat factorization $n_\ell\dot q\,\theta\,n_r$, with $n_\ell,n_r
\in U$ and $\theta\in T$, the internal form
$(n_\ell\mid\dot q\mid\theta\mid n_r)$ is independent of the two unipotent
choices at fixed diagonal. Indeed, changing them transfers an element of
$U\cap\dot q U\dot q^{-1}$ across $\dot q\,\theta$. On either side it lies in
$U$, and its pairings with the diagonal and with the unipotent factor
on that side vanish.

For one handle of Bruhat labels $w,v$, write its entries as
$n_1\dot w t_1 n_2$ and $n_3\dot v t_2 n_4$ in the left and right
Bruhat charts, respectively. Expanding the commutator and its incoming
unipotent $u$ gives
\[
 n_1\dot w t_1(n_2n_3)\dot v t_2(n_4n_2^{-1})t_1^{-1}\dot w^{-1}
 (n_1^{-1}n_4^{-1})t_2^{-1}\dot v^{-1}(n_3^{-1}u).
\]
The internal forms of each entry and its inverse cancel, and multiplying
adjacent unipotents costs zero. Apply the two Bruhat factorizations from
the right, keeping each diagonal at its indicated end of the corresponding
word. After the outgoing $U$ factor this leaves
\[
 f_w\mid t_1\mid f_v\mid t_2\mid t_1^{-1}\mid
 f_{w^{-1}}\mid t_2^{-1}\mid f_{v^{-1}} .
\]
The preceding invariance of the internal form justifies these changes
with bars in place. Moving a torus letter across a simple letter acts on
the torus by the reflection and rescales the root coordinate. Both
presentations have zero internal pairing of torus and root. Moving
$t_1$ to the right across $f_v$ and $t_2^{-1}$ to the left across
$f_{w^{-1}}$ puts four consecutive torus letters between $f_v$ and
$f_{w^{-1}}$. Up to constant factors from the lifts, their word is
\begin{equation}\label{eq:regular-lefschetz-handle}
  v^{-1}(t_1)\mid t_2\mid t_1^{-1}\mid w^{-1}(t_2^{-1}).
\end{equation}
Their product is the torus moment of this part of the word. Its internal
form retains all six pairings of the four letters. Sliding a diagonal
further to the end multiplies the intervening suffixes at their ends by
torus elements. Their Bruhat labels, and thus the strata of
Theorem~\ref{thm:regular-cells}, are the same in these coordinates.

Write $V=X_*(T)\otimes_{\mathbb Z}\mathbb R$. For a collection of torus
coordinates with real cocharacter space $E$, denote its moment differential
by $L:E\to V$, its action differential by $J:V\to E$, and its form in
logarithmic coordinates by $\eta$. The twist $\tau\in\Weyl$ means that
acting by $k\in T$ multiplies the word on the left by $\tau(k)$ and on the
right by $k^{-1}$. On a torus moment this gives $LJ=\tau-1$.
For \eqref{eq:regular-lefschetz-handle} we have $E=V\oplus V$. Define
four linear maps by
\[
 (\ell_1,\ell_2,\ell_3,\ell_4)(x,y)=(v^{-1}x,y,-x,-w^{-1}y).
\]
The data of the four letters are
\[
 \begin{aligned}
 L(x,y)&=(v^{-1}-1)x+(1-w^{-1})y,\\
 J(\xi)&=\bigl((w^{-1}-1)vw\,\xi,\ (v^{-1}-1)vw\,\xi\bigr),\\
 \tau&=v^{-1}w^{-1}vw,\qquad
 \eta=\sum_{1\leq i<j\leq4}\langle\ell_i\wedge\ell_j\rangle .
 \end{aligned}
\]
Here $\langle\ell_i\wedge\ell_j\rangle$ antisymmetrizes the pairing of
the two maps. To see the action, simultaneous conjugation changes $t_1$
by the multiplier $w^{-1}(k)k^{-1}$ and $t_2$ by $v^{-1}(k)k^{-1}$.
The suffix $f_{w^{-1}}f_{v^{-1}}$ carries twist $w^{-1}v^{-1}$, so the
conjugating parameter has differential $vw\,\xi$ when the parameter
immediately to the right of the four letters is $\xi$.

For two consecutive torus factors the product rule gives data on
$E_1\oplus E_2$ by
\begin{equation}\label{eq:regular-lefschetz-convolution}
 \begin{aligned}
 L(e_1,e_2)&=L_1e_1+L_2e_2, & J(\xi)&=(J_1\tau_2\xi,J_2\xi),\\
 \tau&=\tau_1\tau_2, & \eta&=\eta_1+\eta_2+\langle L_1\wedge L_2\rangle .
 \end{aligned}
\end{equation}
The last term is the pairing of the logarithmic differentials of the
two moments. The action on the first factor uses the left multiplier
of the second.

\smallskip\noindent\emph{The coroot contribution at a stay.}
Read the simple letters and the intervening four-letter torus factors
from right to left. At a suffix with Bruhat expression
$n_\ell\dot q\,\theta\,n_r$, subtract its internal Bruhat form
$(n_\ell\mid\dot q\mid\theta\mid n_r)$ from the accumulated word form.
We claim that the remainder is the logarithmic form obtained by
\eqref{eq:regular-lefschetz-convolution}, with $\theta$ as its moment.
It is zero for the empty suffix. A torus factor on the left passes
through $n_\ell$ and across $\dot q$ to the left of $\theta$. Its data become
$(q^{-1}L,Jq,q^{-1}\tau q,\eta)$, and pairing its new moment with $\theta$
gives exactly the cross term in \eqref{eq:regular-lefschetz-convolution}.

For a simple letter $\dot s_\alpha x_\alpha(\zeta)$, write
$x_\alpha(\zeta)n_\ell=n' x_\alpha(\zeta')$, where $\zeta'$ is $\zeta$
plus the simple-root coordinate of $n_\ell$. The positive root groups
other than $U_\alpha$ generate the kernel of this coordinate, so
$\dot s_\alpha n'\dot s_\alpha^{-1}\in U$. Put $\beta=q^{-1}\alpha$.
If $\beta>0$, the root $x_\alpha(\zeta')$ passes across $\dot q$ into
$U$ on the right. If $\beta<0$ and $\zeta'=0$, that root factor is the
identity. In both cases the new Bruhat label is $s_\alpha q$, the
diagonal changes at most by a constant from the lifts, and subtracting
the new Bruhat form leaves the same remainder.

If $\beta<0$ and $\zeta'\ne0$, the Bruhat label stays $q$. In the root
$\mathrm{SL}_2$, with simple lift
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$, we have
\[
 \dot s_\alpha x_\alpha(\zeta')
   =x_\alpha(-1/\zeta')\,\alpha^\vee(1/\zeta')\,x_{-\alpha}(1/\zeta').
\]
These three factors have zero internal form since they depend on one
parameter. The left root joins the left $U$, and the right root crosses
$\dot q$ into $U_{-\beta}\subset U$ and passes through $\theta$.
Moving the middle factor across $\dot q$ inserts
$\delta=\beta^\vee(1/\zeta')$ just before $\theta$. The new diagonal is
$\delta\theta$. After subtracting the new Bruhat form, the added term is
$(\delta\mid\theta)$. In particular the extra torus coordinate has zero
intrinsic two-form.

Using its moment as cocharacter coordinate, this factor has space
$E=(s_\beta-1)V=\mathbb R\,\beta^\vee$, moment $L$ the inclusion,
action $J=s_\beta-1$, and twist $s_\beta=q^{-1}s_\alpha q$.
Indeed, if the unreduced suffix has twist $\gamma$, its diagonal has
twist $\sigma=q^{-1}\gamma$. At a stay the new diagonal has twist
$s_\beta\sigma$. Dividing its transformation law by that of $\theta$ gives
the multiplier $s_\beta(\sigma(k))\sigma(k)^{-1}$ on $\delta$, as
prescribed by \eqref{eq:regular-lefschetz-convolution}. This proves
the claim for every suffix.

At a terminal cell $q=1$, $\theta=t$, and the unipotent equation fixes the
free left $U$ factor. The outer Bruhat form vanishes since all its letters
are in $\Borel$ and only one is toral. Each whole handle has twist
$wv(v^{-1}w^{-1}vw)w^{-1}v^{-1}=1$. Each component of the torus moment
fiber is a translate of the connected kernel, with real cocharacter space
$\ker L$. The residual $T$ acts on it by translations with differential
$J$. Thus the torus factor after quotient has real cocharacter space
$\ker L/\im J$, also in the presence of finite stabilizers.
The calculation gives the restriction of the basic surface form there
as the form induced by $\eta$, independently of the affine coordinates.

\smallskip\noindent\emph{The marked handle and disk pieces.}
The adjoint trace form restricts to
$\langle x,y\rangle=\sum_\alpha\alpha(x)\alpha(y)$ on $V$, with the sum
over all roots. This is a positive $\Weyl$-invariant inner product.
Embed $V$ into $\Pi=\mathbb R[\Weyl]$ with its orthonormal permutation
basis by sending $x$ to $(\lambda_0(\rho^{-1}x))_{\rho\in\Weyl}$ for a
nonzero $\lambda_0\in V^\vee$. The map is equivariant and its kernel is
zero by irreducibility of the reflection representation. The positive
self-adjoint operator comparing the two inner products has invariant
eigenspaces. Irreducibility makes it scalar, so we can rescale the
embedding to obtain an orthogonal decomposition $\Pi=V\oplus V^\perp$
with the given metric on $V$.

Write $e_\rho$ for the basis vector of $\mathbb Z[\Weyl]$ at label $\rho$.
On a marked surface $\Sigma$ with black marks $\mathcal A$, let
$\operatorname{rot}$ move each mark clockwise to the next mark in a
boundary collar. The cocharacter space is $E=H_1(\Sigma,\mathcal A;\mathbb R)$,
with $L=\partial$ and $\tau=\operatorname{rot}^2|_{\mathcal A}$.
The action $J(e_\rho)$ follows the boundary from $\rho$ to $\tau(\rho)$.
For relative cycles $\kappa,\nu$, put
$\Omega_\Sigma(\kappa,\nu)=\operatorname{rot}(\kappa)\cdot\nu$, using
oriented intersection. The first cycle now has white endpoints. With
the word-form convention, $\eta_\Sigma(\kappa,\nu)$ is
$\Omega_\Sigma(\kappa,\nu)-\Omega_\Sigma(\nu,\kappa)$. The boundary
arc satisfies $J(e_\rho)\cdot\operatorname{rot}(\nu)=(L\nu)_\rho$,
the signed endpoint count at $\rho$ \cite[\S6.1, (6.2)--(6.4)]{mellit2025}.

For the handle labelled $w,v$, the lifted arcs of the punctured-torus
cover run from $\rho$ to $v^{-1}\rho$ and from $w^{-1}\rho$ to $\rho$.
Together these arcs give a basis of relative homology, identifying it
with $\Pi\oplus\Pi$. The boundary is $(v^{-1}-1)x+(1-w^{-1})y$.
Their boundary action is the $J$ of the
handle above, and their alternating intersection coefficients are the
six pairings of \eqref{eq:regular-lefschetz-handle}
\cite[Proposition~7.4]{mellit2025}. For a transposition exchanging
$\rho$ and $\rho'$, take a disk with these two black marks and a
one-black-mark disk for each remaining label. The arc $\epsilon$ from
$\rho$ to $\rho'$ has boundary $e_{\rho'}-e_\rho$. The two boundary
paths have relative classes $J(e_\rho)=\epsilon$ and
$J(e_{\rho'})=-\epsilon$ \cite[Example~6.4]{mellit2025}.
The two-form vanishes on this one-dimensional space. For $s_\beta$ the
disjoint transpositions have orthogonal difference lines and fix one
another's lines. Together their data have space $(s_\beta-1)\Pi$,
inclusion moment, action $s_\beta-1$, and zero two-form. Weyl conjugation
relabels the marks.

\smallskip\noindent\emph{The pairing across a glued interval.}
Consider two successive pieces $\Sigma_1,\Sigma_2$ and denote their
black marks of label $\rho$ by $a_{1,\rho},a_{2,\rho}$. At every label
glue the intervals
\[
 [a_{1,\rho},\operatorname{rot}_1(a_{1,\rho})]
 \quad\text{and}\quad
 [a_{2,\rho},\operatorname{rot}_2^{-1}(a_{2,\rho})]
\]
by matching black to black and white to white. Each common interval
has zero homology relative to its black endpoint. Relative
Mayer--Vietoris therefore identifies the new cocharacter space with
$E_1\oplus E_2$, and identifying the two black endpoints adds their
boundary coefficients, giving $L=L_1+L_2$ on this direct sum.
Follow the boundary path $J_2(e_\rho)$ by
$J_1(e_{\tau_2(\rho)})$. Their adjacent half-arcs traverse the same
glued interval in opposite directions. Cancelling them gives the new
boundary path from $\rho$ to $\tau_1\tau_2(\rho)$. Its class is
$(J_1(e_{\tau_2(\rho)}),J_2(e_\rho))$, so the new twist is
$\tau_1\tau_2$ and $J(\xi)=(J_1\tau_2\xi,J_2\xi)$.

For $\kappa=(\kappa_1,\kappa_2)$ and $\nu=(\nu_1,\nu_2)$, consider
one endpoint of $\kappa_1$ at label $\rho$. Its old rotated endpoint
is now the white mark $\operatorname{rot}_2^{-1}(a_{2,\rho})$.
To reach the new rotated endpoint $\operatorname{rot}_2(a_{2,\rho})$,
append the arc $\operatorname{rot}_2^{-1}J_2(e_\rho)$ in the second
collar, with multiplicity $(L_1\kappa_1)_\rho$. The rotated endpoints
of $\kappa_2$ already lie at their new marks. The appended arc has
intersection number
\[
 \bigl(\operatorname{rot}_2^{-1}J_2(e_\rho)\bigr)\cdot\nu_2
   =J_2(e_\rho)\cdot\operatorname{rot}_2(\nu_2)=(L_2\nu_2)_\rho .
\]
Summing over the intervals gives the rotated intersection on the glued
surface,
\[
 \Omega_\Sigma(\kappa,\nu)=
 \Omega_{\Sigma_1}(\kappa_1,\nu_1)+\Omega_{\Sigma_2}(\kappa_2,\nu_2)
 +\langle L_1\kappa_1,L_2\nu_2\rangle .
\]
Antisymmetrizing gives the mixed pairing
$\langle L_1\kappa_1,L_2\nu_2\rangle-\langle L_1\nu_1,L_2\kappa_2\rangle$,
the term $\langle L_1\wedge L_2\rangle$ in \eqref{eq:regular-lefschetz-convolution}.
For the left disk arc $\epsilon$ and a right cycle $\nu_2$ this term is
$(L_2\nu_2)_{\rho'}-(L_2\nu_2)_\rho$. Thus the disk joins at stays and
the handle joins both realize the cell's convolution by oriented gluing
\cite[\S6.2, (6.5)--(6.6), and Proposition~6.5]{mellit2025}.

\smallskip\noindent\emph{The reduced intersection form.}
After all joins the boundary permutation is the identity. We may reduce
the permutation model at the moment of its identity point, since the
differentials and logarithmic forms are translation invariant. On the
glued surface $\Sigma$, the relative homology sequence identifies
$\ker L_\Pi$ with $H_1(\Sigma;\mathbb R)$. Each boundary circle has one
black mark, so its full boundary class is $J_\Pi(e_\rho)$ for that label.
Capping the circles by disks therefore identifies
$\ker L_\Pi/\im J_\Pi$ with the first homology of the capped surface.
Absolute cycles can be represented outside the collar where the rotation
acts. On these cycles $\Omega_\Sigma$ is oriented intersection, and its
unhalved antisymmetrization is twice that pairing. With the normalization
of Proposition~\ref{prop:permutation-pairing} the reduced form is the
intersection form itself, nondegenerate on each capped component
\cite[(6.8)--(6.9) and Proposition~6.6]{mellit2025}.

All the maps for a handle preserve $V\oplus V^\perp$. For a stay the
space $(s_\beta-1)\Pi$ splits as $(s_\beta-1)V\oplus(s_\beta-1)V^\perp$.
Its first term is precisely the geometric coroot line in its moment
coordinate. Both the six handle pairings and the cross term in
\eqref{eq:regular-lefschetz-convolution} pair the two summands to zero.
The moments, the actions with their suffix twists, and hence the
reductions split. In particular
\[
 \frac{\ker L_\Pi}{\im J_\Pi}
   =\frac{\ker L_V}{\im J_V}\ \mathbin{\oplus^\perp}\
     \frac{\ker L_{V^\perp}}{\im J_{V^\perp}} .
\]
A vector in the radical of the geometric summand would annihilate the
entire capped-surface homology. The form on the torus of $S$ is therefore
nondegenerate.
\end{proof}

\begin{theorem}\label{thm:regular-lefschetz}
Let $G$ be simply connected and simple and $g\geq1$. On a nonempty open of regular semisimple $t\in T$, put $Y_t=D_t/\!/T$ and $D=(2g-2)\dim G+2b$. Let $\omega$ be the surface symplectic class for the adjoint trace form. For $j\geq0$ and $m\in\mathbb Z$, cup product induces isomorphisms
\[
 \omega^j:\Gr^W_{D-2j}H^m(Y_t,\CC)
 \longrightarrow \Gr^W_{D+2j}H^{m+2j}(Y_t,\CC).
\]
\end{theorem}

\begin{proof}
We first compute the compactly supported weight gradeds of a stratum.
Localization assembles their Lefschetz isomorphisms on $\widetilde Y_t$. The Thom
isomorphism and duality then determine the center on $Y_t$.

\smallskip\noindent\emph{The center on a stratum.}
Take $t\in T_{\mathrm{gen}}$ and a stratum component
$S=H\times(\mathbb A^a/F)$ with $H=(\CC^\times)^c$. The algebra
$H^*(H)$ is exterior on $H^1(H)=\QQ(-1)^c$. The periods of a logarithmic
two-form on products of cocharacter circles are $(2\pi i)^2$ times its
cocharacter pairings. Lemma~\ref{lem:regular-lefschetz-cell-form} thus
gives a symplectic element of $\bigwedge^2 H^1(H,\CC)$.
In a symplectic basis, wedge by this element and contraction by its
inverse bivector give the exterior $\mathfrak{sl}_2$ action, with grading
$k-c/2$ on $\bigwedge^k$. Its $j$th Lefschetz power identifies exterior
degrees $c/2-j$ and $c/2+j$.

Torus duality gives
\[
 H_c^{c+k}(H)=\bigl(\textstyle\bigwedge^{c-k}H^1(H)\bigr)^\vee(-c),
 \qquad 0\leq k\leq c .
\]
This group has weight $2k$, and cup product on it is transpose to cup
product on ordinary cohomology. Finite averaging and complex orientation
give $H_c^{2a}(\mathbb A^a/F)=\QQ(-a)$ as the only affine contribution.
Tensoring shifts degree and weight by $2a$. Thus on $H_c^*(S,\CC)$ the
$j$th power identifies weights $2M-2j$ and $2M+2j$ with degree shift
$2j$, where Theorem~\ref{thm:regular-cells} gives the same half-weight
center $M=a+c/2=2gb+(g-1)r$ on every piece.

\smallskip\noindent\emph{Localization with a common center.}
By Theorem~\ref{thm:regular-cells}, $H^2(Y_t)$ is Hodge--Tate. Its third
Hodge step vanishes by the form-degree filtration in degree two, so all
its diagonal types $(k,k)$ have $k\leq2$. Thus $\omega\in W_4H^2(Y_t,\CC)$.
Cup product on compact supports respects the weight filtrations. Cupping
with $(\pi_t^*\omega)^j$ gives maps from grade $2M-2j$ to grade $2M+2j$,
depending only on the weight-four symbol of $\pi_t^*\omega$.

Let $Z_{i-1}\subset Z_i$ be successive closed terms in the filtration
and put $S_i=Z_i\setminus Z_{i-1}$. Apply
Proposition~\ref{prop:weight-strictness} to the exact sequence
\[
 H_c^{m-1}(Z_{i-1})\longrightarrow H_c^m(S_i)
 \longrightarrow H_c^m(Z_i)\longrightarrow H_c^m(Z_{i-1})
 \longrightarrow H_c^{m+1}(S_i).
\]
Take grade $2M-2j$ in this row and grade $2M+2j$ in the row with degrees
increased by $2j$, after complexification. Cup by the global class
commutes with all arrows, including the boundary maps since its degree
is even. The two maps on $S_i$ are isomorphisms by the stratum calculation
and finite direct sums. The two on $Z_{i-1}$ are isomorphisms by
induction from the empty set. The five lemma gives the middle isomorphism,
and induction gives compact-support Lefschetz on $\widetilde Y_t$.

\smallskip\noindent\emph{The Thom twist and ordinary duality.}
In the quotient charts in the proof of Theorem~\ref{thm:regular-cells},
$D_t$ is a smooth level of the commutator product and the $T$-orbits
are closed with finite stabilizers. The level has codimension $\dim G$
in $G^{2g}$, so $\dim Y_t=(2g-1)\dim G-r=D$.
Exponentiation identifies $U$ with $\Lie U$
$T$-equivariantly. Over the quotient stack $[D_t/T]$ the enlargement
is consequently a vector bundle of rank $b$. Its Thom class is invariant
in each finite quotient chart because all stabilizers act complex linearly.
Taking rational invariants gives the Thom isomorphisms on the coarse
spaces, which agree on overlaps by the complex orientation. They give
\[
 H_c^{m+2b}(\widetilde Y_t)\simeq H_c^m(Y_t)(-b)
\]
and intertwine cup by $\pi_t^*\omega$ and by $\omega$. The half-weight
center on $H_c^*(Y_t)$ is therefore
\[
 M-b=(2g-1)b+(g-1)r=D/2 .
\]
Finally the smooth finite quotient charts give the rational orbifold
duality pairing $H^m(Y_t)\otimes H_c^{2D-m}(Y_t)\to\QQ(-D)$.
It pairs ordinary weight $w$ with compact-support weight $2D-w$ and
transposes cup powers. After complexification, the compact-support
isomorphism from degree $2D-m-2j$ and weight $D-2j$ to degree $2D-m$
and weight $D+2j$ transposes to the asserted ordinary isomorphism.
\end{proof}

\section{Specialization of the flagged Hodge family}\label{sec:05-specialization}

We retain the notation for a simple factor. When the Cartan projection of a logarithmic residue specializes to the scalar value, its derived part can still be nilpotent. The choice of a Borel whose nilradical contains this part gives a projective map. We use it to realize scalar intersection cohomology in ordinary cohomology and to compare this realization at the Higgs and Betti endpoints.

\begin{proposition}\label{prop:meromorphic-moduli}
For a smooth projective family of complex curves with relative effective marking divisor and split connected reductive structure group of fixed degree, the stack of semistable meromorphic $\lambda$-connections has a quasi-projective adequate moduli space. The semistability test uses invariant weighted parabolic reductions. For a principal meromorphic Higgs bundle, semistability implies semistability of the associated adjoint Higgs bundle. A family in the full stack over a discrete valuation ring with semistable generic fiber admits semistable reduction after finite extension.
\end{proposition}

The extension over a valuation ring will be applied to the unweighted scaling family \cite[Theorem~2.27, Corollary~2.33 and Proposition~4.48]{fernandezherrero2025}.

\begin{proposition}\label{prop:local-quotient}
Let a noetherian algebraic stack over an algebraically closed field have affine diagonal and a good moduli space. At a closed point with linearly reductive stabilizer there is an étale local presentation over the good moduli space by the quotient of an affine scheme by that stabilizer.
\end{proposition}

These Cartesian charts give an invariant section algebra for the flag polarization \cite[Theorem~4.12]{alper2020}.

\begin{proposition}\label{prop:positive-twist}
Let $g\geq2$, let $G$ be connected and reductive over $\CC$, and let $D$ be a fixed line bundle on $C$ of degree at least $2g-2$. The coarse semistable $D$-valued Hitchin morphism in each topological type is proper and surjective. For $D=K_C$ every fiber has pure dimension $(g-1)\dim G+\dim Z(G)$ and the total dimension is twice this number.
\end{proposition}

We will embed the moving twist $K_C(x)$ in a fixed line of high degree to apply the properness assertion \cite[Propositions~3.27(ii) and~3.28(i)]{decataldo2025}.

\begin{proposition}\label{prop:semiprojective-fibers}
Let $Y$ be smooth quasi-projective with a $\CC^\times$-action whose fixed locus is proper and in which every point has a zero limit. For a smooth surjective equivariant morphism $Y\to\mathbb A^1$ of positive weight, restriction to any parameter fiber induces an isomorphism on ordinary rational cohomology.
\end{proposition}

The smooth one-parameter restriction theorem uses the attracting strata of the scaling action \cite[Theorem~1.3.1 and Corollary~1.3.3]{hausel2015}.

\begin{proposition}\label{prop:parahoric-cotangent}
For a simple simply connected group over a smooth projective complex curve of genus greater than one with one parahoric point, the stack of parahoric bundles is very good and its cotangent stack is irreducible.
\end{proposition}

The parahoric at a full flag is an Iwahori. The irreducibility assertion concerns its entire cotangent stack \cite[Theorem~7 and proof of Theorem~10(ii)]{baraglia2019}.

\begin{proposition}\label{prop:regular-singular}
A choice of representatives of logarithmic exponents modulo $\mathbb Z$ determines the regular-singular extension of a flat vector bundle across a normal crossings divisor. At a puncture with no nonzero integral difference between distinct residue eigenvalues, the local monodromy is conjugate to the exponential of $-2\pi i$ times the residue.
\end{proposition}

We use the exponent convention of the logarithmic extension, including its nilpotent part \cite[Chapter~II, Proposition~5.4, Remark~5.5(ii), Corollary~5.6 and Theorem~5.9]{deligne1970}.

\begin{proposition}\label{prop:complex-puncture}
The incidence of an element in a parabolic of prescribed type with prescribed Levi conjugacy class carries the complex quasi-Hamiltonian structure whose group-valued moment is that element. In the nonresonant logarithmic case, the corresponding local monodromy is conjugate to the exponential of the exponent with the connection sign convention.
\end{proposition}

For a Borel the Levi conjugacy class is a point of the abstract Cartan \cite[Theorems~A, B and~9]{boalch2011}.

\begin{proposition}\label{prop:quasi-hamiltonian}
For quasi-Hamiltonian spaces of a compact group, inversion of the moment map negates the two-form, and fusion multiplies the moment maps. At a regular level, reduction with finite stabilizers yields a symplectic orbifold. The fused doubles yield the handle commutator moment.
\end{proposition}

The inversion formula fixes the sign of the puncture factor relative to the handle word \cite[Proposition~4.4 and Theorems~5.1, 6.1 and~9.3]{alekseev1998}.

\begin{proposition}\label{prop:harmonic-sections}
For semisimple local systems on a smooth projective complex variety, the harmonic metric defines preferred sections of the twistor family. On the coarse general linear moduli they identify the Hodge family topologically over the parameter line with the product with its Higgs fiber.
\end{proposition}

We use the product given by the preferred sections to identify the two restrictions on scalar cohomology \cite[Section~4]{simpson1997}.

\begin{proposition}\label{prop:harmonic-gerbe}
On a connected smooth proper complex Deligne--Mumford stack the harmonic correspondence between semisimple local systems and polystable Higgs objects with vanishing rational characteristic classes induces a homeomorphism of the corresponding coarse spaces. The correspondence is compatible with tensor operations and extension of structure group.
\end{proposition}

Tensor compatibility retains the specified central inertia on the root gerbe \cite[Theorems~6.10, 8.8 and~9.7]{simpson2011}.

\begin{proposition}\label{prop:symplectic-singularities}
For $g\geq2$ and a complex almost simple group, each component of a nonempty central-relator character variety is a normal symplectic singularity of dimension $(2g-2)\dim G$. The regularly stable locus is smooth and dense.
\end{proposition}

This supplies the dimension and the dense open on which we normalize the scalar maps \cite[Corollaries~4.5, 5.10, 5.11 and Proposition~6.1]{shu2025}.

\begin{proposition}\label{prop:projective-hodge}
For a projective morphism, the direct image of a polarizable pure Hodge module decomposes into shifted polarizable pure perverse cohomology objects, with the corresponding shifts in weight. An ample relative class induces hard Lefschetz between their opposite perverse degrees.
\end{proposition}

For a semismall map from a rational homology manifold the support bounds put this decomposition in a single perverse degree \cite[Theorem~5.3.1]{saito1988}.

\begin{proposition}\label{prop:strict-support}
A polarizable variation of pure Hodge structure on a smooth dense open extends uniquely as a polarizable pure Hodge module with the given strict support. On a smooth algebraic base a mixed Hodge module with shifted local system realization is a graded-polarizable admissible variation of mixed Hodge structure.
\end{proposition}

We use the strict-support extension for the scalar summand and the variation on the Cartan for the ordinary Betti cohomology \cite[Theorems~3.21 and~3.27]{saito1990}.

\begin{proposition}\label{prop:complex-fusion}
For a connected complex reductive group, the internally fused double has the commutator as moment. Fusion multiplies the moments and adds the invariant Maurer--Cartan cross term to the two-form. Smooth reduction at the identity has a holomorphic symplectic form.
\end{proposition}

The double and its fusion formulas use algebraic invariant forms on the complex group \cite[Section~2, Example~2.4 and Theorems~2.6--2.7]{boalch2014}.

\begin{proposition}\label{prop:good-moduli-descent}
For a good moduli morphism from a locally noetherian Artin stack, a vector bundle descends if and only if its geometric stabilizer acts trivially at every closed orbit. A closed substack has a good moduli morphism to its scheme-theoretic image.
\end{proposition}

In particular a closed condition of divisibility on Higgs fields can be imposed on a good moduli space \cite[Lemma~4.14 and Theorem~10.3]{alper2013}.

\begin{proposition}\label{prop:enhanced-hodge}
The enhanced mixed Hodge module formalism on complex schemes is functorial for diagrams. Rational realization is compatible with pullbacks and, on bounded-below constructible objects, ordinary direct images by morphisms of finite type.
\end{proposition}

The diagram functoriality will retain the complexes and their restriction maps on multiple intersections of marking charts \cite[Section~2.1 and Proposition~4.2.6]{tubach2025}.

\begin{proposition}\label{prop:symplectic-fibers-smooth}
Let $Y\to Z$ be a projective symplectic resolution of a complex symplectic singularity. The morphism is semismall, and the reduced point fibers have no odd cohomology. Their even cohomology is pure of Hodge type $(a,a)$ in degree $2a$.
\end{proposition}

This gives the fiber bound for smooth symplectic resolutions \cite[Lemmas~2.9 and~2.11 and Theorem~2.12]{kaledin2006}. We will obtain the bound on the flag quotient by comparing the cotangent forms on two lifts of the same unweighted point.

\begin{construction}\label{constr:flag-family}
For $g\geq2$ and the simple scalar pair $(X_z,B_z)$ let $\epsilon=\exp(2\pi i/n_z)$ and $H=(G\times\mathbb G_m)/\langle(z,\epsilon^{-1})\rangle$. The central inclusion is $\iota:\mathbb G_m\to H$, and the abelianization is induced by the $n_z$th power. Let $x:S\to C$ be a connected component of the finite étale cover obtained by taking $n_z$th roots of $\mathcal O_C(x-p)$ in $\Pic^0(C)$. Allow $x$ also to be a single fixed mark when no integration is used. Write $Y_{\lambda,u}$ for the tiny generic rational-weight, full-Borel coarse moduli of logarithmic $H$-valued $\lambda$-connections at $x$ with prescribed abelianization $(\mathcal O_C(x),\lambda d_x)$ and ordered residue $-\lambda\,d\iota(1)/n_z+u$, $u\in\Lie T$. Here $d_x$ makes the canonical meromorphic section horizontal. The notation for a moving mark includes $S$ in the total space.
\end{construction}

Put $\Lambda=\mathbb A^1\times\Lie T$. A parameter fiber fixes
$(\lambda,u)\in\Lambda$ and retains $S$. We will also take the whole
construction over a single $s\in S$, in which case all restriction maps
use that same marking. The ordered residue is the image of the residue
in the Cartan quotient of the chosen Borel. The abelianization includes
an isomorphism to the specified line with its operator.

We first identify the scalar locus, where the whole derived residue
vanishes. Write $\chi_H:H\to\mathbb G_m$ for abelianization. We have
$\chi_H\iota(a)=a^{n_z}$ and $\iota(\epsilon)=z$. At $p$, pull an
$H$-bundle with its specified abelianization back to the gerbe of roots
of $\mathcal O_C(p)$. Tensor it centrally by the inverse of the
tautological root. The resulting abelianization is canonically trivial
and gives a $G$-bundle with the prescribed central inertia. Tensoring
back gives a bundle with trivial inertia, which descends to $C$. These
operations preserve reductions to parabolics since the center acts
trivially on their flag varieties. The root carries the divided
$\lambda$-connection with residue $-\lambda/n_z$. Removing it on the
scalar locus gives a holomorphic operator on the gerbe. Off $p$ use the
trivial root whose unit raises to the canonical section of
$\mathcal O_C(p)$. This unit is horizontal, so tensoring preserves each
lifted handle holonomy. At $\lambda=1$ the positive peripheral loop has
holonomy $\exp(2\pi i\,d\iota(1)/n_z)=z$.

Let $\Delta\subset C\times S$ be the moving graph and
$\Delta_p=\{p\}\times S$. The Poincaré line for the chosen Picard root
gives a line $\mathcal D$ on $C\times S$ with
$\mathcal D^{n_z}=\mathcal O(\Delta-\Delta_p)$ up to a line from $S$.
It carries the relative divided divisor connection, with residues
$-1/n_z$ at $\Delta$ and $1/n_z$ at $\Delta_p$. Tensor by
$\iota(\mathcal D)$, with this operator multiplied by $\lambda$, to
move a scalar object from $p$ to $x(s)$. At a coincidence of the two
points the divisor terms cancel. Locally trivializing the line from
$S$ defines this operation and its inverse with the prescribed
abelianizations. On overlaps a change of trivialization is a base unit
and has an étale local $n_z$th root, giving a central isomorphism.
The inverse coarse maps therefore glue. Denote the fixed-mark scalar
Hodge family by $\mathcal X\to\mathbb A^1$. The moving scalar locus is
$S\times\mathcal X$. For a fixed scalar object, its fixed-pole
holonomies are constant on isotopies of lifted handles avoiding the
poles. The correcting line contributes holonomies in $\mu_{n_z}$,
locally constant in a marking chart. Thus the scalar product
coordinates are flat in the Betti marking charts.

\begin{lemma}\label{lem:specialization-quotient}
Let $g\geq2$ and take a simple scalar pair with the marking and
abelianization of Construction~\ref{constr:flag-family}. For a
sufficiently small generic rational weight in the positive chamber,
the morphism forgetting the flag and taking the unweighted
$S$-equivalence class is projective over the ordered parameters.
Weighted semistability equals stability, with finite stabilizers at
fixed abelianization. Over a regularly stable scalar object its fiber
is the full variety $G/\Borel$.
\end{lemma}

\begin{proof}
We construct the projective quotient and identify its numerical
criterion at a closed unweighted orbit.

\emph{The projective quotient.}
Proposition~\ref{prop:meromorphic-moduli} applies to $H$ and the
relative effective divisor $\Delta$. In characteristic zero the
unweighted moduli morphism is good. One can fix the abelianization
étale locally on the rank-one moduli. Indeed, tensoring by a central
line changes the abelianization by its $n_z$th power. On the Picard
variety the power map is étale and surjective. On the differences of
rank-one operators with prescribed residue it multiplies holomorphic
one-forms by $n_z$. Thus the rank-one variations split off locally.
At the specified line, prescribing its isomorphism removes the scalar
automorphisms up to the finite kernel of the power map. The scalar
torus acts trivially on the underlying moduli and on flags. This gives
the same unweighted coarse fiber with the specified abelianization.

Over the unweighted semistable stack times $\Lie T$ take the flag
bundle at the graph. Preservation of the Borel and the prescribed
Cartan projection are closed conditions on it. Choose a regular
dominant character $\theta$ in the root lattice and let $\mathcal L$
be the ample flag line with fiber character $-\theta$ at the
reference Borel. It is trivial in the central $\iota$-direction. The diagonal of the
unweighted stack is affine. In a faithful representation the equations
on a pair of bundle maps over the proper curve say that they are
mutual inverses and preserve the tensors, operator and abelianization.
In an affine chart of Proposition~\ref{prop:local-quotient} write
the stack as $[V/K]$, with $K$ reductive, and the closed flag
incidence upstairs as $D_V$. The quotient over $V/\!/K$ is
\[
 \operatorname{Proj}_{\,V/\!/K}
 \bigoplus_{a\geq0}\Gamma(D_V,\mathcal L^a)^K .
\]
The section algebra is of finite type after passing to a Veronese
subalgebra, as is its reductive invariant algebra. Its degree-zero
part is finite over the coordinate ring of $V/\!/K$. Indeed
$\Gamma(D_V,\mathcal O)$ is a finite module over $\Gamma(V,\mathcal O)$
by projectivity, and taking reductive invariants of a finite
equivariant module gives a finite module over the invariant ring.
A further Veronese is generated in degree one over its degree-zero
part. These are the local algebras obtained by
pushing the flag section algebra to the good moduli space. Invariants
commute with étale base change, so the relative Proj glues and is
projective, including over strictly polystable unweighted points.

\emph{The weight inequalities.}
Use the sign in which the ordinary degrees of compatible maximal
parabolic character lines of an unweighted semistable object are
nonpositive. For each type take an integral positive multiple of the
fundamental character trivial on $\iota(\mathbb G_m)$. Each nonzero
degree in these tests has absolute value at least one. There are
finitely many tests and relative Weyl positions. Choose $\theta$ off
all the hyperplanes
$\langle w\theta,\nu_i\rangle=0$, where $\nu_i$ ranges over the
fundamental maximal-parabolic cocharacter rays and $w\in\Weyl$.
Scale $\theta$ by a positive rational number so that the absolute
correction in every integral degree test is less than one.
All strict ordinary inequalities retain their signs.

A filtration in the unweighted stack is a compatible parabolic
reduction with a cocharacter in its Levi center. Its graded object
lies in the semistable stack precisely when its active maximal
parabolic degrees vanish. In one direction the graded object has
compatible opposite parabolics, which force both signs of each degree
to be nonpositive. In the other direction, a destabilizing character
for the Levi would also destabilize a refinement of the original
reduction. Adding a large multiple of the original parabolic
character makes the refining character dominant without changing
its positive degree. Thus the Levi is semistable of central slope
zero. A canonical destabilizing reduction of the graded object
would be preserved by its grading torus. Restriction of its
character to the centralizer Levi then gives a Levi parabolic
character of the same positive degree, since the central degrees
are zero. This proves semistability of the graded object.
These zero-degree filtrations are exactly the ones tested by relative
Hilbert--Mumford on the semistable quotient charts. In fact a
filtration has constant image in the good moduli space and lifts
after the Cartesian étale base change. The flag extends over its
limit by projectivity. The weight on the limiting flag line is
$-\langle w\theta,\nu\rangle$. Semistability requires this weight to
be nonnegative, giving the parabolic inequality
$\langle w\theta,\nu\rangle\leq0$ at ordinary degree zero. Passing
to a power of $\mathcal L$ has no effect on its sign.
In a common chamber $\nu$ is a positive combination of the active
maximal rays. Semistability gives the required weak sign on each
ray, and genericity makes each of these signs strict. Thus every
semistable point is stable with finite stabilizer at fixed
abelianization.

The geometric points of a fiber of the Proj consist of all stable
flagged objects whose underlying graded is the given polystable
object, up to isomorphism. This includes flags on extensions in its
$S$-equivalence class. When the unweighted object is regularly stable
its class is already a single orbit and all compatible flags pass the
weight test. For scalar residue every flag is compatible, and the
central stabilizer fixes each flag.
\end{proof}

\begin{lemma}\label{lem:specialization-restriction}
For $g\geq2$ and a simple scalar pair in
Construction~\ref{constr:flag-family}, the stable stack is smooth over
$S\times\Lambda$ of relative dimension $2R+2b$. With $S$ retained or
with a single fixed mark, restriction from the whole coarse family
to the inverse image of any point of $\Lambda$ or any line through
its origin is an isomorphism on rational cohomology.
\end{lemma}

\begin{proof}
We compute the deformation complex at zero, establish the existence
of scaling limits, and compare the attracting strata with their
intersections with each parameter fiber.

\emph{Smoothness at zero.}
At a fixed mark $x(s)$ write $\mathcal P$ for sections of the derived
adjoint bundle with value in the flag Borel and $\mathcal N$ for those
with value in its nilradical. For a Higgs field $\varphi$ at
$(\lambda,u)=(0,0)$ the relative deformation complex is
\[
 \mathcal P\xrightarrow{[\varphi,\,\cdot\,]}
 \mathcal N\otimes K_C(x(s))=\mathcal P^\vee\otimes K_C .
\]
The equality uses the adjoint trace form and the fact that the
annihilator of a Borel is its nilradical. The central summand has
been removed by the specified abelianization. Infinitesimal
automorphisms vanish by Lemma~\ref{lem:specialization-quotient}.
Duality of the complex and Serre duality give vanishing of its
second hypercohomology. To lift over a parameter thickening, lift
the marked bundle and flag on the curve and choose local operators
of the prescribed symbol and diagonal residue in adapted frames.
Their differences on overlaps give an error in
$H^1(\mathcal P^\vee\otimes K_C)$, which is killed by a change of gluing
in $H^1(\mathcal P)$ by the vanishing just proved. Since
$\chi(\mathcal P)=(1-g)\dim G-b$, the relative dimension is
$-2\chi(\mathcal P)=2R+2b$.

There are points over zero for every mark and $z$. A Coxeter element
$w$ has no fixed vector on the real root space, so $a\mapsto
a w(a)^{-1}$ is surjective on the compact maximal torus. Choosing a
lift of $w$ gives a single commutator equal to $z$. Complete this
tuple with identity handles. Proposition~\ref{prop:symplectic-singularities}
now gives regularly stable scalar tuples, and
Proposition~\ref{prop:harmonic-gerbe} gives their regularly stable
Higgs partners. Every flag above such a partner supplies a point
by Lemma~\ref{lem:specialization-quotient}.

\emph{Scaling and the fixed locus.}
Scale the operator, $\lambda$ and $u$ together, keeping the mark
fixed. The unweighted scaling orbit extends in the full stack by
scaling on the original bundle. Its generic fiber is semistable,
so Proposition~\ref{prop:meromorphic-moduli} gives semistable
reduction after finite extension. The abelianization persists by
separatedness. Projectivity in Lemma~\ref{lem:specialization-quotient}
then extends the flagged orbit in the coarse space. In a projective
embedding the original orbit and its ramified base change have the
same limiting point. The complement of the relative smooth locus is
closed and invariant. It has closed coarse image since the stack
has finite inertia and the stable geometric quotient has the orbit
topology. Any point there would have a limit
over zero in that image. This proves smoothness everywhere, and the
open image at zero and scaling give surjectivity in the parameter
directions.

A fixed point lies over $(0,0)$ in the nilpotent logarithmic Hitchin
fiber. To see properness as the mark varies, choose a fixed line $D_0$
of sufficiently high degree on $C$. Locally on $S$ there is an
inclusion $K_C(\Delta)\hookrightarrow D_0$ on the family. Base change
for the sections of $D_0\otimes K_C^{-1}(-\Delta)$ gives a section
nonzero on each curve fiber after shrinking. Its zero divisor is
finite flat over this open. Multiplication identifies logarithmic
Higgs fields with $D_0$-valued fields vanishing along that divisor, a
closed condition. Division preserves compatibility of saturated
parabolic reductions, since it can be checked on the complement of
the divisor. The degrees of the reductions agree. Hence this gives a
closed good moduli image by Proposition~\ref{prop:good-moduli-descent}.
Multiplication on invariant coefficients uses the corresponding
powers of the section. The nilpotent fiber is a closed part of the
fixed-$D_0$ nilpotent fiber times this open, with the closed
abelianization constraint. Proposition~\ref{prop:positive-twist}
and the projective flag quotient give properness over $S$. Since $S$
is proper, the fixed locus is proper as well.

\emph{Restriction on an attracting stratum.}
We give the orbifold and several-parameter argument for the
restriction principle in Proposition~\ref{prop:semiprojective-fibers}.
The attracting strata admit a finite filtration by open unions, each
new stratum closed in the next union. Indeed one can order the first
nonzero weight coordinates in an equivariant projective embedding
using a linearized ample power, and separate the fixed components
of each weight. Existence of the limits keeps these strata in the
quasi-projective space. At a fixed point the identity component
of the group of lifts of scaling is isogenous to the torus and
centralizes the finite inertia. Its action lifts to a smooth
orbifold chart at the point. Averaging coordinates over its
circle and the inertia linearizes their action at the point.
Holomorphic continuation gives equivariance for scaling wherever
the chart is defined. Write its weight spaces as $V^-,V^0,V^+$.
Over a small fixed neighborhood in $V^0$ the attracting coordinates
are precisely those in $V^+$. Their entire spaces are obtained by
scaling a small positive vector into the chart and then scaling
back. A negative coordinate cannot have a zero limit in the chart.

On $V^+$ the map to $\Lambda$ is homogeneous of a common positive
weight $k$ after the torus cover. Its Taylor series is a polynomial
linear in the weight-$k$ variables, plus terms in lower positive
weights. Smoothness gives a surjection from the weight-$k$ summand
to $\Lambda$ at every point of the fixed neighborhood. Choose a
local right inverse and average it over inertia, which acts
trivially on $\Lambda$. Solving for these variables exhibits each
level on the stratum as affine spaces in the other variables and the
kernel, modulo finite inertia. The inverse image of a line has the
same description with one free parameter. These local products
contract over the fixed neighborhood. Thus pullback from the fixed
component identifies the ordinary cohomology of the stratum with
that of each restriction. The stratum is transverse to the level
or line by the same surjection. Its complex normal bundle has the
same rank after restriction. The Thom isomorphism and transverse
base change on finite charts pass to rational invariants. The
Gysin sequences for the successive open unions therefore identify
the restriction maps on the whole spaces by induction. The
argument applies over $S$ and after fixing $s$.
\end{proof}

For the Betti construction write $K=\prod_{i=1}^g[A_i,B_i]$ for the
peripheral word. A point of the incidence consists of a handle tuple
and a Borel $P$ with $K\in P$ and Cartan projection $t\in T$.
Take the quotient for the flag polarization of
Lemma~\ref{lem:specialization-quotient} by simultaneous conjugation.
Denote this family at a fixed mark by $p_{\rm B}:\mathcal B\to T$.
The quotient is algebraic since the incidence is closed in the product
of the affine tuple and parameter space with $G/\Borel$. A cocharacter $\nu$ has a
limit on the tuple exactly when all handles belong to its parabolic
$P(\nu)$. The flag always has a limit, with line weight
$-\langle w\theta,\nu\rangle$ in the relative position $w$. Testing
the maximal rays in a common chamber shows again that semistability
equals stability.

\begin{lemma}\label{lem:specialization-logarithm}
Let $g\geq2$, fix a simple scalar pair and a mark, and set $\lambda=1$
in Construction~\ref{constr:flag-family}. On a neighborhood of $u=0$
identified with a neighborhood of $z$ by $t=z\exp(-2\pi i u)$,
logarithmic monodromy gives an analytic isomorphism to the weighted
Betti incidence. It commutes with forgetting the flag and taking the
unweighted class. The ordinary cohomology sheaves of $p_{\rm B}$ are
local systems there, and the canonical ordinary base-change maps are
isomorphisms.
\end{lemma}

\begin{proof}
We construct the comparison in families, check the same weight
inequalities on both sides, and use relative duality to compute the
ordinary stalk maps.

\emph{The logarithmic lattice.}
Choose a faithful direct sum of irreducible representations of $H$.
Shrink the Cartan polydisk so that the derived weights lie in a
logarithm window about zero and all their differences within each
summand have absolute value less than $1/2$. The fixed
central term acts by a scalar on each summand. In a local coordinate
$v$ and an adapted frame write the operator as $d+A(v)\,dv/v$, where
$A(v)=A_0+\sum_{j\geq1}A_jv^j$. The gauge
$U(v)=1+\sum_{m\geq1}U_m v^m$ to constant residue satisfies
\[
 (m+\operatorname{ad}(A_0))U_m
       =-\sum_{j=1}^m A_j U_{m-j},\qquad U_0=1 .
\]
All these operators on the endomorphism blocks are invertible.
The nilpotent part of $A_0$ changes none of their eigenvalues.
Locally in the connection parameters choose positive constants
$c,\rho$ with $\|A_j\|\leq c\rho^{-j}$. The inverses have norm at
most $c'/m$ for a common $c'>0$. The Neumann series gives this bound for
$m>2\sup\|\operatorname{ad}(A_0)\|$, and holomorphic invertibility
gives it for the finitely many smaller $m$ after shrinking. The
coefficients of $(1-v/\rho)^{-cc'}$ majorize $\|U_m\|$ by the
recursion. The gauge therefore converges holomorphically in $v$ and
in parameters even when the Jordan type changes. To see that its
values lie in $H$, use successive formal gauges $\exp(v^m X_m)$ to cancel the
order-$m$ term with $X_m\in\Lie H$, by invertibility of the same
operator on $\Lie H$. Uniqueness of the matrix solution identifies
its Taylor series with this formal group-valued gauge. At $v=0$
it is the identity on the chosen flag.

For the inverse let $M$ denote peripheral monodromy. In the chosen
window the residue in $H$ is
\[
 -\frac{d\iota(1)}{n_z}
       -\frac{1}{2\pi i}\log(z^{-1}M).
\]
The logarithm with $\log(1)=0$ is holomorphic by functional
calculus on the entire generalized eigenspaces. In any parabolic
containing $M$, take the Jordan decomposition of $z^{-1}M$.
The chosen toral logarithm of its semisimple part and the finite
nilpotent logarithm of its unipotent part both lie in the parabolic
Lie algebra. Their sum is the required logarithm. The Cartan
projection in the chosen Borel is consequently the prescribed one.
Gluing this constant-residue model to the punctured flat bundle on
an annulus gives the inverse lattice in families. Isomorphisms
intertwine the logarithms and extend. Every flat parabolic
reduction on the punctured curve extends in this model by its
logarithm-invariant parabolic at the pole, and restriction recovers
the flat reduction. A coordinate centered on the moving graph gives
the same construction locally over a marking chart. This proves the principal, flagged family comparison
with the exponential convention of Propositions~\ref{prop:regular-singular}
and~\ref{prop:complex-puncture}.

\emph{The common stability test.}
For an existing invariant maximal parabolic reduction let $\eta$ be
its integral test character trivial on the central line. The induced
logarithmic line connection has degree equal to minus the sum of its
residues, hence
\[
 \deg E_{\eta}=-\langle\eta,w u\rangle
\]
with $w\in\Weyl$ representing the relative position of the parabolic
and flag. Indeed its
character factors through the Levi abelianization and kills the
nilpotent residue. Shrink the disk so that the absolute value on the
right is less than one for all the finitely many characters and
positions. Integrality forces degree zero for each reduction that
exists. Thus both stability tests use exactly its flag line weight,
also at $t=z$. The unweighted filtrations and their gradeds
correspond as well. Equivariance and the inverse construction give
the asserted isomorphisms of the coarse diagrams.

\emph{The canonical stalk map.}
Put $d=2R+2b$. By Lemma~\ref{lem:specialization-restriction}, a basis
of the degree-$i$ cohomology of the fixed-mark total Hodge family
restricts to a basis on every $(1,u)$ fiber. The analytic
isomorphism gives classes $\beta_1,\ldots,\beta_{a_i}$ on the
whole Betti family over the disk with this property. Cup product
and the complex orientation trace give
\[
 R^{2d-i}p_{{\rm B}!}\QQ\longrightarrow
       \underline{\QQ}^{\,a_i},\qquad
 \xi\longmapsto\bigl(\operatorname{Tr}(\xi\smile\beta_j)\bigr)_j .
\]
Compact-support base change identifies each stalk with compactly
supported fiber cohomology, and Poincaré duality identifies this
pairing with the dual of the chosen basis. The trace and duality
hold on a smooth orbifold submersion by complex orientation on
uniformizing charts and finite rational invariants. The displayed
map is therefore an isomorphism in every degree. Verdier duality
on the smooth disk identifies $R^i p_{{\rm B}*}\QQ$ with the dual
of $R^{2d-i}p_{{\rm B}!}\QQ$, a local system of rank $a_i$.
The canonical map from its stalk to $H^i(\mathcal B_t,\QQ)$ sends
the germs of the classes $\beta_j$ to a basis. It is surjective,
and both spaces have rank $a_i$, proving ordinary base change.
\end{proof}

\begin{lemma}\label{lem:specialization-full-fibers}
For $g\geq2$ and a simple scalar pair, let $q_\lambda$ be the
projective morphism of Lemma~\ref{lem:specialization-quotient} at a
fixed mark and $(\lambda,0)$. Then
\[
 \dim\bigl(Y_{\lambda,0}\times_{\im q_\lambda}Y_{\lambda,0}\bigr)
       =2R+2b .
\]
\end{lemma}

\begin{proof}
We bound the Higgs fiber product using its two cotangent forms.
Scaling transfers this bound to the other fibers.

\emph{The cotangent form on the full fiber product.}
At $\lambda=0$ the stack of strongly parabolic Higgs fields with
fixed abelianization is the cotangent stack of bundles with the
specified abelianization and flag. For the flag-adapted sheaf
$\mathcal P$ in Lemma~\ref{lem:specialization-restriction}, the
tangent space to the bundle stack in degree zero is
$H^1(\mathcal P)$, whose dual is the space of these Higgs fields.
The tautological one-form pairs a field with the deformation of the flagged bundle
by Serre duality. It is defined also at unstable objects. On the
stable orbifold its differential is the nondegenerate cotangent
form, equivalently the pairing of the self-dual deformation complex.

Let $E$ be an irreducible component of the reduced fiber product at
zero. At its general point lift both factors to smooth finite
uniformizing charts and take a component above $E$. Passing to a
further generically finite cover of this component and shrinking
its smooth locus gives a smooth parameter scheme $U$ carrying the
two families. We show that their tautological one-forms agree on
$U$. The two unweighted objects have the same polystable graded at
the geometric generic point. Take their filtrations to that
graded and identify the two limits. More explicitly, in an affine
chart of Proposition~\ref{prop:local-quotient}, one can specialize
each orbit to the closed orbit in its closure by a cocharacter,
after conjugation. This gives the Rees family of the filtration.
All choices, including the isomorphism of the closed objects, are
defined over a finite extension of the function field and spread
out after shrinking $U$. Extend the two flags along these families
by properness of the flag bundle. The incidence is closed, so the
limits are strongly parabolic flags on the same unweighted Higgs
field. Their weighted stability at the limit is immaterial for
evaluation of the tautological one-form.

Over the nonzero Rees parameter each flagged family is isomorphic
to its original family pulled back from $U$. Its tautological form
in the $U$ directions therefore specializes to that of its limiting
family, by regularity on the cotangent stack. It remains to compare
the two limiting flags. Shrink to a fixed relative position of the
two flags. A deformation of a bundle with this pair of flags is
represented in $H^1(\mathcal P_{12})$, where $\mathcal P_{12}$ has
value in the intersection of their two Borels at the mark. This
follows by using local frames for the pair, whose fixed-position
orbit is homogeneous with that intersection as stabilizer.
For the individual flags the maps on deformations are induced by
$\mathcal P_{12}\subset\mathcal P_1,\mathcal P_2$. Pulling the two
cotangent vectors back to $\mathcal P_{12}^\vee\otimes K_C$ gives
the same meromorphic Higgs field in both cases. Their Serre pairings
with every deformation of the pair agree. This proves the equality
of the one-forms and hence of their differentials on $U$.

Equality of rational differential forms descends along the
generically finite separable cover. Thus at its general smooth point
the lifted component above $E$ is isotropic for the difference of the
two symplectic forms on the product of the charts. The latter product
has dimension $2d$ for $d=2R+2b$, so $\dim E\leq d$. This tests
components above strictly polystable classes, including pairs with
different underlying extensions. The diagonal attains dimension $d$.

\emph{Specialization of the dimension bound.}
Form the relative fiber product along $u=0$ over the entire
$\lambda$-line at this mark. Division by $\lambda$ identifies its
restriction over $\mathbb G_m$ with the product of its fiber at one
and $\mathbb G_m$. For a component of dimension $e$ at one take
the closure of this product component. Each member of a pair has a scaling limit by
Lemma~\ref{lem:specialization-restriction}, and the two limits have
the same image by separatedness of the unweighted target. Hence the
closure meets the fiber at zero. On this irreducible closure of
dimension $e+1$, the zero parameter cuts a
nonempty effective Cartier divisor on the reduced structure. Its
dimension is $e$, so the Higgs bound gives $e\leq d$. The diagonal
again gives equality. This proves the assertion for all $\lambda$.
\end{proof}

\begin{lemma}\label{lem:specialization-harmonic-product}
Let $g\geq2$, fix a simple scalar pair $(X_z,B_z)$ and fix the mark
$p$. For the scalar Hodge family $\mathcal X$ of
Construction~\ref{constr:flag-family}, preferred harmonic sections
give a homeomorphism $X_z\times\CC\longrightarrow\mathcal X^{\rm an}$
over $\CC$. Its restriction at zero is the identity. Its restriction
at one followed by logarithmic monodromy is $\Psi$.
\end{lemma}

\begin{proof}
We construct the two directions on harmonic bundles with their
descent isomorphisms. We then check the topology of the quotient
by taking limits in unitary frames.

\emph{Harmonic representatives with descent.}
Remove the central divided operator as in
Construction~\ref{constr:flag-family}. Take a connected étale cover
of $C$ of degree $n_z$. The pullback of $\mathcal O_C(p)$ has a root
since it has degree $n_z$ and multiplication by $n_z$ on $\Pic^0$
is surjective. This gives a finite étale curve atlas of the root
gerbe. Take a Galois refinement $\widetilde C$ with deck group
$\Gamma$. A scalar object on the gerbe consists of an object on
$\widetilde C$ and isomorphisms from its deck pullbacks satisfying
the cocycle identity and the prescribed inertia condition.

Fix a maximal compact subgroup $K_G\subset G$ and a faithful
representation on a Hermitian space $V$ with $K_G=G\cap U(V)$.
On $\widetilde C$ write $\partial_A+\bar\partial_A$ for the unitary
connection of a harmonic representative, $\phi$ for its Higgs field
and $\phi^*$ for the metric adjoint. The preferred operators of
Proposition~\ref{prop:harmonic-sections} are
\[
 \bar\partial_\lambda=\bar\partial_A+\lambda\phi^*,
 \qquad D_\lambda=\lambda\partial_A+\phi .
\]
Here $\bar\partial_A\phi=0$ and $F_A+[\phi,\phi^*]=0$ are the
harmonic bundle equations. For a metric $k$ realizing these operators
let $\partial_{\lambda,k}$ denote the $(1,0)$ Chern operator of
$(\bar\partial_\lambda,k)$. It equals $\partial_A-\bar\lambda\phi$,
so the inverse on metric representatives is
\[
 \phi=\frac{D_\lambda-\lambda\partial_{\lambda,k}}{1+|\lambda|^2},
 \qquad
 \bar\partial_A=\bar\partial_\lambda-\lambda\phi^*,\qquad
 \partial_A=\partial_{\lambda,k}+\bar\lambda\phi .
\]
The formulas preserve direct sums. If a stable vector Higgs summand
had strictly semistable value at $\lambda$, take the preferred
sections through the stable factors of its graded there. Their
direct sum would have the same coarse value at $\lambda$.
Injectivity in Proposition~\ref{prop:harmonic-sections} would then
decompose the original stable summand at zero. Thus the formulas
take polystable vector representatives to polystable representatives.

To recover the extra structure, take a smooth section $\sigma$ of
an induced tensor or Hom bundle, using its induced operators and
$L^2$ norms. Integration by parts on the compact curve gives
\[
 \begin{aligned}
 \|\bar\partial_\lambda\sigma\|^2+\|D_\lambda\sigma\|^2
   &=(1+|\lambda|^2)
      \bigl(\|\bar\partial_A\sigma\|^2+\|\phi\sigma\|^2\bigr),\\
 \|\bar\partial_A\sigma\|^2+\|\phi\sigma\|^2
   &=\|\partial_A\sigma\|^2+\|\phi^*\sigma\|^2 .
 \end{aligned}
\]
The mixed terms in the first line cancel by $\bar\partial_A\phi=0$.
In the second line the commutator of the two covariant derivatives
contributes $F_A$, which cancels the commutator of the Higgs terms.
Thus every holomorphic $\lambda$-horizontal tensor or morphism is
$A$-parallel and intertwines both Higgs operators. This applies to
each defining tensor of $G$ and to each map from a deck pullback,
with the pulled-back harmonic data on its domain. These same maps
give the descent isomorphisms at every parameter, with the same
cocycle and inertia action.

In particular, start with a polystable scalar $\lambda$-object.
Its associated vector object on $\widetilde C$ is polystable.
At zero this follows by harmonic pullback. At nonzero $\lambda$
it follows by restricting reductive holonomy to a finite-index
subgroup and applying the representation. Use
Proposition~\ref{prop:harmonic-sections} on this vector object to
obtain a metric representative of its preferred section. By the
preceding identities its flat connection
$\partial_A+\bar\partial_A+\phi+\phi^*$ at one descends with the
specified $G$-tensors. The cover holonomy has finite index in
the gerbe holonomy, so their Zariski closures have the same
reductive identity component.
Proposition~\ref{prop:harmonic-gerbe} supplies a harmonic
$K_G$-reduction for this descended flat object. On pulling its
metric back, the identity between the two flat realizations at one
intertwines their unitary connections and Higgs operators by the
Hom calculation. Thus the new metric realizes the original
$\lambda$-object and makes the deck maps isometries. Conversely an
isomorphism at any $\lambda$ intertwines all the recovered data.
Its positive factor in the polar decomposition in $G$ is a
parallel automorphism commuting with both Higgs terms and the
descent data. Its unitary factor therefore gives the same
identification. This identifies coarse points with orbits of
$K_G$-valued gauges also at reducible objects. After quotienting
by gauges fixed at a reference frame, the remaining frame changes
form the compact group $K_G$.

\emph{The coarse topology at varying parameter.}
Smooth convergence of the operators, tensors and deck maps in
local frames gives convergence in the analytic coarse space.
A partition of unity in the frames realizes the vector bundles
as images of convergent smooth projections in a fixed trivial
bundle, so nearby smooth bundles can be identified. Choose a common
sufficiently positive twist
so that the limiting vector bundles used for the data are generated
by sections and have vanishing $H^1$. Nearby twisted Dolbeault
operators are still surjective on $(0,1)$-forms. A bounded right
inverse at the limit gives continuous projections onto their
kernels and hence convergent bases of sections. Evaluation gives
convergent Quot coordinates, by taking sections of the relations
after a further twist. The $\lambda$-operator is a bundle map from
the first jet bundle to the bundle of one-form values with symbol
$\lambda$. Its matrices on twisted sections converge, as do those
of the tensor and deck morphisms. These coordinates give convergence
in the parameter space for the bundles with these data and hence
in its coarse quotient.

For the converse compactness check, consider a convergent sequence
of coarse points of $\mathcal X$, allowing $\lambda$ to vary.
Pullback and the representation give a morphism to the general
linear Hodge moduli of $\widetilde C$. Indeed they preserve the
polystable representatives just described, and the induced
filtration of a semistable object has that vector graded as its
polystable limit. By the coarse homeomorphism in
Proposition~\ref{prop:harmonic-sections} the vector Higgs points on
the preferred sections stay in a compact set. In particular the
characteristic coefficients of their $\phi$ are bounded. The
same bound applies to a convergent sequence in $X_z$ at zero.

Fix a metric on $\widetilde C$ and denote the associated vector
bundle of a harmonic representative by $\mathcal V$. At a maximum
of $|\phi|^2$ the
Bochner formula for the holomorphic section $\phi$ of
$\operatorname{End}(\mathcal V)\otimes K_{\widetilde C}$ gives
$|[\phi,\phi^*]|^2\leq c|\phi|^2$. Here the curvature of $\mathcal V$
is $-[\phi,\phi^*]$
and the curvature of $K_{\widetilde C}$ supplies the fixed bound
$c$. If the maxima tended to infinity, divide the field at these
points by its norm in unitary frames. A subsequential limit would
have norm one, all eigenvalues zero by the bounded characteristic
coefficients, and zero commutator with its adjoint. A normal
nilpotent matrix is zero. This proves uniform bounds for $\phi$
and hence for $F_A$.

In radial $K_G$-frames on coordinate disks, integrating curvature
along radii bounds the connection matrices. The equation
$\bar\partial_A\phi=0$ and interior $\bar\partial$ estimates bound
$\phi$ in $W^{1,q}$ for $q>2$, hence in a Hölder norm on smaller
disks. The radial formula applied to $F_A=-[\phi,\phi^*]$ gives
the same Hölder bound for the connection matrices. Iterating the
interior estimates gives bounds for all derivatives on smaller disks.
On overlaps, transition matrices and deck isometries take values in
$K_G$. Their derivatives are determined by the connection matrices
they intertwine. Compactness of $K_G$ and these bounds give a
subsequence converging smoothly on a finite $\Gamma$-invariant
disk cover, including all its transition and deck maps. The limiting data satisfy the
harmonic equations, the defining tensor identities and the descent
identities.

Let $\mathcal H$ be the space of these descended harmonic data with
the $C^\infty$ topology modulo unitary gauge. The maps
$\mathcal H\to X_z$ at zero and
$\mathcal H\times\CC\to\mathcal X^{\rm an}$ at varying parameter
are continuous bijections by the operator and orbit descriptions.
For a convergent sequence in either coarse space, every subsequence
has a further subsequence converging in gauges as just proved. Its
coarse class is the prescribed limit by separatedness, and the polar
decomposition identifies its unitary orbit uniquely. Thus the
inverse to each bijection is sequentially continuous. The coarse
spaces are first countable, so both maps are homeomorphisms. At
zero the operators are the original Higgs pair. At one their sum is
its harmonic flat connection. Restoring the central divided operator
and using the horizontal root off $p$ gives precisely the lifted
handles defining $\Psi$.
\end{proof}

\begin{theorem}\label{thm:flag-family}
For $g\geq2$ and every simple scalar pair, the flagged stack of Construction~\ref{constr:flag-family} is a smooth orbifold over the marking, $\lambda$, and ordered residue parameters. Restriction from its coarse family to parameter fibers and lines through zero induces rational cohomology isomorphisms. For fixed marking the ordinary Betti direct images of the flagged incidence have fiberwise base change and are local systems near $z$ and on a dense open of generic regular residues.

At $u=0$ the projective forgetful morphism to the unweighted image is relatively semismall and its fixed-mark Betti source is an irreducible symplectic orbifold, birational to that image. The scalar intersection complex has multiplicity one. Its normalized inclusion $J_\lambda$ and projection $L_\lambda$ change ordinary degree by $2b$ and $-2b$, respectively, and satisfy $L_\lambda J_\lambda=(-1)^b|\Weyl|\id$. They agree at the two endpoints under the specified harmonic comparison. On the fixed-mark Betti complexes they are Hodge-module maps with opposite Tate shifts and are natural in the diagram of marking charts, whose finite derived limit computes cohomology with moving marking.
\end{theorem}

\begin{proof}
We identify the regular Betti fibers and the irreducible scalar
incidence, normalize the scalar summand on its transverse flag
fiber, and compare the maps along the Hodge line and on marking charts.

\emph{Restriction and the regular Betti family.}
Lemma~\ref{lem:specialization-restriction} gives smoothness and the
restriction isomorphisms, and Lemma~\ref{lem:specialization-logarithm}
gives ordinary base change near $z$. For regular $t$, fixing the
Cartan order selects one Borel for each peripheral element conjugate
to $t$. After conjugating that element to $t$ the residual group
is $T$. If the tuple were contained in a proper parabolic, that
parabolic would contain the centralizer torus of its regular
peripheral element and $t$ would belong to its derived subgroup.
Outside these finitely many proper torus loci the underlying tuple
is stable. Thus $\mathcal B_t=Y_t$ there, also in families, and
Theorem~\ref{thm:regular-cells} supplies the dense open with ordinary
base change. Its fibers have Hodge--Tate cohomology. By
Propositions~\ref{prop:enhanced-hodge} and~\ref{prop:strict-support}
the algebraic ordinary direct image on its lisse locus yields
variations. Their fibers carry the native cohomology structures
because the Hodge-module base-change map realizes the ordinary
stalk map and rational realization detects isomorphisms. The weight-graded
Hodge numbers are locally constant. The central disk meets the
dense open, so the fixed-mark cohomology at $z$ is Hodge--Tate too.

\emph{Irreducibility at the scalar parameter.}
At a fixed mark choose a local coordinate $w$ and let $\mathcal I$
be the Iwahori of $H$, the integral loops reducing to the flag Borel.
We identify its flagged bundle stack with prescribed abelianization
$\mathcal O_C(x(s))$ with the Iwahori bundle stack for $G$. Since
the kernel torus $T$ is connected, there is a cocharacter of the
torus of $H$ of $\chi_H$-degree one. Compose its translation with an element of
the affine Weyl group taking its image alcove back to the fundamental
alcove. Coroot translations and finite Weyl elements have
$\chi_H$-degree zero. A loop representative of the resulting element
preserves the integral torus and permutes the positive affine root
groups, hence normalizes $\mathcal I$. Its image under $\chi_H$ is
$w$ up to a unit. Modify the gluing frame at the mark by this loop,
choosing the direction that changes $\mathcal O_C(x(s))$ to
$\mathcal O_C$. Changes of adapted frame lie in $\mathcal I$, so
the modified bundle and flag are well defined and the inverse loop
undoes the construction. In a faithful representation the modified
lattices are bounded between fixed powers of $w$ times the original
lattice, so this modification is algebraic in finite jets and
respects the defining tensors. A trivialized abelianization gives
precisely a $G$-bundle.

By Proposition~\ref{prop:parahoric-cotangent} the cotangent stack
of this bundle stack is irreducible. At $(0,0)$ its Higgs fields
have nilpotent radical residue, with unrestricted Hitchin
coefficients. Weighted stability cuts out a nonempty open by
Lemma~\ref{lem:specialization-restriction}. The fixed-mark
$Y_{0,0}$ is consequently irreducible. Restriction in $H^0$
gives connectedness at $(1,0)$ and the logarithmic comparison gives
connectedness of $\mathcal B_z$. Its finite smooth quotient charts
are locally irreducible, so $\mathcal B_z$ is irreducible.

\emph{The symplectic incidence and its image.}
The Higgs orbifold has the cotangent form used in
Lemma~\ref{lem:specialization-full-fibers}. On the Betti side take
the puncture space of Proposition~\ref{prop:complex-puncture} with
moment $M$ and Borel Cartan label $z$. Invert its moment and
negate its form. Fuse it with the handle doubles in the order of
the surface word. The resulting identity level is $KM^{-1}=1$,
so the incidence has exactly the prescribed peripheral element,
also when $z$ has order greater than two. The inversion and fusion
identities of Proposition~\ref{prop:quasi-hamiltonian} are
identities of invariant forms. They apply with the complex
puncture form and the complex doubles of
Proposition~\ref{prop:complex-fusion}. All the Maurer--Cartan
forms and group operations in the formulas are algebraic.
At the identity the moment identity pairs its differential with
the infinitesimal action by the invariant form. The annihilator
of its image is the infinitesimal stabilizer, which vanishes on
the stable locus. Here the level is regular and the radical of
the restricted form is the orbit tangent. It descends to a closed
nondegenerate algebraic form on the finite quotient charts of
the stable orbifold. Division by $\lambda$ and the logarithmic
comparison identify the fixed nonzero Hodge fibers analytically
with this incidence.

Write $q$ for flag-forgetting to its unweighted image at $u=0$,
including the specified parameters. Lemma~\ref{lem:specialization-full-fibers}
gives the dimension $d=2R+2b$ for the fiber product at every
$(s,\lambda)$. Its relative fiber product over the whole image has
dimension at most $d+\dim S+1$, the dimension of the source, and the
diagonal attains this value. This proves relative semismallness.
The same bound holds on the fixed-mark Betti image by
Lemma~\ref{lem:specialization-logarithm}.

Near a regularly stable scalar object the transverse diagram is the
Springer map
\[
 T^*(G/\Borel)=\{(P,N):N\in\Lie R_u(P)\}\longrightarrow
       \{N\in\Lie G:N\ \text{nilpotent}\},\qquad (P,N)\longmapsto N ,
\]
where $R_u(P)$ is the unipotent radical. For a framed tuple $\rho$
at $K=z$, the derivative of the handle relator is the last cellular
coboundary for its adjoint local system. Its cokernel
$H^2(C,\adrep\rho)$ is dual to the infinitesimal centralizer,
which vanishes at a regularly stable tuple.
Thus the peripheral map is submersive, and the logarithm of $z^{-1}K$
pulls back the displayed diagram smoothly. On the Higgs side the
corresponding residue boundary map takes values in the ordinary
obstruction space, dual to the same space of infinitesimal
automorphisms. More explicitly, allowing a logarithmic pole
enlarges the last term of the ordinary deformation complex by its
residue skyscraper $\adrep E_{x(s)}$. The connecting map lands in
the vanishing second hypercohomology. With a frame this gives a
submersion in the residue variables. These descriptions descend
through the framing since the scalar stabilizer acts trivially.
They hold relatively along the regularly stable scalar locus.
In the Betti diagram regular nilpotent logarithms therefore occur
with stable underlying tuple. A regular nilpotent belongs to a
unique Borel, and its flag varies algebraically on its orbit
because the centralizer preserves that flag. This gives an inverse
to $q$ on a nonempty open. Irreducibility of the source gives the
claimed birationality. The normal Betti source also maps to the
normalization of its image. This factor is projective by taking its
graph in the base change of $q$ to the normalization. Its fiber
product is contained in the fiber product over the image, so the
same semismall bound holds there.

The transverse Springer model also identifies the point fibers on
this regularly stable neighborhood. Its map factors through the
normalization of the nilpotent cone as a symplectic resolution.
Indeed the cotangent moment map identifies its form on the regular
orbit with the orbit symplectic form. The other nilpotent orbits
have even dimension and codimension at least two. The orbit form
and its nonvanishing volume thus extend on the smooth locus of the
normalization, and the cotangent form extends them on the resolution.
Proposition~\ref{prop:symplectic-fibers-smooth} gives even, pure
diagonal cohomology for the fibers in this neighborhood.

\emph{The normalized scalar maps.}
The scalar locus is closed in the unweighted image. The condition
of scalar residue is closed in the unweighted stack, and
Proposition~\ref{prop:good-moduli-descent} identifies its good
moduli image. The flag image contains the dense regularly stable
scalar locus and is closed by projectivity of $q$, so it contains
the whole scalar locus. Each scalar component has fiber dimension $2R$ over
the marking and $\lambda$, by Proposition~\ref{prop:symplectic-singularities}
and the harmonic comparison. Over its regularly stable open the
flag fiber is $G/\Borel$, of dimension $b$, exactly half the
codimension $2b$ of the scalar support.

Apply Proposition~\ref{prop:projective-hodge} on the total Hodge
line at $u=0$, and also at fixed marking to the Betti morphism.
The orbifold source is a rational homology manifold, as follows
from finite invariants and complex orientation on its charts. Its
shifted constant Hodge module is its pure intersection complex.
Write $d_q$ for the dimension of the source of $q$. For a stratum
of dimension $a$, semismallness bounds the dimension of its fiber
by $(d_q-a)/2$. Proper
base change therefore makes the stalk of the shifted direct image
vanish in degrees greater than $-a$. Duality gives the costalk
bound, so the direct image is perverse.
At the dense scalar stratum its top fiber cohomology is the
constant line $\QQ(-b)$, with the flag orientation. In perverse
degree zero the strict stalk inequality of middle extension on
the boundary makes this top group the multiplicity system on
that stratum. Thus the scalar summand is the strict-support
extension of this one line, with multiplicity one on each scalar
component.

On the regularly stable scalar open write $\pi$ for the flag
bundle and $j$ for its inclusion in the flagged source over the
corresponding open of the target. Normalize the two maps there by
$j_*\pi^*$ (Gysin) and $\pi_*j^*$ (integration). The Springer
description identifies the normal bundle of $j$ with
$T_\pi^*$. Thus the scalar by which their composite acts is
\[
 \int_{G/\Borel} c_b\bigl(T^*(G/\Borel)\bigr)
       =(-1)^b\chi(G/\Borel)=(-1)^b|\Weyl|,
\]
the last equality coming from the Bruhat cells. Purity,
strict support and multiplicity one extend each map uniquely in
the semisimple direct image. Write $I^H$ and $\QQ^H$ for the
Hodge-module complexes with the indicated rational realizations.
On the fixed-mark Betti target with scalar inclusion
$i:B_z\hookrightarrow\im q$, the maps in ordinary normalization are
\[
 i_* I_{B_z}^{H}(-b)[-2b]\xrightarrow{\ J_1\ } Rq_*\QQ_{\mathcal B_z}^{H}
             \xrightarrow{\ L_1\ }i_* I_{B_z}^{H}(-b)[-2b].
\]
In particular $J_1$ maps $\IH^m(B_z)$ into
$H^{m+2b}(\mathcal B_z)(b)$, and $L_1$ maps $H^m(\mathcal B_z)$
into $\IH^{m-2b}(B_z)(-b)$. At every scalar point $\xi$, proper base
change takes this pair to maps between
$(I^H_{B_z})_\xi(-b)[-2b]$ and
$R\Gamma(q^{-1}(\xi)_{\rm red},\QQ^H)$. Their composite is the
same nonzero scalar, so the shifted stalk is a summand of the
cohomology complex of the full fiber, also for a strictly
polystable $\xi$. The same dimension shifts on the total
Hodge line give $J_\lambda,L_\lambda$ after restriction. The
computed scalar determines $L_\lambda J_\lambda$ on the whole
intersection complex.

\emph{Comparison along the Hodge line.}
Lemma~\ref{lem:specialization-harmonic-product} identifies the
fixed scalar family with the product over $\lambda$ and its endpoint
map with $\Psi$. The identification preserves stabilizers and
stable-factor decompositions by the calculation on Hom bundles.
In the product the ordinary-normalized intersection complex is
$I_{X_z}\boxtimes\QQ_{\CC}$. For a moving mark, tensoring by
$\iota(\mathcal D)$ gives the same central corrections at both
endpoints. Thus the restriction comparison on scalar intersection
cohomology is $\Psi^*$ at fixed mark and $(\id_S\times\Psi)^*$ over $S$.

Proper base change restricts the total $Rq_*\QQ$ to the actual
direct image at each $\lambda$. The scalar product just obtained
restricts its $I$ to the actual fiber $I$ in ordinary normalization.
On the regularly stable open transverse base change for $j$ and
proper base change for $\pi$ restrict the total maps to the flag
Gysin and flag integration. Multiplicity one then identifies their
restrictions on every stratum with the normalized fiber maps.
At one the analytic logarithmic isomorphism also preserves both
complex orientations and the forgetful diagram. If $\Phi_Y$ is
the comparison from the Betti fiber to the Higgs fiber obtained
by logarithmic pullback and the two restriction isomorphisms of
Lemma~\ref{lem:specialization-restriction} on the $u=0$ line, this
gives at a fixed mark
\[
 \Phi_Y J_1=J_0\Psi^*,\qquad \Psi^* L_1=L_0\Phi_Y .
\]
The same identities hold with the product scalar comparison when
the mark varies.

\emph{Descent on marking charts.}
Take a finite good cover of $S$ by surface marking charts, with
contractible nonempty intersections $U_I$. Index them by their
nonempty index sets, with an arrow $I\to J$ for $I\subset J$.
An isotopy carrying the reference puncture to $x(s)$ trivializes
the marked surface over $U_I$. Allowing all incident Borels gives
a product with a fixed-puncture algebraic family
$p_I:\mathcal B_I\to T$. On an
overlap let $\gamma_{JI}$ denote the change from the $J$ model
to the $I$ model. It substitutes words on the handles. If the
peripheral word changes to $cKc^{-1}$ it sends the Borel to
$cPc^{-1}$. It also multiplies the lifted handles by the central
holonomies prescribed by the root trivializations. These are
locally constant algebraic isomorphisms, valid also for a
nonsemisimple peripheral element. An inner change disappears in
the simultaneous quotient. The centralizer of the peripheral word
in the free group is cyclic by translation on its axis in the Cayley
tree. Each positive handle letter occurs once in the cyclically
reduced word, so the word generates its centralizer. Two choices
of peripheral conjugator therefore differ by a peripheral power,
which preserves the incident Borel. The central corrections compose
by tensor product. This gives the cocycle identities on the coarse
spaces.

Assign to $I$ the complex $R(p_I)_*\QQ^H_{\mathcal B_I}$ over
$T$, with arrows given by pullback under $\gamma_{JI}$. At $z$
first keep the complexes on the unweighted target $Z_I$ of the
chart. With $q_I:\mathcal B_{I,z}\to Z_I$ and scalar inclusion
$i_I:B_{z,I}\to Z_I$, put
\[
 \mathcal C_I=(i_I)_* I^H_{B_{z,I}}(-b)[-2b],
 \qquad \mathcal K_I=R(q_I)_*\QQ^H_{\mathcal B_{I,z}}.
\]
On $Z_J$ the pullback identifications for every arrow give the
commutative diagram
\[
 \begin{array}{ccccc}
 \gamma_{JI}^*\mathcal C_I &\xrightarrow{\gamma_{JI}^*J_I}&
 \gamma_{JI}^*\mathcal K_I &\xrightarrow{\gamma_{JI}^*L_I}&
 \gamma_{JI}^*\mathcal C_I\\
 \big\downarrow{\scriptstyle\cong} &&\big\downarrow{\scriptstyle\cong}
 &&\big\downarrow{\scriptstyle\cong}\\
 \mathcal C_J &\xrightarrow{J_J}& \mathcal K_J
 &\xrightarrow{L_J}& \mathcal C_J .
 \end{array}
\]
Indeed the word maps and central twists preserve flag pullback,
Gysin and integration on the regularly stable locus. Strict
support and multiplicity one give both equalities everywhere.
After the common dimension shift these complexes are in the
perverse heart. Negative Ext groups between them vanish, so
their mapping spaces are discrete and the compatible squares
give coherent maps of diagrams. Taking ordinary direct image to
a point preserves these maps by Proposition~\ref{prop:enhanced-hodge}.

Finally, ordinary base change on the disk and the generic open
identifies the realization of the pullback of $R(p_I)_*\QQ^H$
at $t$ with $R\Gamma(\mathcal B_{I,t},\QQ)$. Write
$\mathcal B_t^{\rm mov}$ for the total Betti space over $S$ at
fixed $t$. Since each $U_I$ is contractible, descent gives
\[
 R\Gamma(\mathcal B_t^{\rm mov},\QQ)
   \simeq \operatorname*{holim}_{I} R\Gamma(\mathcal B_{I,t},\QQ).
\]
In \v{C}ech degree $a$ one takes the product of the complexes on
the nonempty $(a+1)$-fold intersections, with the alternating
pullbacks as differential. Rational realization commutes with this
finite totalization. For the product scalar space put
\[
 A_S=C^\bullet(\operatorname{Nerve}\{U_i\},\QQ)
           \otimes R\Gamma(B_z,I^H_{B_z}).
\]
Its rational realization computes the intrinsic, ordinary-normalized
intersection cohomology of $S\times B_z$. Each marking cochain has
weight zero in the diagram, since each chart contributes $\QQ(0)$
and its cochain degree comes from the nerve. The scalar term
$\mathcal C_I$ of the flag diagram also carries $(-b)[-2b]$.
This twist and shift commute with the finite derived limit, giving
\[
 \operatorname*{holim}_I R\Gamma(Z_I,\mathcal C_I)
      \simeq A_S(-b)[-2b].
\]
Taking global sections and the derived limit of the two chart maps
therefore gives
\[
 A_S(-b)[-2b]\xrightarrow{\ J_1\ }
 \operatorname*{holim}_I R\Gamma(Z_I,\mathcal K_I)
 \xrightarrow{\ L_1\ } A_S(-b)[-2b].
\]
For a single mark, both scalar terms in degree $m+2b$ are
$\IH^m(B_z)(-b)$. For every marking cover, the composite is
$(-1)^b|\Weyl|\id$ by the chartwise normalization.
\end{proof}

\section{Lefschetz and rigidity on the scalar summand}\label{sec:06-scalar}

We fix the mark in Construction~\ref{constr:flag-family}. On the generic
regular open of Theorem~\ref{thm:regular-lefschetz}, the half-weight
Lefschetz center is \(R+b\). We show that the
top class of the flag accounts for \(b\), and identify the operator on
the scalar summand with the determinant of the adjoint bundle. We will
also need to detect a degree-two morphism of the scalar intersection
complex on the regularly stable locus.

The passage from differential forms on a symplectic orbifold to the
cohomology of a fiber uses the filtered comparison of
\cite[Theorems~0.1 and~0.2]{saito2000}.

\begin{proposition}\label{prop:du-bois-comparison}
The filtered de Rham realization of the constant Hodge-module complex of a complex algebraic variety is identified with its Du Bois complex, compatibly with proper direct image.
\end{proposition}

We use formal functions for the individual sheaves of forms
\cite[III, Theorem~4.1.5]{grothendieck1961} and formal de Rham
comparison for the whole complex
\cite[Chapter~IV, \S1, Theorem~1.1]{hartshorne1975}.

\begin{proposition}\label{prop:formal-functions}
For a proper morphism of noetherian schemes and a coherent sheaf, the completion of each higher direct image along a closed subset is computed by formal cohomology along its inverse image.
\end{proposition}

\begin{proposition}\label{prop:formal-de-rham}
For a complex algebraic scheme embedded as a closed subscheme of a smooth scheme, the de Rham complex of the completed ambient space computes the ordinary complex cohomology of its analytification.
\end{proposition}

On the reduced fiber we use its intrinsic mixed Hodge structure
\cite[\S8.2, Theorem~8.2.4(iii)]{deligne1974}.

\begin{proposition}\label{prop:proper-simplicial}
Ordinary cohomology in degree $m$ of a proper complex algebraic variety has weights at most $m$. Its Hodge filtration on a proper smooth simplicial resolution is computed by the degree of holomorphic forms.
\end{proposition}

The Hodge type of the adjoint determinant will come from the evaluation
class on the stack of local systems \cite[main theorem]{shende2017}.

\begin{proposition}\label{prop:stack-slant}
For a complex linear algebraic group, the surface slant of a degree-four characteristic class on the Betti local-system stack of a closed surface lies in weight at most four and in both Hodge filtration steps two.
\end{proposition}

For restriction to an open set we use the strict inequalities for a
middle extension. For the flag and Hitchin maps we use the projective
direct-image theorem \cite[\S1.4.23--1.4.25, Theorems~6.2.5 and~6.2.10]{beilinson1982}.

\begin{proposition}\label{prop:middle-extension}
On the boundary of a middle extension the ordinary stalk and costalk inequalities for middle perversity are strict. Projective direct images of the intersection complex decompose into shifted perverse summands and satisfy relative hard Lefschetz for a relatively ample class.
\end{proposition}

The transverse singularity along the genus-two reducible stratum also
has a description by a surface Ext quiver
\cite[Theorems~5.1 and~13.4]{davison2025}.

\begin{proposition}\label{prop:local-quivers}
At a semisimple direct sum of a $\Sigma$-collection in the right two-Calabi--Yau setting with good moduli, the stack and coarse analytic germs agree with those of the associated preprojective quiver at zero. For a totally negative quiver and a dimension vector in its set $\Sigma_Q$, the intersection Poincaré polynomial contains only even powers.
\end{proposition}

To recover an ordinary degree-two class from its smooth restriction we
use the local fundamental group theorem \cite[Theorem~1]{braun2021}.

\begin{proposition}\label{prop:klt-local}
For a complex Kawamata log terminal germ, the topological fundamental group of the regular part of a sufficiently small neighborhood is finite.
\end{proposition}

The sign of the determinant polarization is fixed by the Plücker line
on the sheaf moduli space \cite[Theorems~1.19 and~1.21]{simpson1994a}.
We call a Higgs bundle \emph{semiharmonic} if it is potentially
semistable and its rational characteristic classes vanish.

We use the spectral construction and finiteness under extension of
structure group in the following form
\cite[Lemmas~6.8 and~9.14, Corollaries~6.9 and~9.19]{simpson1994}.

\begin{proposition}\label{prop:spectral-linearization}
Semistable Higgs vector bundles on a smooth projective curve admit the spectral sheaf construction with the Plücker linearization in the sheaf moduli construction. On coarse semiharmonic moduli extension of structure group by a homomorphism of reductive groups with finite kernel gives a finite morphism onto its image.
\end{proposition}

Two comparisons apply directly to scalar \(\mathrm{SL}_2\). The
coprime-degree comparison is \cite[Theorems~0.2 and~0.3]{maulik2024},
and the comparison in the untwisted genus-two case is
\cite[Main Theorem]{felisetti2022}.

\begin{proposition}\label{prop:linear-known}
In genus at least two, coprime-rank-and-degree general linear moduli satisfy the perverse--weight comparison. For coprime determinant degree and prime matrix rank the fixed-determinant comparison holds as well.
\end{proposition}

\begin{proposition}\label{prop:symplectic-resolution-cases}
For the untwisted general and special linear coarse moduli in genus one, and in genus two and matrix rank two, the normalized Hitchin and half-weight filtrations on intersection cohomology agree under the harmonic homeomorphism.
\end{proposition}

For a smooth symplectic resolution the fiber calculation is
Proposition~\ref{prop:symplectic-fibers-smooth}
\cite[Theorem~2.12]{kaledin2006}. The flag source can have finite
quotient singularities. In that case invariant differential forms give
the required estimate.

\begin{proposition}\label{prop:orbifold-fibers}
Let $q:Y\to Z$ be projective and semismall with $Y$ an irreducible algebraic symplectic orbifold. The reduced fibers of $q$ have cohomology only in even degrees, and their degree $2a$ cohomology is a direct sum of $\QQ(-a)$. If $Z$ is normal and $q$ is birational and surjective, $\Gr^W_4 H^2(Z)\to\Gr^W_4 H^2(Y)$ is surjective.
\end{proposition}

\begin{proof}
We bound the direct images of orbifold forms, pass to the Hodge
filtration of a proper fiber, and use its degree-two cohomology in the
Leray sequence.

\emph{Vanishing for forms.}
Put \(d=\dim Y\), and denote the sheaf of invariant \(a\)-forms on
orbifold charts by \(\Omega_Y^{[a]}\). A finite complex-linear group
preserves the orientation of a sphere in its representation space.
The rational cohomology of the quotient sphere is the invariant
cohomology, by finite pushforward and averaging. Thus
\(\IC_Y=\QQ_Y[d]\). On each finite smooth chart the invariant summand
of the direct image of the constant Hodge module is the constant Hodge
module on the quotient. Taking its filtered de Rham complex in
Proposition~\ref{prop:du-bois-comparison} identifies the \(a\)-th
Du Bois piece with \(\Omega_Y^{[a]}\) in degree zero.

Semismallness gives the perverse support inequality for
\(Rq_*\QQ_Y[d]\) by proper base change, and self-duality gives the
cosupport inequality. Hence the projective direct image is a single
perverse Hodge module \(M\) by Proposition~\ref{prop:projective-hodge}
\cite[Theorem~5.3.1]{saito1988}. Filtered de Rham comparison gives
\[
 Rq_*\Omega_Y^{[a]}[d-a]\simeq\Gr^F_{-a}\mathrm{DR}(M).
\]
In a smooth ambient space the complex on the right ends in ordinary
degree zero, as one sees from the de Rham complex of the filtered
\(\mathcal D\)-module. Thus \(R^p q_*\Omega_Y^{[a]}=0\) for \(p+a>d\).
The symplectic form identifies \(a\)-forms with \((d-a)\)-forms
equivariantly on the charts. Applying the same bound with \(d-a\)
gives vanishing also for \(p>a\).

\emph{The Hodge filtration on the fiber.}
Fix a closed point \(w\in Z\) and let \(E=q^{-1}(w)_{\mathrm{red}}\).
Take a finite proper hyperresolution \(\varepsilon:Y_\bullet\to Y\)
by smooth varieties. In each term complete the de Rham complex along
the reduced inverse image \(E_\bullet\) of \(w\).
Proposition~\ref{prop:formal-de-rham} identifies its hypercohomology
termwise with the cohomology of \(E_\bullet\). Proper base change for
cohomological descent identifies the cohomology of the total complex
with \(H^*(E,\CC)\). The spectral sequence for its filtration by form
degree has first page
\[
 E_1^{a,p}=\widehat{(R^p q_*\Omega_Y^{[a]})_w}
       \quad\Longrightarrow\quad H^{a+p}(E,\CC).
\]
Indeed, Proposition~\ref{prop:formal-functions} applies to the forms
on each smooth term. The ideals of the schematic and reduced fibers
define the same completion. Completion is exact on the coherent
direct-image stalks, so it commutes with taking cohomology of the
finite diagram, in which \(R\varepsilon_*\Omega^a_{Y_\bullet}\) is
the \(a\)-th Du Bois piece.

This formal filtration maps into the intrinsic Hodge filtration.
To see the inclusion, resolve the proper diagram \(E_\bullet\) by a
smooth proper hyperresolution. Restriction of completed forms to its
terms preserves form degree and induces the preceding comparison on
cohomology. Form degree on this last diagram computes the Hodge
filtration by Proposition~\ref{prop:proper-simplicial}. Since the
first page vanishes for \(p>a\), we obtain
\(F^{\lceil k/2\rceil}H^k(E,\CC)=H^k(E,\CC)\).
Properness gives weights at most \(k\). On each weight graded both
Hodge indices are at least \(\lceil k/2\rceil\), by conjugation.
For odd \(k\) there is no such Hodge type. For \(k=2a\) the resulting
pure structure of type \((a,a)\) is a sum of \(\QQ(-a)\).

\emph{Descent in weight four.}
In the birational case with normal target, Stein factorization gives
\(q_*\QQ_Y=\QQ_Z\). The fiber calculation and proper base change give
\(R^1q_*\QQ_Y=0\). Leray now identifies the kernel of the edge map
\[
 H^2(Y)\longrightarrow H^0(Z,R^2q_*\QQ_Y)
\]
with \(q^*H^2(Z)\). Evaluation at the point fibers separates sections.
Finitely many fibers separate the finite-dimensional image of the
edge map, since each additional evaluation can be chosen to decrease
the dimension of the remaining kernel. The cokernel of \(q^*\) thus
embeds by algebraic restrictions in a sum of copies of \(\QQ(-1)\).
Weight strictness gives the asserted surjection on \(\Gr^W_4\)
by Proposition~\ref{prop:weight-strictness}
\cite[Theorem~2.3.5(iii)]{deligne1971}.
\end{proof}

We next give two restriction tests on the Betti space. The first keeps
track of the shifts on the boundary of a middle extension. The second
will let us identify an ordinary class in the mixed Hodge structure
of the coarse space.

\begin{lemma}\label{lem:scalar-boundary}
Let \(g\geq2\), let \(G\) be simply connected and simple, and let
\(z\in Z(G)\). Write \(j:V\hookrightarrow B_z\) for the regularly
stable open and \(i:B_z\setminus V\hookrightarrow B_z\) for its
complement. Then
\[
 i^*\IC_{B_z}\in{}^{\mathrm p}D^{\leq-2},\qquad
 i^!\IC_{B_z}\in{}^{\mathrm p}D^{\geq2}.
\]
Moreover \(j^*:H^2(B_z,\QQ)\to H^2(V,\QQ)\) is injective.
\end{lemma}

\begin{proof}
We determine the parity of the stalks and of their support dimensions.
We then use the local fundamental group for the assertion about
ordinary cohomology.

\emph{Even stalks.}
Write \(q:Y\to Z\) for the fixed-mark flag map at the scalar parameter.
Theorem~\ref{thm:flag-family} puts \(I_{B_z}[-2b](-b)\) in
\(Rq_*\QQ_Y\) as a direct summand supported on \(B_z\subset Z\).
Over \(V\) the fiber is the full flag variety, and its complex
orientation trivializes the top cohomology local system. By proper
base change the shifted stalk at every scalar point is a summand of
the cohomology of its fiber. Proposition~\ref{prop:orbifold-fibers}
therefore gives even stalks. Since \(\dim B_z=2R\) by
Proposition~\ref{prop:symplectic-singularities}
\cite[Corollary~4.5 and Proposition~6.1]{shu2025}, the perverse
normalization also has even stalks.

\emph{Even dimensions on the boundary.}
We stratify by the stabilizer of a closed tuple. On the smooth
space \(M=G^{2g}\) of handles,
let \(K\) be the commutator product and \(\Omega\) the fused two-form
of Proposition~\ref{prop:complex-fusion}
\cite[Example~2.4 and Theorems~2.6--2.7]{boalch2014}.
At a tuple \(x\) with \(K(x)=z\) the form is nondegenerate by the
quasi-Hamiltonian kernel identity. Put \(A=G_x\),
\(\mathfrak a=\Lie A\), and \(T_{\mathrm{orb}}=T_x(Gx)\). The moment identity at
the central value identifies \(d\log(z^{-1}K)_x\) with the dual of
the infinitesimal orbit map under \(\Omega_x\) and the trace form.
Its image is \(\mathfrak a^\circ\subset(\Lie G)^*\) and its kernel is
\(T_{\mathrm{orb}}^\perp\). The orbit lies in the level, so \(T_{\mathrm{orb}}\) is isotropic.

The stratum of \(x\) is locally the locus with stabilizer \(A\) in
\(M^A\cap K^{-1}(z)\), modulo \(N_G(A)/A\). This description follows
from the étale quotient chart at the closed orbit in
Proposition~\ref{prop:local-quotient}
\cite[Theorem~4.12]{alper2020}, where points of the same type are
the fixed points of the slice group. The fixed locus \(M^A\)
is smooth with tangent space \((T_xM)^A\), as one sees by averaging
local coordinates over a compact form of \(A\). On it the logarithmic
moment takes values locally in \((\mathfrak a^\circ)^A\). Indeed
\(K\) commutes with \(A\), and pairing the moment identity with
\(\xi\in\mathfrak a\) gives
\(d\langle\log(z^{-1}K),\xi\rangle=0\) there. The differential
surjects onto this space by exactness of \(A\)-invariants.
Thus the fixed level is smooth near \(x\). Dividing by the normalizer
removes the tangent directions \(T_{\mathrm{orb}}^A=(\Lie G/\mathfrak a)^A\).
The stratum has tangent space \((T_{\mathrm{orb}}^\perp/T_{\mathrm{orb}})^A\), which is
symplectic since the pairing on a symplectic \(A\)-module stays
nondegenerate on its invariant summand.

The cohomology sheaves of \(\IC_{B_z}\) are locally constant along
each such stratum. In fact, invariant functions on \(M\) have
differentials spanning the invariant conormal to \(Gx\) at \(x\).
Indeed, an invariant conormal covector extends by translation to
a section of \(\mathcal J/\mathcal J^2\), where \(\mathcal J\)
is the ideal of the closed orbit. This section lifts to an invariant
function by reductivity.
The vector fields \(\Omega^{-1}df\) for these functions are defined
near the central level. Wherever \(1+\operatorname{Ad}K\) is
invertible, the moment identity and invariance of \(f\) give
\(dK(\Omega^{-1}df)=0\). The fields thus descend to local vector
fields on the quotient.
Their values span \((T_{\mathrm{orb}}^\perp/T_{\mathrm{orb}})^A\). Their local flows preserve
orbit types. Composing flows for a basis gives a disk in the stratum
through \(x\) and a family of local analytic isomorphisms carrying
\(x\) to points of that disk. Pullback of the intrinsic intersection
complex by this family identifies its restriction to the disk with a
constant complex.

There are finitely many orbit types here. To see this, embed \(M\)
equivariantly as a closed subvariety of a representation with a norm
invariant under a maximal compact subgroup. On a closed orbit choose
a point of minimum norm. In the polar decomposition of a stabilizer
element \(k\exp(i\xi)\), convexity of \(\|\exp(ti\xi)x\|^2\) and
minimality give \(\xi x=0\) and \(kx=x\). The complex stabilizer is
therefore the complexification of the compact stabilizer.
A compact linear action has finitely many orbit types by induction
on the real representation dimension.
On its compact unit sphere take a finite cover by normal tubes to
orbits. The isotropy types in each tube are those of its linear
normal slice in the sphere, of smaller dimension. This proves the
finiteness including the origin. In particular the support dimension
of each nonzero ordinary cohomology sheaf on the boundary is even.

\emph{The two middle-extension bounds.}
On a boundary stratum of complex dimension \(s\),
Proposition~\ref{prop:middle-extension} bounds the stalk degrees
of \(\IC_{B_z}\) above by \(-s-1\). Since \(s\) and the stalk
degrees are even, this gives \(-s-2\). Verdier duality on the smooth
stratum shifts the dual of a local system by \(2s\), so the costalk
degrees start at \(-s+2\). These are the asserted perverse bounds
on the whole boundary. Equivalently, the support dimension bound
for \(\mathcal H^k(i^*\IC_{B_z})\) improves from \(-k-1\) to
\(-k-2\), and duality gives the shriek assertion.

For \(g=2\), \(G=\mathrm{SL}_2\), \(z=1\), the stratum of
\(L\oplus L^{-1}\) with \(L^2\ne1\) has dimension four in a
six-dimensional space. Its parameters are the rank-one characters
of \(C\) with the two summands unordered. In the local model of
Proposition~\ref{prop:local-quivers} the two off-diagonal extension
spaces are dual of dimension two, by the surface Euler characteristic.
The scalar self-extensions vary the two characters, with their product
fixed in the determinant slice. Transversely the equation is
\(v(u)=0\) in \(\CC^2\oplus(\CC^2)^*\), modulo the torus scaling
the two vectors inversely. The matrix \(uv\) identifies the quotient
with the cone of traceless matrices of rank at most one, the surface
\(\CC^2/\{\pm1\}\). Its link is a rational homology sphere. Along
this codimension-two stratum the star and shriek restrictions of
\(\IC_{B_z}\) are therefore concentrated in degrees \(-6\) and
\(-2\), respectively. At the points \(L^2=1\) the flag argument
still gives even stalks.

\emph{Ordinary restriction.}
Each component of \(B_z\) is a normal symplectic singularity by
Proposition~\ref{prop:symplectic-singularities}. The symplectic
volume trivializes the canonical divisor and extends without poles
on a resolution. Thus all discrepancies are nonnegative and the
singularities are Kawamata log terminal. Proposition~\ref{prop:klt-local}
gives finite fundamental group for the regular part of a sufficiently small
neighborhood. The even stratum dimensions and density of \(V\)
give its complement complex codimension at least two, also in
the regular part. Paths and homotopies in that manifold avoid this
complement by transversality. Consequently \(j_*\QQ_V=\QQ_{B_z}\)
by normality and \(R^1j_*\QQ_V=0\). Leray gives the injection
in ordinary degree two.
\end{proof}

To identify the class after specialization, we keep a frame at the
boundary circle. Forgetting this frame can change a degree-two class
by flag characters, whose first Chern classes have weight two.

\begin{lemma}\label{lem:scalar-framed-slant}
Let \(g\geq2\), let \(G\) be simply connected and simple, and let
\(z\in Z(G)\). Let \(\mathcal Y\to\Delta\) be the fixed-mark flagged
Betti family of Theorem~\ref{thm:flag-family} on a sufficiently small
polydisk about \(z\) in \(T\), and let \(q:\mathcal Y_z\to Z\)
be the forgetful map to the unweighted image. Write \(V\subset B_z\)
for the regularly stable locus, \(\pi:q^{-1}(V)\to V\) for its
full flag bundle, and \(\mathcal E_{\adrep}\) for the universal
family of adjoint local systems on \(C\) parametrized by \(V\).
There are a class \(\sigma\in H^2(\mathcal Y,\QQ)\) and a scalar
\(c\in\CC^\times\) with the following properties.
\begin{enumerate}[label=(\roman*)]
\item If \(t\in\Delta\) is regular semisimple and lies outside
\([P,P]\) for every proper parabolic \(P\) containing \(T\), then the
image of \(\sigma_t\) in \(\Gr^W_4H^2(Y_t,\CC)\) is \(c\) times
the image of the surface class for the adjoint trace form.
\item On \(q^{-1}(V)\), the restriction of \(\sigma_z\) is
\(\pi^*\int_C\ch_2(\mathcal E_{\adrep})\).
\end{enumerate}
\end{lemma}

\begin{proof}
We extend the adjoint bundle over a disk filling the puncture and
compute its surface slant in boundary frames.

\emph{A class over the parameter disk.}
Remove the interior of a small disk about \(p\) from \(C\) and call
the resulting surface \(\Sigma\). Base the handles at its boundary.
The universal punctured local system over the stack of flagged
tuples gives an adjoint vector bundle on \(\Sigma\) in families.
On its boundary the gluing matrix in a frame is \(\operatorname{Ad}K\),
where \(K\) is the peripheral word. Its eigenvalues are the
eigenvalues of \(\operatorname{Ad}t\), since the flag puts \(K\)
in a Borel with Cartan projection \(t\). These eigenvalues are near
one throughout \(\Delta\). The logarithm with \(\log 1=0\) gives a
continuous conjugation-equivariant matrix logarithm, including on
unipotent Jordan blocks. The path
\(\exp(s\log\operatorname{Ad}K)\), \(0\leq s\leq1\), identifies the
boundary bundle with the pullback of its evaluation bundle at the
basepoint. Glue in this evaluation bundle over the disk. Changes of
frame conjugate the entire path, so the resulting bundle is defined
over \(C\) times the flagged stack. Its \(\ch_2\) slanted with
\([C]\) defines \(\sigma\) on the coarse family, since the stable
flag stack has finite stabilizers and its rational cohomology equals
that of its coarse space by finite-chart averaging. Over \(V\) the
word is \(z\), so the path is constant. The adjoint local system
extends flatly across the disk and descends over \(V\) since the
central stabilizer acts trivially. This gives (ii).

\emph{The calculation in a boundary frame.}
For \(t\) as in (i) every tuple is stable. A proper parabolic
reduction would put \(t\) in its derived group, and a maximal torus
of that parabolic through \(t\) equals \(T\) by regularity.
Fixing the ordered boundary frame gives \(D_t\), with remaining
change of frame by \(T\). On \(D_t\) the boundary connection in the
above trivialization is fixed. Choose a smooth connection on the
family over \(C\times D_t\) extending the given flat surface
connections on \(\Sigma\), with a fixed connection on the collar
and filling disk. Such extensions are obtained by extending the
horizontal components from the collar and using a partition of
unity. Write \(\mathcal F\) for its curvature. For a parameter
tangent \(v\), the mixed component
\(\beta_v=(\iota_v\mathcal F)|_{T\Sigma}\) represents the
infinitesimal flat deformation with fixed boundary holonomy.
Indeed it is the variation of the surface connection up to a
covariant differential, and it vanishes on the collar.

In the Chern--Weil representative
\(\operatorname{tr}(\mathcal F\wedge\mathcal F)/(2(2\pi i)^2)\),
the surface curvature vanishes on \(\Sigma\), and all parameter
components vanish on the filling disk. Its surface integral on two
tangents \(v,w\) is consequently a fixed nonzero constant times
\(\int_\Sigma\operatorname{tr}(\beta_v\wedge\beta_w)\).
This is the pulled-back surface pairing by
Proposition~\ref{prop:surface-pairing}
\cite[Theorems~7.1 and~8.3, Key Lemma~8.4]{guruprasad1997}.
The trace here is taken in the adjoint representation throughout.

Finally \(D_t\to[D_t/T]\) is a principal torus bundle.
In degree two the kernel of pullback is the transgression of
\(H^1(T)\) by its Leray sequence. Transgressing the character
generators gives first Chern classes of the algebraic character
lines, all in \(W_2\). The finite stabilizers identify the rational
mixed Hodge cohomology of \([D_t/T]\) with that of \(Y_t\).
Thus equality up to the computed constant on \(D_t\) gives (i)
on \(Y_t\).
\end{proof}

For a vector bundle on the curve we take the determinant of cohomology
with the convention \(\det R\Gamma=\det H^0\otimes(\det H^1)^{-1}\).

\begin{lemma}\label{lem:curve-determinant}
Let $C$ be a smooth projective connected complex curve and $Z$ a
smooth complex algebraic orbifold of finite type. Let $p_Z:C\times Z\to Z$
be projection and $\mathcal B$ a vector bundle on $C\times Z$ with
$c_1(\mathcal B)=0$ in rational cohomology.
Let $F$ be a line bundle on $C$, also denoting its pullback to $C\times Z$
by $F$. Then
\[
 c_1\bigl(\det Rp_{Z*}(\mathcal B\otimes F)\bigr)
   =\int_C\ch_2(\mathcal B)\quad\text{in }H^2(Z,\QQ).
\]
\end{lemma}

\begin{proof}
We compute the determinant after a finite map to the projective line,
then compare the two curve integrals on a cover where the sheets split.

\smallskip\noindent
\emph{The determinant on the projective line.}
A nonconstant rational function gives a finite flat map
$\varphi:C\to\mathbb P^1$ of degree $d$. The bundle
$\mathcal U=(\varphi\times\id_Z)_*(\mathcal B\otimes F)$ has the same
derived pushforward to $Z$ as $\mathcal B\otimes F$. Write
$\rho:\mathbb P^1\times Z\to Z$ for projection. The diagonal of two
projective lines is cut out by a section of $\mathcal O(1,1)$.
Tensor its defining sequence on the product with $Z$ by $\mathcal U$
from the first copy and push over that copy. In the Grothendieck group
of perfect complexes on $\mathbb P^1\times Z$ this gives
\[
 [\mathcal U]=\rho^*[R\rho_*\mathcal U]
   -[\mathcal O(-1)]\,\rho^*[R\rho_*(\mathcal U(-1))].
\]
Integration of the degree-four Chern character gives
$\int_{\mathbb P^1}\ch_2(\mathcal U)=c_1(R\rho_*(\mathcal U(-1)))$,
since $\ch(\mathcal O(-1))=1-c_1(\mathcal O(1))$. At an unramified
value of $\varphi$, the restriction of $\mathcal U$ is a sum of
restrictions of $\mathcal B$ tensored with fixed lines, so its first
Chern class vanishes. Restricting the same identity there gives
$c_1(R\rho_*\mathcal U)=c_1(R\rho_*(\mathcal U(-1)))$. The first
Chern class of a perfect complex is that of its determinant, by
additivity on its terms.

\smallskip\noindent
\emph{Comparison of the integrals.}
Let $\nu:\widetilde C\to\mathbb P^1$ be the normalization in the Galois
closure of the function-field extension of $\varphi$. There are $d$
maps $\sigma_i:\widetilde C\to C$ over $\mathbb P^1$, each of degree
$\deg(\nu)/d$. The fiber product $\widetilde C\times_{\mathbb P^1} C$
is the sum of their graphs as a Cartier divisor in $\widetilde C\times C$.
Indeed it is the pullback of the diagonal, generically the disjoint
union of these graphs, and is finite over $\widetilde C$. Put
$D_0=0$ and $D_i=\sum_{j=1}^i\Gamma_{\sigma_j}$. The kernel of
$\mathcal O_{D_i}\to\mathcal O_{D_{i-1}}$ is
$\mathcal O_{\Gamma_{\sigma_i}}(-D_{i-1})$. Tensor with the pullback
of $\mathcal B\otimes F$ and push along the finite projection to
$\widetilde C\times Z$. By finite base change this expresses
$[(\nu\times\id_Z)^*\mathcal U]$ as the sum of the classes of
$(\sigma_i\times\id_Z)^*\mathcal B$ twisted by lines from $\widetilde C$.
Each twist leaves $\ch_2$ unchanged because $c_1(\mathcal B)=0$ and
the square of a degree-two class on $\widetilde C$ vanishes. Hence
\[
 \deg(\nu)\int_{\mathbb P^1}\ch_2(\mathcal U)
   =\sum_{i=1}^d\deg(\sigma_i)\int_C\ch_2(\mathcal B)
   =\deg(\nu)\int_C\ch_2(\mathcal B).
\]
Dividing by $\deg(\nu)$ gives the claimed determinant class.
\end{proof}

\begin{theorem}\label{thm:scalar-lefschetz}
Let $g\geq2$, let $G$ be simply connected and simple, and let $z\in Z(G)$. For a line bundle $F$ of degree $g-1$ on $C$ let $e$ denote cup product with the first Chern class of the determinant of cohomology of the adjoint bundle tensored by $F$, pulled back from the adjoint coarse space. On the Dolbeault side $e$ satisfies relative hard Lefschetz about perverse index $R$. On the Betti side its harmonic transport has bidegree $(2,2)$, the scalar intersection cohomology is Hodge--Tate, and for $m\in\mathbb Z$, $j\geq0$,
\[
 e^j:\Gr^W_{2R-2j}\IH^m(B_z)\longrightarrow
          \Gr^W_{2R+2j}\IH^{m+2j}(B_z)
\]
is an isomorphism. On the scalar spaces $X=X_z,B_z$, restriction to the regularly stable open $V$ is injective on
$\Hom(I_X,I_X[2])\to H^2(V,\QQ)$ in the rational constructible derived category.
\end{theorem}

\begin{proof}
We first identify the determinant on the two harmonic partners and
compute its perverse center. We then specialize the framed slant,
descend its weight-four symbol through the flag map, and identify
the resulting action on scalar intersection cohomology. Finally we
apply the boundary bounds to derived morphisms.

\emph{The determinant polarization.}
Put \(G_{\mathrm{ad}}=G/Z(G)\). The adjoint bundle of a scalar object
has trivial inertia on the root gerbe and is a bundle on \(C\).
The maps to the matched \(G_{\mathrm{ad}}\)-component are finite
surjections. The canonical section of \(\mathcal O_C(p)\) off \(p\)
gives the marking convention for the handle lifts on the root gerbe.
With the positive peripheral loop their commutator product is \(z\).
For a given adjoint tuple with this obstruction, all lifts differ by
\(Z(G)^{2g}\). The finite quotient by these twists commutes with
simultaneous conjugation. On the Higgs side descent of the adjoint
object defines the algebraic map. Its analytic map corresponds to
the Betti map by extension of structure group under the harmonic
homeomorphism on the root gerbe, Proposition~\ref{prop:harmonic-gerbe}
\cite[Theorems~6.10, 8.8 and~9.7]{simpson2011}. It is therefore
proper with finite fibers, hence finite.

For a family of adjoint bundles \(E\) on \(C\times S_0\), let
\(\lambda_F(E)=\det R p_{S_0*}(E\otimes F)\), where \(p_{S_0}\)
projects to the base \(S_0\). First form the line on the ordinary
adjoint component.
For a polystable degree-zero Higgs vector bundle
\(\bigoplus_i E_i\otimes M_i\) with distinct stable factors, an
automorphism with actions \(g_i\) on the multiplicity spaces acts
on the determinant by
\[
       \prod_i\det(g_i)^{\chi(E_i\otimes F)}=1.
\]
Indeed \(\chi(E_i\otimes F)=\deg E_i=0\). Proposition~\ref{prop:good-moduli-descent}
\cite[Theorem~10.3]{alper2013} gives descent on the vector moduli,
and the adjoint representation pulls the line back to the adjoint
component. The same character calculation gives descent before adding
flags on the unweighted logarithmic Higgs target. The associated
adjoint Higgs bundle is semistable by
Proposition~\ref{prop:meromorphic-moduli}
\cite[Proposition~2.32]{fernandezherrero2025}. The eigenbundles of
a semisimple stabilizer element and their complements are invariant,
so each has degree zero. Each eigenvalue thus has exponent zero in
the determinant character. Semisimple elements detect a character
of a reductive stabilizer.

For the sign, take a positive line \(B\) on \(C\), write
\(\lambda_k(E)=\det R p_{S_0*}(E\otimes B^k)\), and let \(P_{\mathrm{sp}}(k)\)
be the spectral Hilbert polynomial with this twist. The Plücker
polarization in Proposition~\ref{prop:spectral-linearization} is
given by a positive power of
\[
      \lambda_{k_2}^{P_{\mathrm{sp}}(k_1)}
      \otimes\lambda_{k_1}^{-P_{\mathrm{sp}}(k_2)},\qquad
      k_2\gg k_1\gg0 .
\]
Indeed the quotient is framed at \(k_1\) and the Grassmannian
determinant at \(k_2\) is corrected by the determinant of that frame.
On the spectral support away from infinity the polarizing twist
restricts to the pullback of \(B\). For adjoint bundles \(\det E\)
is trivial. Adding a point \(p'\) to a twist contributes the factor
\(\det E|_{\{p'\}\times S_0}\) times a constant line, so all the
\(\lambda_k(E)\) have the class of \(\lambda_F(E)\).
Since \(P_{\mathrm{sp}}(k_2)>P_{\mathrm{sp}}(k_1)\), a positive
power of the inverse determinant is
the pullback of an ample line. The adjoint representation is faithful
on \(G_{\mathrm{ad}}\), so its map to vector moduli is finite onto
its image by Proposition~\ref{prop:spectral-linearization}. The
pullback of the inverse determinant to \(X_z\) is relatively ample.

Let \(\eta_D=c_1(\lambda_F)\) denote the pulled-back determinant
class on \(X_z\), and let \(V_D\subset X_z\) be the regularly stable
Higgs locus. The universal adjoint bundle descends to a vector bundle
\(E_D\) on \(C\times V_D\). Indeed, the inertia of the curve gerbe
acts through \(\langle z\rangle\) and the stabilizer of a regularly
stable object is \(Z(G)\). Both act trivially in the adjoint
representation. At \(s\in V_D\), write \(E_s\) and \(\phi_s\) for the
adjoint bundle and Higgs field on the curve. The obstruction group
of the complex \(E_s\xrightarrow{[\phi_s,-]} E_s\otimes K_C\) is
dual by the trace form and Serre duality to the Lie algebra of the
finite stabilizer. It vanishes, and the center acts trivially on
deformations, so \(V_D\) is smooth. Since the adjoint representation
has trivial determinant, \(c_1(E_D)=0\) on \(C\times V_D\).
Lemma~\ref{lem:curve-determinant} on this smooth base gives
\[
 \eta_D|_{V_D}=c_1(\lambda_F(E_D))
       =\int_C\ch_2(E_D)=-\int_C c_2(E_D).
\]
The canonical adjoint Hitchin map has total dimension \(2R\) and
fibers of pure dimension \(R\) by Proposition~\ref{prop:positive-twist}
\cite[Propositions~3.27(ii) and~3.28(i)]{decataldo2025}. The finite
scalar map is over the same Hitchin base. Thus the base has dimension
\(R\), the fiber square has dimension \(3R\), and \(d_h=R\).
The Hitchin map is projective by properness and relative ampleness.
Relative hard Lefschetz in Proposition~\ref{prop:projective-hodge}
applies to \(-\eta_D\) on the perverse direct images of \(\IC_{X_z}\).
The perverse Leray spectral sequence degenerates by the projective
decomposition. Taking hypercohomology and multiplying the \(j\)-th power
by \((-1)^j\) gives
\[
 e^j:\Gr^P_{R-j}\IH^m(X_z)\xrightarrow{\ \sim\ }
          \Gr^P_{R+j}\IH^{m+2j}(X_z).
\]

\emph{The class on the actual Betti space.}
Put \(\eta_B=(\Psi^{-1})^*\eta_D\). To identify its restriction
to \(V\), use the ordinary general linear Hodge family for the
adjoint vector representation. The determinant of cohomology
\(\lambda_F\) of its underlying bundle descends over the parameter
line by the same stabilizer test. At a nonzero parameter an invariant direct summand
carries a flat connection and has degree zero. The preferred harmonic
sections identify the restrictions of this one line at the Higgs and
de Rham endpoints by Proposition~\ref{prop:harmonic-sections}
\cite[\S4]{simpson1997}. These sections commute with passage to the
adjoint bundle by Proposition~\ref{prop:harmonic-gerbe}.

Let \(V_{\mathrm{dR}}\) be the regularly stable open of the unweighted
scalar de Rham moduli at \(\lambda=1\), with the prescribed inertia
on the same root gerbe. This is an open in the finite-type scalar
support of Theorem~\ref{thm:flag-family}. Riemann--Hilbert with the
chosen handle lifts identifies its analytification with that of
\(V\subset B_z\). Since \(V\) is smooth by
Proposition~\ref{prop:symplectic-singularities}, \(V_{\mathrm{dR}}\)
is smooth as well.
As on \(V_D\), the universal adjoint bundle with connection descends
to an algebraic bundle \(E_{\mathrm{dR}}\) on \(C\times V_{\mathrm{dR}}\)
with trivial determinant. In a frame, parallel transport gives the
adjoint of the scalar handle tuple, with peripheral monodromy
\(\operatorname{Ad}(z)=1\). The framed tuples form a
\(G_{\mathrm{ad}}\)-torsor over \(V\), and the identifications by
parallel transport commute with changes of frame. Thus the underlying
topological bundle corresponds in families to \(\mathcal E_{\adrep}\)
of Lemma~\ref{lem:scalar-framed-slant}. The comparison along the
harmonic sections carries the determinant class to
\(c_1(\lambda_F(E_{\mathrm{dR}}))\) on this de Rham open.
Applying Lemma~\ref{lem:curve-determinant} there and transporting
the surface integral by Riemann--Hilbert gives
\[
                    \eta_B|_V=\int_C\ch_2(\mathcal E_{\adrep}).
\]

The map from \(V\) to the adjoint Betti stack is algebraic, induced
on the handle tuples by the adjoint representation.
Proposition~\ref{prop:stack-slant} puts the displayed rational class
in \(W_4\cap F^2\cap\overline F^2\). Ordinary restriction in
Lemma~\ref{lem:scalar-boundary} is an injective morphism of mixed
Hodge structures, hence strict for these filtrations. We obtain a
map \(\QQ(-2)\to H^2(B_z)\) with value \(\eta_B\). The ordinary cup
action on \(I_{B_z}\) is the action of the tensor unit on the
intersection Hodge complex. Exterior product and restriction to the
diagonal therefore give a morphism of mixed Hodge structures
\[
              \QQ(-2)\otimes\IH^m(B_z)\longrightarrow\IH^{m+2}(B_z).
\]
This is the harmonic transport of \(e\).

\emph{Specialization at fixed marking.}
Use \(\mathcal Y\to\Delta\) and \(\sigma\) of
Lemma~\ref{lem:scalar-framed-slant}, and put \(Y=\mathcal Y_z\).
By Theorem~\ref{thm:flag-family} the ordinary direct images are
local systems with base change to every fiber in \(\Delta\). Their
algebraic mixed Hodge module direct images thus give variations
with the native fiber mixed Hodge structures by
Proposition~\ref{prop:strict-support}
\cite[Theorems~3.21 and~3.27]{saito1990}. In particular their weight
filtrations are flat and their graded Hodge numbers are locally
constant. Fiber cup products are the restrictions of the product on
the direct images. The disk meets the generic regular open, where
Theorem~\ref{thm:regular-cells} gives Hodge--Tate cohomology and
Theorem~\ref{thm:regular-lefschetz} gives Lefschetz about half-weight
\(R+b\). Part~(i) of Lemma~\ref{lem:scalar-framed-slant} identifies
the raising symbol there up to a nonzero constant. The restrictions
of \(\sigma\) are horizontal since it is one ordinary class on the
family. Thus \(H^*(Y)\) is Hodge--Tate and
\(\omega_z=[\sigma_z]\in\Gr^W_4H^2(Y)\) induces isomorphisms
\[
 \omega_z^j:\Gr^W_{2(R+b)-2j}H^k(Y)
             \longrightarrow\Gr^W_{2(R+b)+2j}H^{k+2j}(Y)
\]
for every \(k\) and \(j\geq0\). Isomorphy over \(\CC\) suffices
here since \(\sigma\) is rational.

\emph{Descent to the scalar support.}
Factor the flag map \(q\) as \(Y\xrightarrow{f}\widetilde Z
\xrightarrow{\nu}Z\), with \(Z\) its unweighted image and
\(\nu\) the finite normalization. The factorization exists since
\(Y\) is normal and the map is birational by
Theorem~\ref{thm:flag-family}. The graph of \(f\) is closed in
\(Y\times_Z\widetilde Z\), so \(f\) is projective and surjective.
It is semismall since \(Y\times_{\widetilde Z}Y\) is closed in
\(Y\times_ZY\). Proposition~\ref{prop:orbifold-fibers} and weight
strictness give \(\gamma\in W_4H^2(\widetilde Z,\QQ)\) such that
\[
                         f^*\gamma-\sigma_z\in W_3H^2(Y).
\]
Over each point of \(V\) the flag fiber is connected. Its surjection
onto the corresponding finite \(\nu\)-fiber singles out one point.
The reduced closure of this branch over each scalar component maps
finitely and birationally to that component, since the generic
extension in characteristic zero is separable. The scalar component
is normal by Proposition~\ref{prop:symplectic-singularities}, so
this finite map is an isomorphism. Denote the restriction of
\(\gamma\) to this copy of \(B_z\) by \(\gamma_B\).

The scalar summand already occurs in \(Rf_*\QQ_Y\) on this branch.
At a regularly stable scalar tuple the differential of the commutator
word \(K\) is onto by the moment identity. The pairs consisting of
a Borel and an element of \(z\) times its unipotent radical have
dimension \(2b\). Taking the
inverse image by \(K\) and dividing by conjugation gives
\(\dim Y=(2g-2)\dim G+2b\). Thus the \(b\)-dimensional flag realizes
half the codimension of the scalar support, and its top cohomology
has rank one. The semismall decomposition before
finite pushforward therefore gives the oriented top class and its
middle extension. Finite pushforward identifies it with the
multiplicity-one summand of Theorem~\ref{thm:flag-family}. Its
inclusion and projection give complementary subspaces \(\im J_1\)
and \(\ker L_1\), since \(L_1J_1=(-1)^b|\Weyl|\id\).
Cup by \(\gamma\) is natural on complexes over \(\widetilde Z\).
By the projection formula it acts upstairs by \(f^*\gamma\), and on
the scalar summand by cup with \(\gamma_B\). It commutes with both
maps over \(\widetilde Z\) and hence after finite pushforward.
Passing to weight gradeds, \(\omega_z\) and all its powers preserve
both complementary subspaces. Their isomorphisms on the direct
sum restrict to isomorphisms on \(\im J_1\).

In degree \(m+2b\) this image is \(\IH^m(B_z)(-b)\) as a mixed
Hodge structure. It follows that \(\IH^m(B_z)\) is Hodge--Tate.
Removing the shift of \(2b\) in weight from the two indices above
gives \(2R-2j\) and \(2R+2j\) on scalar intersection cohomology.

\emph{Identification on the flag over \(V\).}
On the flag bundle \(\pi:q^{-1}(V)\to V\),
Lemma~\ref{lem:scalar-framed-slant}(ii) gives
\[
 \pi^*((\gamma_B-\eta_B)|_V)
          =(f^*\gamma-\sigma_z)|_{q^{-1}(V)}\in W_3H^2(q^{-1}(V)).
\]
Flag pullback is injective. In fact
\(\pi_*(c_b(T_\pi)\,\pi^*\alpha)=|\Weyl|\alpha\) by integration
of the Euler class of \(G/\Borel\). Composing this pullback with
ordinary restriction in Lemma~\ref{lem:scalar-boundary} gives an
injective morphism of mixed Hodge structures. Strictness yields
\(\gamma_B-\eta_B\in W_3H^2(B_z)\). Its cup action raises weights by
at most three, so \(\gamma_B\) and \(\eta_B\) induce the same map
of weight degree four on \(\IH^*(B_z)\). This identifies the
isomorphisms on the scalar summand with the asserted powers of \(e\).
In rank one, Proposition~\ref{prop:linear-known} also gives these
isomorphisms directly from relative hard Lefschetz for \(z=-1\)
(odd determinant degree), and Proposition~\ref{prop:symplectic-resolution-cases}
does so for \(g=2,\ z=1\). The framed calculation applies in
particular to the neutral component in every higher genus.

\emph{Restriction of derived morphisms.}
Set \(\mathcal P=\IC_{B_z}\). Write \(j_V\) for the open immersion
of \(V\) and \(i_\partial\) for the closed immersion of its complement.
For \(a\leq3\) the bounds of Lemma~\ref{lem:scalar-boundary} give
\[
 \Hom(\mathcal P,i_{\partial*}i_\partial^!\mathcal P[a])
        =\Hom(i_\partial^*\mathcal P,i_\partial^!\mathcal P[a])=0,
\]
since \(2-a>-2\). Apply \(\Hom(\mathcal P,-)\) to the localization
triangle
\[
 i_{\partial*}i_\partial^!\mathcal P\longrightarrow\mathcal P
       \longrightarrow Rj_{V*}j_V^*\mathcal P
       \longrightarrow i_{\partial*}i_\partial^!\mathcal P[1].
\]
The terms supported on the boundary vanish for \(a=2\) and \(a+1=3\).
After shifting both copies of \(\mathcal P\) to ordinary normalization,
restriction identifies the degree-two morphism group with
\(\Hom(\QQ_V,\QQ_V[2])=H^2(V,\QQ)\). The harmonic homeomorphism
matches stabilizers of polystable partners and identifies their
intersection complexes and the restrictions to the regularly stable
opens. This gives the same injection on \(X_z\). In rank one as
well, testing equality of two morphisms uses this injection alone.
\end{proof}

\section{Integral coroot modifications}\label{sec:07-coroot}

We use the logarithmic family of Construction~\ref{constr:flag-family}.
Write $T_H\subset B_H$ for the images of $T\times\mathbb G_m$ and
$\Borel\times\mathbb G_m$ in $H$. The roots $\Phi$ of $(G,T)$ are
characters of $T_H$, trivial on the central factor. We take the real
cocharacter space to be $X_*(T)\otimes_{\mathbb Z}\mathbb R$ and
identify cocharacters with their differentials. We shift the bundle
along the marking graph by an integral coroot and compute the change
in its adjoint characteristic class.

\begin{proposition}\label{prop:formal-gluing}
Let $A$ be a ring and $t$ a nonzerodivisor. Finite projective modules over $A[t^{-1}]$ and the $t$-adic completion of $A$, identified on the punctured completion, glue to a finite projective $A$-module uniquely up to compatible isomorphism.
\end{proposition}

This form of the Beauville--Laszlo theorem allows us to change a bundle
on the formal neighborhood of the graph while keeping its given
identification on the complement \cite[main theorem]{beauville1995}.
Write $\Delta$ for the marking graph and $E$ for the universal
$H$-bundle on the product of $C$ with the flagged stack. The flag on
$\Delta$ gives a $T_H$-torsor by quotienting by the unipotent radical
of $B_H$. For $\alpha\in\Phi$ let $L_\alpha$ denote its associated
line of weight $\alpha$. We use the same convention for the character
lines on a full flag bundle.

\begin{theorem}\label{thm:coroot}
Let $g\geq2$, fix a simple scalar pair and a nonzero integral coroot-lattice element $\ell$. Choose $v$ in the imaginary real cocharacter space outside the hyperplanes of roots and of Weyl translates of the fundamental weights. For $a\in[0,1]$ and $k\in\mathbb Z$ there are isomorphisms $Y_{a,v}\to Y_{a,v-ak\ell}$ preserving punctured data and abelianization. At $a=0$ they act over the logarithmic Hitchin base, and at $a=1$ they induce the identity on ordered punctured monodromy. Write $T_\ell$ for the Higgs translation at $k=1$, $A=\int_C\ch_2(\adrep E)$, $B_{\adrep}(h,h')=\sum_{\alpha}\alpha(h)\alpha(h')$ with the sum over all roots, and $y_\ell=\sum_\alpha\alpha(\ell)c_1(L_\alpha)$ for the corresponding flag character on the moving graph. Then
\[
 (T_\ell^k)^*A=A+k y_\ell+
     \tfrac12 k^2B_{\adrep}(\ell,\ell)\,x^*c_1(T_C).
\]
For the full flag bundle $\pi$ of any principal adjoint bundle $E_0$ the corresponding classes satisfy
\[
 \pi_*\bigl(c_{\rm top}(T_\pi)y_\ell^2\bigr)
   =\frac{2|\Weyl|}{r}\,B_{\adrep}(\ell,\ell)\,\ch_2(\adrep E_0).
\]
\end{theorem}

\begin{proof}
We construct the shift from a finite jet of a torus reduction and
check stability, Higgs invariants and ordered monodromy. Comparing
the lattices in the adjoint root lines then gives the change in $A$,
and summing over the flags fixed by the torus gives the flag integral.

\smallskip\noindent\emph{The flag determines a formal torus reduction.}
Locally in a family for the faithfully flat topology, choose a
relative parameter $\tau$ for $\Delta$ and a formal frame adapted to
the flag. Write the operator and its ordered residue as
\[
 a\,d+\Gamma(\tau)\frac{d\tau}{\tau},\qquad
 \Gamma(0)\in\Lie B_H,\qquad
 \xi=-a\,d\iota(1)/n_z+u\in\Lie T_H .
\]
We consider both $u=v$ and $u=v-ak\ell$. For every root $\alpha$,
the imaginary part of $\alpha(\xi)$ is the nonzero imaginary part
of $\alpha(v)$. Use the positive root subgroups in increasing height
to conjugate $\Gamma(0)$ to $\xi$
(Proposition~\ref{prop:root-coordinates},
\cite[Exp.~XXII, \S\S~5.5--5.7]{demazure1970}). At root $\alpha$ the
coefficient of the change is $\alpha(\xi)$, and the commutators affect
only terms of greater height. The resulting frames at the mark differ
by $T_H$.

Suppose the coefficients of orders less than $j$ are toral, with
$j\geq1$. For $X\in\Lie H$ a change of frame by $1+\tau^j X$
modulo $\tau^{j+1}$ adds $[\xi,X]+jaX$ to the coefficient of order $j$. On the
$\alpha$-root space this adds $(\alpha(\xi)+ja)X_\alpha$.
The factor is nonzero, so we can kill every root component at this
order, using the corresponding root subgroup elements. Induction
gives a formal frame with coefficient in $(\Lie T_H)[[\tau]]$. For two
such frames, remove the constant torus transition and then its torus
terms successively. The first remaining root coefficient would satisfy
$(\alpha(\xi)+ja)X_\alpha=0$. Thus the two frames differ by a
regular torus gauge. The ordered formal reduction preserved by the
operator is unique, so it is independent of the choice of $\tau$.

\smallskip\noindent\emph{A finite jet determines the modified bundle and flag.}
In a reducing frame $\sigma$ use the new frame $\sigma\tau^{-k\ell}$
in the same punctured bundle. The toral coefficient commutes with
$\tau^{-k\ell}$, and the logarithmic derivative contributes
$-ak\ell$. The new residue is therefore $\xi-ak\ell$ when we start
at $u=v$. Take the standard $B_H$-flag in the new frame. A regular
torus gauge commutes with the shift, and replacing $\tau$ by a unit
times $\tau$ multiplies the new frame by a regular torus gauge.

Choose a faithful closed representation $H\hookrightarrow\mathrm{GL}(V)$
and set $M=\max_\chi |k\chi(\ell)|$ over its $T_H$-weights. On the
weight $\chi$ the new lattice is $\tau^{-k\chi(\ell)}$ times the old
one. Conjugation by $\tau^{k\ell}$ can lower the order of a matrix
entry by at most $2M$. Hence two lifts of the same frame modulo
$\tau^{2M+1}$ differ in the new frame by $1+O(\tau)$. This is a
regular $H$-gauge since $H$ is closed in $\mathrm{GL}(V)$, and it
induces the identity on the new fiber. The same bound leaves every
off-torus error of order $2M+1$ divisible by $\tau$ after the shift.
Thus this jet determines the lattice and the flag and gives a
logarithmic operator with the specified residue. Computing the jet
only inverts the factors $\alpha(u)+j\lambda$ for $0\leq j\leq2M$.
These factors and their counterparts at $u-\lambda k\ell$ are
invertible on a Zariski open containing $(\lambda,u)=(a,v)$ for
$0\leq a\leq1$. The finite jet depends algebraically on the family
there, hence continuously along the path. The weight bound applies to
arbitrary integral coroot shifts in every type, including the exceptional types.

For each representation, Proposition~\ref{prop:formal-gluing} glues
the modified lattice to the original bundle off the Cartier divisor
$\Delta$ by their punctured identification. All these gluings commute
with tensor products, duals and equivariant maps, since they use the
same $H$-valued loop. Their tensor frames form the modified principal
$H$-bundle, with the original frames off $\Delta$ and the translated
frames on its completion. The operator extends in the new frame, and
independence of the choices gives descent in families. The loop lies in the
simply connected derived group $G$, so the topological type and the
prescribed abelianization with its operator are preserved. At the
shifted residue the new torus frame is again a reducing frame with the
given ordering. The opposite shift gives the inverse, and composition
adds the cocharacters. In particular the shift by $k\ell$ on the
Higgs fiber is $T_\ell^k$.

\smallskip\noindent\emph{The shift preserves stability, Higgs invariants and ordered monodromy.}
An invariant proper parabolic reduction would induce one to a
maximal parabolic. At the mark its Lie algebra contains the regular
semisimple residue $\xi$ in the reducing frame. The Zariski closure
of $\exp(\CC\xi)$ lies in a maximal torus of that parabolic. This
torus centralizes $\xi$, so it equals $T_H$. Choose a positive integral
multiple $\eta$ of the corresponding fundamental weight in the root lattice. It
defines a parabolic character trivial on the center. The induced
line has logarithmic $a$-connection with residue $(w\eta)(u)$ for
some $w\in\Weyl$. On a line of degree $d$ with one pole this
residue equals $-ad$. Indeed, in a meromorphic section the connection
form acquires the additional residue $a$ times the order of the
section at each point. Summing all residues gives $(w\eta)(u)+ad=0$,
also at $a=0$. At either value of $u$ the
imaginary part of $(w\eta)(u)$ is that of $(w\eta)(v)$, which is
nonzero by hypothesis. Thus there are no invariant proper parabolic
reductions. The shift and its inverse preserve the stable loci for
the prescribed weights and descend to the asserted coarse isomorphisms.

At $a=0$ the invariant polynomials of the Higgs fields agree off
$\Delta$. They are regular sections of the same powers of
$K_C(x)$, so they agree across the mark. This also gives the action
over the logarithmic Hitchin base throughout the punctured Higgs line
$u=sv$, $s\in\CC^\times$. There the root denominators are
$s\alpha(v)$, and the line residues excluded above are
$s(w\eta)(v)\ne0$.

At $a=1$ the punctured identification preserves the local system. By
Proposition~\ref{prop:complex-puncture}
(\cite[Theorem~A]{boalch2011}), its nonresonant local monodromy is
conjugate to $\exp(-2\pi i\xi)$. Both residues give the same torus
element $z\exp(-2\pi i v)$, since $\iota(\epsilon)=z$ and
$\exp(2\pi i k\ell)=1$. For each torus character $\gamma$ its
absolute value satisfies
\[
 \log\bigl|\gamma\bigl(z\exp(-2\pi i v)\bigr)\bigr|
   =2\pi\,\gamma(v/i).
\]
The real cocharacter $v/i$ lies in the interior of a Weyl chamber,
so this torus element has trivial Weyl stabilizer. It is regular
semisimple, and its images in the ordered Cartans of the Borels
containing it are its distinct Weyl translates. The prescribed
image therefore selects the same flag at both ends.

\smallskip\noindent\emph{The graph gives the quadratic term.}
Let $\mathcal Y$ be the flagged stack over $Y_{0,v}$ and let
$q:C\times\mathcal Y\to\mathcal Y$ be projection. The graph inclusion
$\delta:\mathcal Y\hookrightarrow C\times\mathcal Y$ is a section of
$q$, so its normal line is $N=\delta^*\mathcal O(\Delta)=x^*T_C$.
For a line $L$ on $\Delta\simeq\mathcal Y$ the divisor sequence,
tensored by $q^*L$, gives
\[
 \ch(\delta_*L)=\exp(q^*c_1(L))\bigl(1-\exp(-[\Delta])\bigr),
 \qquad
 q_*\ch_2(\delta_*L)=c_1(L)-\tfrac12c_1(N).
\]
Here $q_*[\Delta]=1$ and $q_*([\Delta]^2)=c_1(N)$ by restriction
to the graph.

In the formal torus reduction the adjoint root line for $\alpha$
changes by $\mathcal O(m\Delta)$ with $m=k\alpha(\ell)$. Compare
the two adjoint lattices by taking their quotients by their
intersection. For $m>0$ the added layers have classes
$\delta_*(L_\alpha\otimes N^j)$ for $1\leq j\leq m$. For $m<0$ we
subtract the layers with $m<j\leq0$. The zero weights are fixed.
With this signed convention the contribution of the root to
$(T_\ell^k)^*A-A$ is
\[
 \sum_{j=1}^{m}\bigl(c_1(L_\alpha)+(j-\tfrac12)c_1(N)\bigr)
   =m c_1(L_\alpha)+\tfrac12 m^2c_1(N).
\]
Summing the linear terms gives $k y_\ell$, and summing the squares
gives $\tfrac12 k^2B_{\adrep}(\ell,\ell)c_1(N)$. This proves the
first formula on the coarse space as well. Indeed the flagged stack
is an orbifold by Theorem~\ref{thm:flag-family}, and its finite
stabilizers have zero higher rational cohomology.

\smallskip\noindent\emph{The flag integral is a Weyl sum.}
The Euler characteristic of $G/\Borel$ is $|\Weyl|$ by its Bruhat
cells. Thus $\pi_*c_{\rm top}(T_\pi)=|\Weyl|$, and the projection
formula makes $\pi^*$ injective over $\QQ$. After this pullback $E_0$
has a Borel reduction, hence a topological torus reduction because
the quotient of a Borel by its torus is contractible. By naturality
of fiber integration we can compute with such a torus reduction.

A regular torus Lie algebra element gives a vertical vector field
on the flag bundle. Its zeros are the sections indexed by $\Weyl$,
one for each Borel containing the torus. At each zero the vertical
derivative is invertible because its eigenvalues are root values.
With the complex orientation each zero section contributes with
multiplicity $+1$ to the relative Euler class. Restriction to the
section indexed by $w$ sends a flag character $\alpha$ to $w\alpha$.
Identifying characters with first Chern classes, we obtain for the
pushforward of $c_{\rm top}(T_\pi)y_\ell^2$ the polynomial
\[
 h\longmapsto\sum_{w\in\Weyl} B_{\adrep}(w\ell,h)^2
\]
on the real cocharacter space. The roots span its dual and are
permuted by $\Weyl$, so $B_{\adrep}$ is positive definite and
Weyl invariant. The self-adjoint operator
\[
 h\longmapsto\sum_{w\in\Weyl}B_{\adrep}(w\ell,h)\,w\ell
\]
commutes with $\Weyl$. Its eigenspaces are invariant, so it is
scalar by irreducibility of the reflection representation of the
simple group $G$. Each summand has trace $B_{\adrep}(\ell,\ell)$.
The Weyl sum of squares is consequently
$|\Weyl|B_{\adrep}(\ell,\ell)B_{\adrep}(h,h)/r$. The nonzero
weights of $\adrep E_0$ are the roots, each with multiplicity one.
Thus $B_{\adrep}(h,h)$ is the trace of $\adrep(h)^2$, and
$\tfrac12B_{\adrep}(h,h)$ represents $\ch_2(\adrep E_0)$.
This gives the claimed coefficient $2|\Weyl|B_{\adrep}(\ell,\ell)/r$.
\end{proof}

\section{A common lowering operator}\label{sec:08-lowering}

We retain the moving mark $x:S\to C$ of Construction~\ref{constr:flag-family}.
Let $\theta\in H^2(X_z,\QQ)$ be the determinant class defining $e$ in
Theorem~\ref{thm:scalar-lefschetz}. We use $m_\beta$ for cup product by an
ordinary class $\beta$, including its action on an intersection complex.
One coroot translation will give both the logarithm that lowers Betti
weights and a morphism of Hitchin direct images. Its double commutator
with $m_\theta$ will determine the normalization.

We use the following construction of diagram weights. Its monodromy
assertion concerns the Hodge--Tate case
\cite[Proposition~4.1 and Lemma~4.3]{openai2026}.

\begin{proposition}\label{prop:diagram-weights}
Let a flat bundle over a compact manifold be given, over a finite good cover, by algebraic fiber families over a common smooth base and locally constant algebraic changes of charts. Suppose their ordinary integral cohomology sheaves are local systems with fiberwise base change. The finite derived limit of their mixed Hodge module direct images gives graded-polarizable variations on the cohomology of the total fibers. If all fiber terms are Hodge--Tate, the total fibers are Hodge--Tate. If all fiber terms are Hodge--Tate and the monodromy of a loop preserves a full lattice, some positive power of that monodromy acts trivially on every weight graded.
\end{proposition}

On the Higgs side we use specialization over the coefficient base. The
restriction maps in the next lemma identify its action on ordinary
cohomology \cite[Lemma~7.2]{openai2026}.

\begin{lemma}\label{lem:proper-specialization}
Let $Y\to\mathbb A^1$ be smooth and $q:Y\to E\times\mathbb A^1$ proper over the line. Assume that over the punctured line the family is a product and that the restriction maps from $H^*(Y)$ to the fibers at zero and one are isomorphisms. An automorphism over $E\times\mathbb G_m$ induces an endomorphism of $Rq_{0*}\QQ_{Y_0}$ whose action is that of its fiber at one transported by the restriction maps.
\end{lemma}

We record how to differentiate a polynomial identity for cup products
after this specialization. The logarithm of the unipotent part is
defined even when the specialized automorphism has a semisimple part.

\begin{lemma}\label{lem:lowering-logarithm}
Let $K$ be an object of a $\QQ$-linear triangulated category with
finite-dimensional morphism spaces. Let $U$ be an automorphism of $K$
and let $D$ be the logarithm of its unipotent part in $\QQ[U]$.
Let $d\in\mathbb Z$, let $c:K\to K[d]$, and suppose that a polynomial
$p(t)$ with coefficients in $\Hom(K,K[d])$ satisfies
$U^k[d]\,c\,U^{-k}=p(k)$ for every integer $k\geq0$. Then
\[
 D[d]\,c-cD=p'(0).
\]
\end{lemma}

\begin{proof}
Write $U=U_{\rm s}U_{\rm u}$ for its commuting semisimple and
unipotent parts. These are rational polynomials in $U$ by Jordan
decomposition in the finite-dimensional algebra $\QQ[U]$. On
$\Hom(K,K[d])$ the operator $B(c')=U[d]\,c'\,U^{-1}$ has semisimple
and unipotent parts given by the same formula for $U_{\rm s}$ and
$U_{\rm u}$. Indeed left and right multiplication commute, so the two
semisimple multiplications are simultaneously diagonalizable over
$\overline{\QQ}$, and the two unipotent multiplications have
unipotent product. A sufficiently high finite difference of $p$
vanishes, so $(B-1)^j c=0$ for some $j$ and $B_{\rm s}c=c$. The nilpotent
operator $c'\mapsto D[d]c'-c'D$ exponentiates to $B_{\rm u}$.
Its exponential with parameter $t$, applied to $c$, thus agrees with
$p(t)$ at every nonnegative integer. The two polynomials have the
same linear coefficient.
\end{proof}

The last input compares the filtered subspaces when the two graded
Lefschetz actions admit a common lowering operator
\cite[Proposition~2.4]{openai2026}.

\begin{lemma}\label{lem:two-filtrations}
Let $V$ be finite-dimensional over $\QQ$ and let $F,G$ be finite increasing exhaustive separated filtrations. Suppose a common $e$ raises each filtration by at most two and induces hard Lefschetz with the same center $R$ on their associated gradeds. If a common $f$ lowers each filtration by at least two and $[[f,e],e]=-2e$ with the usual commutator, then $F_k V=G_k V$ for every integer $k$.
\end{lemma}

\begin{theorem}\label{thm:common-lowering}
Let $g\geq2$, let $G$ be simply connected and simple, and take any $z\in Z(G)$. Identify $\IH^*(X_z)$ and $\IH^*(B_z)$ via the harmonic homeomorphism. There is an $H^1(C,Z(G))$-equivariant rational operator $f$ of degree $-2$ with
\[
 fP_k\subset P_{k-2},\qquad fW_j\subset W_{j-4},\qquad [[f,e],e]=-2e .
\]
On the Dolbeault side $f$ is induced by a morphism $Rh_*I_{X_z}\to(Rh_*I_{X_z})[-2]$. For each $m,k$ the subspaces $P_k\IH^m(X_z)$, $\Psi^*W_{2k}\IH^m(B_z)$, and $\Psi^*W_{2k+1}\IH^m(B_z)$ coincide, also on every central-character summand.
\end{theorem}

\begin{proof}
We identify the Higgs translation with monodromy of a loop in the
ordered Betti torus and compute the weight shift of its logarithm.
We specialize the same translation over the logarithmic Hitchin base.
The determinant on the unweighted family then lets us compute the
double commutator on the scalar intersection complex.

\smallskip\noindent
\emph{Transport of the coroot translation by restriction.}
Fix a nonzero integral coroot-lattice element $\ell$. Let $V\subset T$
be the generic open of Theorem~\ref{thm:regular-cells}. Its construction
removes the root and proper Levi walls and the images of the
nondominant terminal torus maps. On $V$ the ordinary direct images
of the fixed-mark punctured family are local systems with fiberwise
base change. For each deleted translate choose a nontrivial
character equation $\chi(t)=c_\chi$ containing it. Choose $v$ in
the imaginary real cocharacter space outside the root and
Weyl-translated fundamental-weight hyperplanes of
Theorem~\ref{thm:coroot}. Take $v$ small enough that $av$ lies in
the logarithm window about zero and $z\exp(-2\pi i a v)$ lies in the
lissity neighborhood of $z$ in Theorem~\ref{thm:flag-family} for
$0\leq a\leq1$. We can also require
$|\chi(t_*)|\ne |c_\chi|$ for each chosen equation, where
$t_*=z\exp(-2\pi i v)$. Taking logarithms of absolute values excludes
only finitely many proper real affine hyperplanes in the choice of $v$.
The loop
\[
 \gamma(a)=t_*\exp(2\pi i a\ell),\qquad 0\leq a\leq1,
\]
stays in $V$ since the second factor has unit absolute value
under every character. It closes because $\ell$ is integral.

Write $\mathcal Y$ for the full coarse flagged family, and
$\rho_{\lambda,u}:H^*(\mathcal Y)\to H^*(Y_{\lambda,u})$ for
restriction, an isomorphism by Theorem~\ref{thm:flag-family}.
The maps $\Phi_a:Y_{a,v}\to Y_{a,v-a\ell}$ of
Theorem~\ref{thm:coroot} vary continuously in $a$. Indeed the lattice
modification in the formal torus reduction uses finitely many jets,
whose root denominators are nonzero along these arcs since
$\operatorname{Im}\alpha(v)\ne0$ for every root $\alpha$.
The operator
\[
 \rho_{a,v}^{-1}\Phi_a^*\rho_{a,v-a\ell}
\]
is constant in $a$. At any $a_0$ represent a rational homology basis
of the source fiber by compact cycles. Near their supports lift the
interval vector field in smooth orbifold charts, average over each
finite chart group, and glue by a partition of unity. Its short-time
flow transports the cycles in the source family. They remain a basis
because their pairings with the restricted ambient classes stay
constant. Their images under $\Phi_a$ also give homologies in
$\mathcal Y$, so all matrix coefficients of the displayed pullback are
constant, including at the endpoints.

At $a=0$ the displayed operator is
$\mathsf T=\rho_{0,v}^{-1}T_\ell^*\rho_{0,v}$.

\smallskip\noindent
\emph{Logarithmic normal form along the lifted loop.}
At $\lambda=1$ write $\tau(u)=z\exp(-2\pi i u)$ and
$\Xi(u)=-d\iota(1)/n_z+u$. The lift of $\gamma$ is the segment
$u(a)=v-a\ell$. Cover the whole segment by a finite chain of
overlapping polydisks in $\Lie T$. On each polydisk $\tau$ is
biholomorphic onto its image in $V$, and $\operatorname{Im}\alpha(u)$
is nonzero for every root $\alpha$. Such polydisks exist since
$\operatorname{Im}\alpha(u(a))=\operatorname{Im}\alpha(v)$.
We choose the ordered exponent $\Xi(u)$ on each of them. It satisfies
$\exp_H(-2\pi i\Xi(u))=\tau(u)$ since
$\iota(\exp(2\pi i/n_z))=z$.

Take a local coordinate $w$ vanishing on the marking graph and a
Borel-adapted frame. The residue differs from $\Xi(u)$ by an element
of the nilradical. Use the root coordinates of
Proposition~\ref{prop:root-coordinates}
\cite[Exp.~XXII, \S\S~5.5--5.7]{demazure1970} in order of increasing
height. Conjugation in the $\alpha$-root subgroup changes that
coordinate with nonzero coefficient $\alpha(u)$. Every other
coordinate it changes has greater height. This determines a unique holomorphic
unipotent change of frame putting the residue in the ordered torus.
Write the resulting connection as $d+D(w)\,dw/w$ with
$D(w)=\Xi(u)+\sum_{i\ge1}D_i w^i$. At order $\nu\ge1$ a gauge
$\exp(w^\nu X_\nu)$ changes the coefficient by
$(\nu+\operatorname{ad}\Xi(u))X_\nu$. This operator is multiplication
by $\nu$ on the Cartan, including the center, and by $\nu+\alpha(u)$ on
each root space. It is invertible in every direction. Successive
corrections therefore give a unique formal $H$-valued normalizing
gauge with value $1$ at the pole. Its coefficients depend
holomorphically on the parameters.

To check convergence, use a faithful matrix representation of $H$
and write the formal gauge as $Q(w)=\sum_{\nu\ge0}Q_\nu w^\nu$, $Q_0=1$.
The equation $wQ'=Q\Xi(u)-D(w)Q$ gives
\[
 (\nu+\operatorname{ad}\Xi(u))Q_\nu=-\sum_{i=1}^\nu D_iQ_{\nu-i}.
\]
Locally in the family there are $c_0,r_0>0$ with
$\|D_i\|\le c_0r_0^{-i}$. For $\nu>2\sup\|\operatorname{ad}\Xi(u)\|$
on a smaller parameter chart, the inverse on all matrices has norm
at most $2/\nu$ by the geometric series. The finitely many initial
$Q_\nu$ are bounded there by the Lie algebra construction. Choose
$K>0$ so the coefficients of $K(1-w/r_0)^{-2c_0}$ bound those initial
norms. Its coefficients $h_\nu$ satisfy
$\nu h_\nu=2c_0\sum_{i=1}^\nu r_0^{-i}h_{\nu-i}$, so the displayed
recursion gives $\|Q_\nu\|\le h_\nu$ for all $\nu$.
The gauge thus converges holomorphically in $w$ and in the family
parameters. It is invertible near $w=0$ and satisfies the defining
equations of $H$ there since its formal series does.

\smallskip\noindent
\emph{The local extensions glue along the lift.}
In the ordered Borel incidence of Proposition~\ref{prop:complex-puncture},
the peripheral element has Cartan projection $t=\tau(u)$
\cite[Theorems~A and~B]{boalch2011}. In a frame of the given Borel
the same root-height elimination, with invertible coefficients
$1-\alpha(t)$, conjugates the element to $t$. The remaining ordered
frame changes lie in the torus. In this frame attach the model
$d+\Xi(u)\,dw/w$ to the punctured flat bundle using the horizontal
solution $w^{-\Xi(u)}$ on the universal cover of an annulus.
Its monodromy is $t$. In each torus character the chosen exponent
specifies the regular-singular lattice at the smooth marking divisor by
Proposition~\ref{prop:regular-singular}
\cite[Chapter~II, Proposition~5.4, Remark~5.5(ii) and Corollary~5.6]{deligne1970}.
The handle data lie in the kernel $G$ of the abelianization, so the
abelianized flat line on the complement has its given horizontal
section. Its residue in the model is $-1$. The section is therefore
$w$ times a local frame at the pole and gives the prescribed
$(\mathcal O_C(x),d_x)$.
Off the marking graph, flat frames on simply connected opens are
glued by the handle words evaluated on the representation. These
matrices are holomorphic in the representation parameters, as is
the annular gluing in the chosen logarithm chart. Conversely,
parallel transport of a connection depends holomorphically on its
coefficients, and the normalizing gauge above recovers precisely
this extension and its flag.

On an overlap in the lift the exponents agree. In toral frames a
flat isomorphism of the ordered punctured models has the form
$w^{-\Xi(u)}g_0 w^{\Xi(u)}$, with $g_0$ constant in $w$. Single-valuedness
and preservation of the flag put $g_0$ in the centralizer of $t$ in
the Borel, which is the torus. Thus the isomorphism extends as $g_0$
across the pole. Replacing $w$ by $w$ times a holomorphic unit changes
the horizontal solution by a holomorphic torus gauge, using a local
logarithm of the unit. Thus on overlaps in $\Lie T$ the identity
of the punctured data has a unique extension to the lattices.
Uniqueness gives the cocycle identity on triple overlaps.

If the handle monodromies lay in a proper parabolic, their commutator
product $t$ would lie in its derived group. Any parabolic containing
the regular element $t$ contains its centralizing torus, since it
contains a maximal torus through $t$. This would put $t$ on a deleted
Levi wall. An invariant logarithmic reduction restricts to such a
flat reduction on the complement, since the extra factor of $H$
is central. Stability is therefore automatic on both sides.
Fixing the peripheral element to $t$ with its ordered flag leaves
the $G$-tuple modulo $T$, giving $D_t/\!/T$ at a fixed mark.
Conjugation equivariance gives inverse analytic chart maps on
the weighted coarse spaces.

Take a finite good cover of $S$ by surface marking charts. The
coordinate at the pole is relative to the moving graph and the
paths for holonomy move by isotopy, so the fixed-mark comparisons
vary continuously with the mark. A marking change substitutes
words in the handles and conjugates the peripheral
element and its Borel by the same word. The ordered constant model
conjugates with them. A peripheral power fixes this model and its
flag, and the central corrections from the moving root multiply the
lifted handles by locally constant factors that cancel in every
commutator. Thus the extension commutes with these
locally constant algebraic marking changes. Writing
$Y_t^{\mathrm{mov}}$ for the ordered Betti fiber with $S$ retained, we
obtain identifications $\beta_u:Y_{1,u}\to Y_{\tau(u)}^{\mathrm{mov}}$
over the entire lift. Its two ends project to $t_*$. By
Theorem~\ref{thm:coroot} they satisfy
$\beta_{v-\ell}\circ\Phi_1=\beta_v$.

On the marking cover form the finite derived limit of the ordinary
mixed Hodge module direct images, with pullback by the chart changes as
transition maps. Proposition~\ref{prop:enhanced-hodge} identifies its
rational realization with the corresponding limit of cochain
complexes \cite[\S2.1 and Proposition~4.2.6]{tubach2025}. Each chart
intersection is contractible, so cochain descent identifies the
result with ordinary cohomology of the total fiber over $S$.

Here the rational hypotheses suffice for the variation in
Proposition~\ref{prop:diagram-weights}. On $V$ the fixed-mark
fiber is $Y_t$ and Theorem~\ref{thm:regular-cells} gives ordinary
lissity and base change. Near $z$ these hold for the flagged incidence
by Theorem~\ref{thm:flag-family}. Finite sums and cones preserve local
constancy and commute with restriction to a point. Thus the limit
has locally constant cohomology with ordinary base change on both
regions. Along the lift, the restrictions of any class from
$\mathcal Y$ form a flat section of this pulled-back local system.
Thus $\rho_{1,v-\ell}\rho_{1,v}^{-1}$ is Betti parallel transport
$\mathsf P_\gamma$ in the initial and final logarithmic charts.
Closing the lift by the endpoint identification gives
\[
 \begin{aligned}
 \rho_{1,v}\mathsf T\rho_{1,v}^{-1}
 &=\Phi_1^*\rho_{1,v-\ell}\rho_{1,v}^{-1} \\
 &=\Phi_1^*\beta_{v-\ell}^*\,\mathsf P_\gamma\,(\beta_v^*)^{-1}
  =\beta_v^*\,\mathsf P_\gamma\,(\beta_v^*)^{-1}.
 \end{aligned}
\]
At $v$ the chosen exponent agrees with the logarithm window about
$z$ in Theorem~\ref{thm:flag-family}. Uniqueness identifies the
lattices on this overlap, so restriction along $u=av$ transports
the same marked cohomology between $t_*$ and $z$.

\smallskip\noindent
\emph{The logarithm lowers weights on the moving family.}
The fiber base-change maps are isomorphisms in mixed Hodge modules
since they are so on rational realization. Thus each fixed-mark term
carries its algebraic cohomology weights. After the smooth-base
dimension shift, the cohomology Hodge modules of the limit give
graded-polarizable variations by
Proposition~\ref{prop:strict-support}
\cite[Theorem~3.27 and its algebraic remark]{saito1990}. Write
$W^{\mathrm{mov}}$ for their flat weight filtration. The spectral
sequence of the finite cover has sums of fixed-mark cohomology
groups in its first page. They are Hodge--Tate on $V$ by
Theorem~\ref{thm:regular-cells}, and subquotients and extensions
preserve this property. The Hodge numbers of the pure graded
variations are locally constant, so the same conclusion holds along
the radial segment to $z$.

The single operator $\mathsf T$ preserves the full lattice
transported from $H^*(Y_{0,v},\mathbb Z)/\mathrm{torsion}$, since
$T_\ell$ is an automorphism of that finite-type coarse space. Its
intersections with the rational weight subspaces induce full
invariant lattices on their successive quotients. On each nonzero
graded piece the flat polarization is definite up to sign, since
there is just one Hodge type $(j,j)$. The isometries of a definite
lattice form a finite group, as there are only finitely many choices
for the image of each basis vector of prescribed norm. Choose one
$M>0$ killing the graded monodromy of this loop in every degree.
The odd gradeds vanish, so $\mathsf T^M-1$ sends
$W^{\mathrm{mov}}_j$ into $W^{\mathrm{mov}}_{j-2}$ and is nilpotent.
Put
\[
 N=M^{-1}\log(\mathsf T^M),\qquad
 N_{\lambda,u}=\rho_{\lambda,u}N\rho_{\lambda,u}^{-1}.
\]
The logarithm is a finite rational sum. It is a derivation on
ordinary cohomology, since the polynomial $\exp(tN)$ preserves
products for $t=Mq$ at all positive integers $q$, and differentiation
at zero gives the Leibniz rule. By flat transport $N_{1,0}$ lowers
the weights of the marked Betti fiber by at least two.

\smallskip\noindent
\emph{Passage to the native scalar weights.}
Let $\pr$ denote projection from $S$ times the scalar space to the
scalar space on either side. Use the unit on $S$ for $\pr^*$ and
integration against its complex orientation for $\pr_*$. Define
\begin{equation}\label{eq:lowering-scalar-operator}
 f'=\pr_*L_0 N_{0,0}^{\,2}J_0\pr^* .
\end{equation}
The endpoint identification of Theorem~\ref{thm:flag-family} carries
this to $\pr_*L_1 N_{1,0}^{\,2}J_1\pr^*$ under $\Psi$. In the
constant scalar diagram the limit is
\[
 C^*(\text{nerve of the cover},\QQ)\otimes R\Gamma(B_z,I_{B_z}).
\]
The nerve cochains consist of copies of $\QQ(0)$, so every degree
of $H^*(S,\QQ)$ has diagram weight zero and the second factor has
its native intersection-cohomology weights. Both the unit and the
orientation trace preserve these weights. The semismall maps of
Theorem~\ref{thm:flag-family} commute with the marking changes as
Hodge-module maps. The inclusion $J_1$ raises weight by $2b$ and
$L_1$ lowers it by $2b$, from their opposite Tate twists. In the
harmonic identification this gives $f'W_j\subset W_{j-4}$. The two
ordinary shifts of the flag maps also cancel, leaving the degree
$-2$ of the curve trace.

\smallskip\noindent
\emph{Specialization over the full logarithmic coefficient base.}
Let $\mathcal E\to S$ be the bundle with fiber at $\xi\in S$ given by
\[
 \mathcal E_\xi=\bigoplus_{i=1}^r
 H^0\bigl(C,K_C(x(\xi))^{\otimes d_i}\bigr),
\]
where $d_i$ are the degrees of the basic invariants of $\Lie G$.
The first cohomology of these line bundles vanishes by degree.
The holomorphic coefficients form the closed subbundle
$S\times\Hit\subset\mathcal E$, and the abelianized field is fixed.
On the Higgs line $\lambda=0$, $u=sv$, write
$q:\mathcal Y_{\rm line}\to\mathcal E\times\mathbb A^1_s$ for the
coefficient map together with $s$.

We check properness of $q$ with the moving pole. Locally on $S$,
embed the moving twist $K_C(x(\xi))$ in a fixed sufficiently positive
line bundle on $C$ by multiplication by a section nonzero on each
curve fiber. Such sections exist by relative generation after
increasing the degree. Divisibility of a field by this section is
vanishing on its relative Cartier zero divisor, a closed condition.
Saturation on the curve gives the same invariant parabolic
reductions before and after multiplication. This closed substack
therefore gives a closed subspace on the good quotient by
Proposition~\ref{prop:good-moduli-descent}
\cite[Lemma~4.14]{alper2013}. The coefficients embed by the
corresponding powers of the section. Properness of the fixed-twist
map in Proposition~\ref{prop:positive-twist}
\cite[Proposition~3.28(i)]{decataldo2025} now gives properness for
the moving unweighted map, also after fixing the abelianization.
Over the unweighted quotient the flag incidence with its small
polarization is projective. Indeed on the quotient charts of
Proposition~\ref{prop:local-quotient}
\cite[Theorem~4.12]{alper2020} it is the relative Proj of the
invariant section algebra of the polarized flag incidence. With
tiny weights a nonzero integral stability degree keeps its sign,
and the flag polarization tests the reductions of degree zero.
Fixing the ordered residue to $sv$ imposes closed equations. This
proves properness over $\mathcal E\times\mathbb A^1$.

Scaling the Higgs field identifies the punctured line-family with
$Y_{0,v}\times\mathbb G_m$. Conjugating $T_\ell$ by scaling gives
an automorphism over $\mathcal E\times\mathbb G_m$, since $T_\ell$
preserves the coefficients and scaling multiplies the $i$th
coefficient by $s^{d_i}$. Let $q_0:Y_{0,0}\to\mathcal E$ be the
special fiber map and put $\mathcal K=Rq_{0*}\QQ_{Y_{0,0}}$.
Lemma~\ref{lem:proper-specialization} applies in the orbifold
charts of Theorem~\ref{thm:flag-family}. In detail, smoothness gives
the specialization isomorphism $\QQ_{Y_{0,0}}\simeq\psi\QQ_{\mathcal
Y_{\rm line}}$ for unshifted nearby cycles on a smooth chart.
Finite proper pushforward and the rational invariant projector
give the same isomorphism on the coarse chart. Proper commutation
with $q$ then specializes the punctured pullback to an automorphism
$U$ of $\mathcal K$ over $\mathcal E$.

For its action on ordinary cohomology, pull the punctured product
to the universal cover of $\mathbb G_m$. Restriction to a lift
of $1$ identifies its cohomology with $H^*(Y_{0,v})$. Restriction
to the zero slice in the definition of nearby cycles gives a map
from the same cohomology to
$H^*(\mathcal E,\psi Rq_*\QQ)\simeq H^*(Y_{0,0})$.
Precomposing this map with pullback from $\mathcal Y_{\rm line}$
gives ordinary restriction to $Y_{0,0}$ by naturality of the
specialization unit. Both endpoint restrictions from
$\mathcal Y_{\rm line}$ are isomorphisms by
Theorem~\ref{thm:flag-family}. The comparison intertwines the two
actions since the punctured automorphism lies over $\mathcal E$.
Thus $U$ acts by $\rho_{0,0}\mathsf T\rho_{0,0}^{-1}$.

Bounded constructible complexes on $\mathcal E$ have finite-dimensional
morphism spaces, by constructibility of derived Hom and finite
triangulation. Take $\mathcal N=\log U_{\rm u}$, a rational polynomial
in $U$ as in Lemma~\ref{lem:lowering-logarithm}. Under hypercohomology
the commuting semisimple and unipotent factors map to the corresponding
factors of the cohomology action. Its $M$th power is unipotent, so
$\mathcal N$ induces precisely $N_{0,0}$.
Push $J_0,L_0$ to $\mathcal E$ and compose them with $\mathcal N^2$
as in \eqref{eq:lowering-scalar-operator}. Their shifts cancel, giving
an endomorphism of the closed pushforward of
$R(\id_S\times h)_*(\QQ_S\boxtimes I_{X_z})$. Closed pushforward
is fully faithful. We thus have an endomorphism on $S\times\Hit$.
Pushing to $\Hit$ and composing with the unit
$\QQ\to R\Gamma(S,\QQ)$ and the trace $R\Gamma(S,\QQ)\to\QQ[-2]$
gives a morphism
\[
 \mathcal F':Rh_*I_{X_z}\longrightarrow (Rh_*I_{X_z})[-2]
\]
inducing $f'$. Shift both sides by $\dim X_z$ to use perverse
normalization. Truncating at $k-d_h$ on the source gives truncation
at $k-d_h-2$ before the shift $[-2]$ on the target. Taking images
in intersection cohomology gives $f'P_k\subset P_{k-2}$.

\smallskip\noindent
\emph{The adjoint cup descends on the unweighted central family.}
Let $\mathcal V$ be the universal adjoint vector bundle with fiber
$\Lie G$ on the curve times the moduli stack. Finite stabilizers on
the flagged stack identify its rational cohomology with coarse
cohomology. In particular $A=\int_C\ch_2(\mathcal V)$ and the flag
class $y_\ell$ of Theorem~\ref{thm:coroot} are ordinary classes on
$\mathcal Y$. To compare $A$ with $\theta$ along the scalar support
we descend the line $\det R\Gamma_C(\mathcal V\otimes F)$, for the
line $F$ of degree $g-1$ defining $\theta$.

At an unweighted semistable Higgs point, $\mathcal V$ is semistable
of degree zero by Proposition~\ref{prop:meromorphic-moduli}
\cite[Corollary~2.33]{fernandezherrero2025}. Here the central
summand of $\Lie H$ is trivial and splitting it off preserves
semistability of slope zero. A semisimple stabilizer element has
constant eigenvalues on $C$ and splits $\mathcal V$ into invariant
eigenbundles. Each has nonpositive degree and the sum of their
degrees is zero, so each has degree
zero. This degree assertion also holds on the central $u=0$ line
at $\lambda\ne0$. The ordered residue is central modulo the
nilradical, so the adjoint residue is nilpotent. After division by
$\lambda$, the connection on each eigenbundle has residue of trace
zero. Its determinant therefore has a holomorphic connection and
degree zero.

Choose a rational section to write a line bundle $L$ on $C$ as the
line bundle of a divisor. Adding a point to the divisor increases
the Euler characteristic by one, by the length-one quotient.
Starting with $\chi(\mathcal O_C)=1-g$ gives $\chi(L)=1-g+\deg L$
for every line bundle $L$. A line in the generic fiber of a bundle
extends by saturation to a line subbundle with locally free quotient
on the smooth curve. Induction thus filters each eigenbundle
$\mathcal B_\mu$ of eigenvalue $\mu$ by subbundles with line
quotients. Additivity gives
\[
 \chi(\mathcal B_\mu\otimes F)
   =\deg\mathcal B_\mu+
      \operatorname{rk}(\mathcal B_\mu)(1-g+\deg F)=0 .
\]
The semisimple element acts on the determinant by the product of
$\mu^{\chi(\mathcal B_\mu\otimes F)}$ over its eigenvalues, hence by
one. Unipotent elements act trivially on a line, so the character of
every closed stabilizer is trivial. Proposition~\ref{prop:good-moduli-descent}
gives the descended line, including at strictly semistable points
\cite[Theorem~10.3]{alper2013}.

At $\lambda=u=0$ the flagged stack with moving mark is a smooth
complex algebraic orbifold of finite type by
Construction~\ref{constr:flag-family} and Theorem~\ref{thm:flag-family}.
The universal $\mathcal V$ is a vector bundle on its product with
the smooth projective connected complex curve $C$. Its determinant character
is trivial on the connected semisimple adjoint group, so
$c_1(\mathcal V)=0$. With $F$ pulled back from $C$,
Lemma~\ref{lem:curve-determinant} identifies the first Chern class
of the pulled-back determinant with $\int_C\ch_2(\mathcal V)$.
Under the rational coarse-space identification this is $A|_{Y_{0,0}}$.
On $S\times X_z$ the central tensor correcting the moving mark acts
trivially on $\mathcal V$. By uniqueness of descent the line there
is the pullback of the scalar determinant, with class $\pr^*\theta$.
Consequently both $J_0$ and $L_0$ intertwine $m_A$ and
$m_{\pr^*\theta}$ by the projection formula on the full unweighted
target.

\smallskip\noindent
\emph{The double commutator on the scalar intersection complex.}
Put $\eta=B_{\adrep}(\ell,\ell)x^*c_1(T_C)$, pulled back from $S$.
On $Y_{0,v}$ the translation formula of Theorem~\ref{thm:coroot}
gives $(T_\ell^k)^*A=A+k y_\ell+k^2\eta/2$. The underlying bundle
and flag are unchanged by scaling the field, so these classes pull
back from $Y_{0,v}$ in the punctured product. The formula is thus
an identity of ordinary cup morphisms on that product. All three
classes extend over $\mathcal Y_{\rm line}$. Naturality of the
specialization unit and proper pushforward give, in
$\Hom(\mathcal K,\mathcal K[2])$,
\[
 U^k[2]\,m_A\,U^{-k}=m_A+k\,m_{y_\ell}+\tfrac12 k^2m_\eta .
\]
Lemma~\ref{lem:lowering-logarithm} gives
$[\mathcal N,m_A]=m_{y_\ell}$, with shifts understood in
compositions. Since the two cup products commute,
\[
 [[\mathcal N^2,m_A],m_A]
   =[\mathcal N m_{y_\ell}+m_{y_\ell}\mathcal N,m_A]
   =2m_{y_\ell^2}.
\]

This last cup product can be pushed forward along the flag-forgetful
map before taking Hitchin coefficients. Over its unweighted target
the composition $2L_0m_{y_\ell^2}J_0$ has degree four on the
closed pushforward of $\QQ_S\boxtimes I_{X_z}$. Pull it through
this closed embedding and apply the unit and trace along $S$. This
gives $D_X:I_{X_z}\to I_{X_z}[2]$. The intertwining of both flag
maps with the descended cup, and the projection formula for $\pr$,
identify the derived commutator on $\Hit$ as
\[
 [[\mathcal F',Rh_*m_\theta],Rh_*m_\theta]=Rh_*D_X .
\]

Let $X^{\mathrm{rs}}\subset X_z$ be the regularly stable open. Over
$S\times X^{\mathrm{rs}}$
the scalar flags form the full flag bundle $\pi$ of the adjoint
bundle evaluated at $x$. Here $J_0$ is flag pullback followed by
Gysin for the inclusion of the flags, and $L_0$ is restriction
followed by flag integration. The scalar flags are cut out by the
vanishing of the nilradical residue. At a regularly stable scalar
point the obstruction to prescribing the framed first-order residue
lies in degree two of the adjoint Higgs deformation complex, dual
to the infinitesimal adjoint stabilizer, which vanishes. Thus the
residue cuts out the flags regularly, with normal the nilradical
bundle. Residue trivializes $K_C(x)|_x$, and the adjoint pairing
identifies the nilradical bundle with $T_\pi^\vee$,
so self-intersection contributes $(-1)^b c_b(T_\pi)$. Thus $D_X|_{X^{\mathrm{rs}}}$
is cup by
\[
 2(-1)^b\pr_*\pi_*\bigl(c_b(T_\pi)y_\ell^2\bigr)
  =\frac{4(-1)^b|\Weyl|}{r}B_{\adrep}(\ell,\ell)\,
      \pr_*\ch_2(\mathcal V|_{x}) .
\]
The equality is the flag integral in Theorem~\ref{thm:coroot}.
The same vanishing of the obstruction space gives a smooth stack on
the regularly stable locus. Its central stabilizers act trivially on
deformations, so $X^{\mathrm{rs}}$ is a smooth finite-type variety.
Both the central inertia on the curve and these stabilizers act
trivially on the adjoint. It descends to a vector bundle of trivial
determinant on $C\times X^{\mathrm{rs}}$, and its evaluation at the
mark is its pullback by $x\times\id_{X^{\mathrm{rs}}}$. Writing
$\delta=\deg(x:S\to C)$, we have $x_*[S]=\delta[C]$. Applying
Lemma~\ref{lem:curve-determinant} on this smooth base with the same
line $F$ on $C$, we obtain
\[
 \pr_*\ch_2(\mathcal V|_x)
 =\delta\int_C\ch_2(\mathcal V|_{C\times X^{\mathrm{rs}}})
 =\delta\,\theta|_{X^{\mathrm{rs}}}.
\]
The restriction injectivity of
Theorem~\ref{thm:scalar-lefschetz} now gives the identity
\[
 D_X=\frac{4(-1)^b\delta|\Weyl|}{r}
           B_{\adrep}(\ell,\ell)\,m_\theta
 \quad\text{in }\Hom(I_{X_z},I_{X_z}[2]).
\]

\smallskip\noindent
\emph{Normalization and equality of subspaces.}
The roots span the real character space, so
$B_{\adrep}(\ell,\ell)=\sum_\alpha\alpha(\ell)^2>0$. Multiply
$\mathcal F'$ by
\[
 \frac{(-1)^{b+1}r}{2\delta|\Weyl|B_{\adrep}(\ell,\ell)}
\]
and average its conjugates under $H^1(C,Z(G))$. Central twists act
over $\Hit$, preserve the adjoint determinant, and act algebraically
on the matched Betti space. The averaged morphism therefore induces
a rational equivariant $f$ with the same perverse and weight
bounds. The identity for $D_X$ gives $[[f,e],e]=-2e$.

On $\bigoplus_m\IH^m(X_z)$ take the two filtrations with steps
$P_k$ and $\Psi^*W_{2k}$. Both are finite, exhaustive and separated.
Theorem~\ref{thm:scalar-lefschetz} gives $e$ shift at most two for
both filtrations and hard Lefschetz on both gradeds with center $R$.
Here the scalar weights are Hodge--Tate, so the $k$th graded for
the second filtration is $\Psi^*\Gr^W_{2k}$. The bound by four on
native weight gives $f$ shift at most $-2$ for this filtration.
Lemma~\ref{lem:two-filtrations} thus gives $P_k=\Psi^*W_{2k}$ as
subspaces of the common rational cohomology. Intersecting with
$\IH^m(X_z)$ gives the degreewise identity, and
$\Gr^W_{2k+1}=0$ gives the adjacent odd step. After extending
scalars to $\CC$, applying each character projector of
$H^1(C,Z(G))$ gives the asserted equalities on its summand.
\end{proof}

\section{Components and central isogenies}\label{sec:09-components}

We retain the curve, the full Hitchin base and the harmonic homeomorphism
of Setup~\ref{setup:curve-group}. We work on the reduced coarse spaces.
In genus one a finite cover by torus moduli computes the defect of the
Hitchin map in each flat type. In every positive genus a central isogeny
expresses the two filtrations in a given type in terms of the scalar factors.

\begin{proposition}\label{prop:proper-base-change}
For a proper morphism of schemes and a finite abelian étale coefficient sheaf, the higher direct images commute with base change and their geometric stalks are the corresponding cohomology groups of the fibers.
\end{proposition}

For the projection of a constant family of curves, this identifies the
sheaves of lifting obstructions in degree two and of twists in degree one
\cite[Expos\'e~XII, Th\'eor\`eme~5.1(iii) and Corollaire~5.2(iii)]{artin1973}.

On an elliptic curve, fix oriented generators of the fundamental group.
Lift the two holonomies of a semisimple commuting pair to
$Z(G)^\circ\times G_{\mathrm{sc}}$, where $G_{\mathrm{sc}}$ is the simply
connected cover of $[G,G]$. Their commutator is $(1,c)$ in the kernel
of the isogeny to $G$. Central changes of lifts preserve $c$. In the
central extension used to parametrize representations, the central
$\mathbb R$ acts by $s\mapsto\exp(su)$ for $u\in\Lie(Z(G)^\circ)$.
The quotient by this $\mathbb R$ is $\mathbb Z^2$, so the ordinary
representations are precisely those of types $(0,c)$, including nontrivial $c$
\cite[\S\S2.2--2.3, Remark~2.3]{franco2019}.

\begin{definition}\label{def:components-residual-torus}
For a semisimple commuting pair in $G$ of lifted commutator $(1,c)$,
choose a maximal torus $S_c$ of its common centralizer and put
$L_c=Z_G(S_c)$. The \emph{residual torus} and the \emph{relative Weyl
group} are
\[
 T_c=L_c/[L_c,L_c]\simeq S_c/(S_c\cap[L_c,L_c]),
 \qquad \Weyl_c=N_G(S_c)/L_c .
\]
\end{definition}

Indeed $S_c=Z(L_c)^\circ$, since the connected center of $L_c$ contains
$S_c$ and centralizes the pair. The conjugacy class of $S_c$ depends
only on the sector \cite[\S6.2]{li2024}.

\begin{proposition}\label{prop:elliptic-normalization}
For a connected complex reductive group on an elliptic curve, in each flat type the Higgs and central-representation coarse spaces admit bijective normalizations by residual Weyl quotients. On the Higgs cover the Hitchin map is induced by projection to the Lie algebra of the residual torus followed by the invariant-polynomial map.
\end{proposition}

The cocharacter lattice in both covers is $X_*(T_c)$. The isogeny $S_c\to T_c$
identifies their Lie algebras
\cite[Theorem~3.14, Proposition~4.1, Theorem~5.3 and Corollary~5.4]{franco2019}.
For the closed-point parametrization one fixes a commuting pair in
$[L_c,L_c]$ of lifted commutator $(1,c)$.

\begin{proposition}\label{prop:elliptic-pairs}
In a fixed lifted-commutator sector, the conjugacy classes of semisimple commuting pairs are parametrized by pairs in the residual torus modulo its relative Weyl group. The fixed pair in the derived Levi has finite centralizer in that derived group.
\end{proposition}

Before passing to $T_c$, the parameters multiply the two entries of this
fixed pair by elements of $S_c$. This describes the map on closed points
\cite[\S6.2, Proposition~6.2.1]{li2024}.

\begin{proposition}\label{prop:ordinary-projectivity}
For a smooth projective family of curves and connected complex reductive structure group the ordinary relative Hitchin morphism of semiharmonic Higgs moduli is projective.
\end{proposition}

We use projectivity over the full base after restricting to a fixed curve
and an open and closed flat type \cite[Proposition~2.2.2]{decataldo2021}.

\begin{proposition}\label{prop:intersection-invariance}
On a complex algebraic pseudomanifold the rational middle-perversity intersection complex with constant generic coefficients is determined intrinsically by the topology with its ordinary normalization.
\end{proposition}

In particular the harmonic homeomorphism identifies $I_{\Bet}$ with
$I_{\Dol}$ by pullback, and hence identifies ordinary intersection
cohomology in the same degree
\cite[\S\S4.1--4.3]{goresky1983}.
On a pure-dimensional union we take the sum of the intersection complexes
of its irreducible components.

\begin{lemma}\label{lem:components-finite-summand}
Let $q:Y\to X$ be a finite surjection of reduced complex varieties, with
$X$ irreducible and $Y$ pure of dimension $\dim X$. The inclusion of
constants on the generic fiber induces a split inclusion
$\IC_X\hookrightarrow q_*\IC_Y$, also for the intersection Hodge modules.
If a finite group $\Gamma$ acts on $Y$ over $X$ and acts transitively
on the geometric generic fiber, this inclusion identifies $\IC_X$ with
$(q_*\IC_Y)^\Gamma$.
\end{lemma}

\begin{proof}
Let $n=\dim X$. Choose a smooth dense open $U\subset X$ over which $q$
is finite \'etale with smooth source. Finite direct image is perverse
exact. Indeed, finite fibers preserve the stalk support inequalities
for the ordinary cohomology sheaves, and proper duality gives the
cosupport inequalities. The strict inequalities for middle extension
across the complement of $U$ are preserved for the same reason. Thus
$q_*\IC_Y$ is the middle extension of the permutation local system
$(q|_{q^{-1}U})_*\QQ[n]$. The diagonal inclusion of constants in this
system is split by the trace divided by the degree. Both maps extend by
middle extension. For a transitive action the averaging projector on
the generic fiber has precisely this diagonal as image.

The permutation system is a variation of type $(0,0)$ before shifting.
Diagonal and trace are maps of variations. Projective direct image and
uniqueness of the pure extension with strict support give the same
splitting in Hodge modules, by Propositions~\ref{prop:projective-hodge}
and~\ref{prop:strict-support}
\cite[Th\'eor\`eme~5.3.1]{saito1988}
\cite[Th\'eor\`eme~3.21]{saito1990}. Its ordinary direct image to a point
therefore gives the intrinsic weight filtration on the downstairs summand.
\end{proof}

\begin{lemma}\label{lem:components-intersection-kunneth}
Let $Z_1,\ldots,Z_s$ be irreducible complex quasi-projective varieties,
with $s\geq1$, and put $Z=\prod_i Z_i$. The identity on constants over the
product of the smooth loci extends to an isomorphism
$\boxtimes_i I_{Z_i}\simeq I_Z$. For every integer $m$, the resulting
cross product is an isomorphism of mixed Hodge structures
\[
 \bigoplus_{m_1+\cdots+m_s=m}\ \bigotimes_{i=1}^s\IH^{m_i}(Z_i)
 \ \longrightarrow\ \IH^m(Z).
\]
\end{lemma}

\begin{proof}
We identify the intersection Hodge module on $Z$ and use the adjunction
for the maps to a point to construct the cross product.

\emph{The coefficient on the product.}
Write $n_i=\dim Z_i$, $n=\sum_i n_i$, and let $U$ be the product of the
smooth loci. On $U$ the rational complex $\boxtimes_i\IC_{Z_i}$ is
$\QQ_U[n]$. The support and cosupport bounds add on product strata.
On each stratum outside $U$ a boundary factor makes each of the bounds
strict. This characterizes $\IC_Z$ by middle extension, and shifting
by $-n$ gives the asserted identification of the $I_{Z_i}$ on the product.

Let $M_i$ be the intersection Hodge module on $Z_i$. The exterior product
takes the rational parts to $\boxtimes_i\IC_{Z_i}$, just identified with $\IC_Z$.
Since rational realization is faithful and exact on the perverse hearts,
this product is concentrated in perverse degree zero and has no subobject
or quotient supported outside $U$. Its restriction to $U$ is the constant
variation shifted by $n$, of Hodge-module weight $n$. Thus its weight
step $W_{n-1}$ and its quotient by $W_n$ are supported outside $U$
and both vanish. The product equals its polarizable graded piece of
weight $n$. Proposition~\ref{prop:strict-support} identifies this
extension of the constant variation with the intersection Hodge module
on $Z$.

\emph{The cross product on cohomology.}
Let $a_i:Z_i\to\mathrm{pt}$ and $a:Z\to\mathrm{pt}$ be the structure
maps, and put $E_i=M_i[-n_i]$. Taking the exterior product of the
counits $a_i^*Ra_{i*}E_i\to E_i$ gives a map
$a^*(\bigotimes_i Ra_{i*}E_i)\to\boxtimes_i E_i$. Its adjoint is a
morphism in the derived category of mixed Hodge structures
\[
 \bigotimes_i Ra_{i*}E_i\ \longrightarrow\ Ra_*(\boxtimes_i E_i).
\]
The structure maps are of finite type and the complexes are bounded
and constructible. Proposition~\ref{prop:enhanced-hodge} therefore
identifies the realized adjunctions with those for rational sheaves
\cite[\S2.1 and Proposition~4.2.6]{tubach2025}. The underlying map is
the ordinary cross product for the $I_{Z_i}$, a quasi-isomorphism by
rational K\"unneth. Forgetting the mixed Hodge structures detects
isomorphisms. Since their tensor product is exact, tensoring cocycles
identifies the degree-$m$ cohomology of the source with the displayed
sum over multidegrees. The target in that degree is $\IH^m(Z)$ with its
intrinsic mixed Hodge structure by the coefficient identification above.
\end{proof}

For a complex torus $S$ write $X_*(S)=\Hom(\mathbb G_m,S)$ and put
\[
 J(S)=\Pic^0(C)\otimes_{\mathbb Z}X_*(S),\qquad
 V(S)=H^0(C,K_C)\otimes_{\CC}\Lie S .
\]
In a basis of cocharacters the degree-zero Higgs space of $S$
parametrizes $\dim S$ degree-zero line bundles with their Higgs fields. Its Hitchin
map is the projection $h_S:J(S)\times V(S)\to V(S)$.

\begin{lemma}\label{lem:components-torus-projection}
Let $C$ be a smooth projective connected complex curve of genus $g$,
let $S$ be a complex torus, and let $\beta:V(S)\to A$ be a finite
morphism of complex varieties. Then $\beta h_S$ has defect $g\dim S$.
For every $m,k\in\mathbb Z$, its perverse filtration in degree $m$ is zero
for $k<m$ and full for $k\geq m$. The group $H^m(S^{2g})$ is pure of
weight $2m$ for every $m$.
\end{lemma}

\begin{proof}
Put $a=g\dim S$, the dimension of both $J(S)$ and $V(S)$. The image
of $\beta$ has dimension $a$, and each nonempty reduced fiber of
$\beta h_S$ is a finite disjoint union of copies of $J(S)$. The relative
square thus has dimension $3a$ and the source has dimension $2a$.
Writing $V=V(S)$, the product projection gives
\[
 Rh_{S*}\QQ_{J(S)\times V}[2a]
 \simeq\bigoplus_{j=0}^{2a}
 H^j(J(S))\otimes\QQ_V[a][a-j].
\]
Since $\QQ_V[a]$ is perverse, the $j$th term has perverse degree $j-a$. Finite direct
image by $\beta$ preserves perverse truncations and global
hypercohomology. At cutoff $k-a$ the surviving terms have $j\leq k$,
and contractibility of $V$ leaves only $j=m$ in degree $m-2a$.
Finally, $S^{2g}\simeq(\CC^\times)^{2a}$. The Gysin sequence for
$\{0,\infty\}\subset\mathbb P^1$ gives $H^1(\CC^\times)=\QQ(-1)$
and vanishing in higher degrees. For $a>0$, each nonzero degree-$m$
term in Lemma~\ref{lem:components-intersection-kunneth} is therefore
$\QQ(-m)$. For $a=0$ the space $S^{2g}$ is a point.
\end{proof}

\begin{proposition}\label{prop:small-genus}
For a connected complex reductive $G$ and a smooth projective connected complex curve of genus zero or one, on each flat component the filtrations $P_k$, $\Psi^*W_{2k}$ and $\Psi^*W_{2k+1}$ on $\IH^m$ are zero for $k<m$ and the whole space for $k\geq m$.
\end{proposition}

\begin{proof}
We compute the genus-zero filtration directly. In genus one we realize
each flat type by finite maps from torus moduli and compute the two
filtrations on their intersection-complex summands.

\emph{The genus-zero component.}
Here $\pi_1 C$ is trivial, so $\Bet$ and its harmonic partner are
points. The defect is zero. The unique nonzero cohomology group is
$\QQ$ in degree zero, with perversity and weight both zero.

\emph{Finite covers in an elliptic sector.}
Fix $c$ and the groups of Definition~\ref{def:components-residual-torus}.
Choose a nonzero differential on $C$. Proposition~\ref{prop:elliptic-normalization}
gives the normalizations
$(J(T_c)\times\Lie S_c)/\Weyl_c$ and $T_c^2/\Weyl_c$.
To describe the covers before the isogeny $S_c\to T_c$, choose the
commuting pair $(x_c,y_c)$ in $[L_c,L_c]$ of
Proposition~\ref{prop:elliptic-pairs}. The Betti morphism
\[
 q_{\mathrm B,c}:S_c^2\longrightarrow\Bet,\qquad
 (s_1,s_2)\longmapsto [(s_1x_c,s_2y_c)]
\]
is surjective and has finite fibers by the closed-point parametrization.
It is finite as a morphism. Indeed, record the two individual
conjugacy classes in $(G/\!/G)^2$. Each of $x_c,y_c$ belongs to a
maximal torus of $L_c$ containing $S_c$. In its respective maximal torus
the translate $S_c x_c$ or $S_c y_c$ is closed, and the map to
$G/\!/G$ is the finite Weyl quotient. The composite from $S_c^2$ to
$(G/\!/G)^2$ is therefore finite. Its base change to $\Bet$ contains
the graph of $q_{\mathrm B,c}$ as a closed subvariety, proving finiteness.

The subgroup generated by $x_c,y_c$ lies in their finite common
centralizer in $[L_c,L_c]$. Its flat bundle admits a parallel compact
reduction, so its Higgs partner has zero Higgs field. Multiplying this
fixed bundle by the torus Higgs family given by the Poincar\'e bundles and
extending the structure group from $S_c\times[L_c,L_c]$ to $G$ gives
an algebraic map $q_{\mathrm D,c}:J(S_c)\times V(S_c)\to\Dol$.
For a torus Higgs bundle with harmonic holonomies $(s_1,s_2)$, its image
has harmonic holonomies $(s_1x_c,s_2y_c)$ by tensor compatibility in
Proposition~\ref{prop:harmonic-gerbe}
\cite[Theorems~6.10, 8.8 and~9.7]{simpson2011}. Thus $q_{\mathrm D,c}$
is surjective with finite fibers.
Its composite with $h$ is $\beta_c h_{S_c}$, where, in the chosen
trivialization of $K_C$,
\[
 \beta_c: V(S_c)=\Lie S_c\ \hookrightarrow\
 \Lie T\longrightarrow(\Lie T)/\Weyl=\Hit .
\]
Here $T$ is a maximal torus of $G$ containing $S_c$ and $\Weyl$ its
Weyl group. Invariant polynomials evaluate on the toral Higgs field,
so $\beta_c$ is a closed linear inclusion followed by a finite map.
Now $\beta_c h_{S_c}$ is proper and $\Dol$ is separated over $\Hit$.
The graph construction makes $q_{\mathrm D,c}$ proper, hence finite.

\emph{The defect and the two jumps.}
Put $e_c=\dim S_c$. Finiteness gives $\dim\Dol=2e_c$. Each nonempty
Hitchin fiber is the finite image of a finite union of copies of
$J(S_c)$, and the image of $h$ has dimension $e_c$. Consequently
\[
 \dim(\Dol\times_{\Hit}\Dol)=3e_c,\qquad d_h=e_c .
\]
Lemma~\ref{lem:components-finite-summand} realizes $\IC_{\Dol}$ as a
summand of $q_{\mathrm D,c*}\QQ[2e_c]$. Truncation, hypercohomology
and the image defining $P_k$ respect this splitting. The defect just
computed is the one in Lemma~\ref{lem:components-torus-projection} for
$\beta_c h_{S_c}$, so its degree-$m$ jump at $m$ passes to $\IH^m(\Dol)$.
The finite surjection $q_{\mathrm B,c}:S_c^2\to\Bet$ has irreducible
target of the same dimension as its source. Applying
Lemma~\ref{lem:components-finite-summand} to this map identifies
$\IH^m(\Bet)$ as a Hodge summand of $H^m(S_c^2)$.
By Lemma~\ref{lem:components-torus-projection} with $g=1$ and $S=S_c$,
this ambient group is pure of weight $2m$. The two filtrations therefore
have the stated zero and full subspaces in each degree.
Proposition~\ref{prop:intersection-invariance}
identifies these subspaces under the given $\Psi^*$.
\end{proof}

\begin{example}\label{ex:components-elliptic-defects}
For elliptic $\mathrm{PGL}_2$ the neutral sector has residual rank one.
In the other sector the lifts $A,B\in\mathrm{SL}_2$ anticommute. Since
$A$ is conjugate to $-A$, its eigenvalues are $i,-i$. In this eigenbasis
$B$ exchanges the two lines, and diagonal conjugation puts its off-diagonal
entries equal to $1,-1$. This sector is a point, with $S_c=1$ and
$[L_c,L_c]=\mathrm{PGL}_2$. Thus the two components have dimensions
$2,0$ and defects $1,0$. A uniform truncation at $k-a$ would place their
degree-zero units first at $a-1$ and $a$, respectively. The componentwise
cutoff places each unit at level zero, its half-weight.
\end{example}

On a disjoint union of types we take the direct sum of the resulting
filtered spaces.

\begin{proposition}\label{prop:central-descent}
Suppose $g\geq1$ and $T_0\times\prod_\nu G_\nu\to G$ is a central isogeny with finite kernel $F_0$, with $T_0$ a torus and the $G_\nu$ simply connected simple. Fix a lifting obstruction $(1,(z_\nu))\in F_0$. In the corresponding type the two filtered intersection cohomologies for $G$ are the $H^1(C,F_0)$-invariant subspaces of the tensor products of the torus and the scalar factors $(X_{z_\nu},B_{z_\nu})$. Each filtration on the tensor product is its convolution filtration. The harmonic comparison is induced by the tensor product of the factor comparisons. In degree $m$ the torus comparison identifies the single perverse jump $m$ with the single weight jump $2m$.
\end{proposition}

\begin{proof}
We construct the two finite quotients in the prescribed type, identify
their harmonic maps, and compute the defect and the filtrations on the
invariant summands.

\emph{The lifting obstruction and the Betti quotient.}
Write $\rho:\widetilde G=T_0\times\prod_\nu G_\nu\to G$ for the isogeny,
$f=(1,(z_\nu))$, and $\Gamma=H^1(C,F_0)$. Choose oriented surface
generators with boundary word $\delta=\prod_{j=1}^g[\alpha_j,\beta_j]$.
Over the representation scheme, lifting the $2g$ holonomies
along $\rho$ gives the restriction of the finite \'etale
$F_0^{2g}$-torsor $\widetilde G^{2g}\to G^{2g}$. Evaluated on the
lifts, $\delta$ takes values in $F_0$ with torus coordinate one.
Central twists and conjugation preserve its value. Its
values give open and closed loci on the character variety.

These values record the entire flat topological type. Indeed,
$\pi_1(G)$ is the kernel of the covering
$\Lie T_0\times\prod_\nu G_\nu\to G$. An element of this kernel is
torsion exactly when its vector coordinate is zero. Projection identifies
these elements with $F_0\cap(\{1\}\times\prod_\nu G_\nu)$. The obstruction to extending a
trivialization across the two-cell of $C$ is the lifted boundary word,
whose value in this kernel is $(0,(z_\nu))$. Every such value occurs.
In a compact form of each $G_\nu$ take a maximal torus of rank $r_\nu$
containing $z_\nu$ and a representative $\dot w$ of a Coxeter element
$w=s_1\cdots s_{r_\nu}$. On the real Lie algebra of the torus,
\[
 1-w=\sum_{j=1}^{r_\nu} s_1\cdots s_{j-1}(1-s_j).
\]
The image lines of the summands are spanned by the transformed simple
coroots, unitriangular in the simple coroot basis. A vector fixed by $w$
is thus fixed by all $s_j$ and is zero. The torus map
$v\mapsto v\,w(v)^{-1}$ is surjective, so $[v,\dot w]=z_\nu$ for
some $v$. Use these compact pairs on one handle and identities on the
others.

Over $f$ the space of lifted tuples is the product of $T_0^{2g}$
and the scalar word fibers. Taking conjugation invariants factor by
factor commutes with taking invariants under $\Gamma=F_0^{2g}$.
In the opposite order one first recovers the $G$-tuples in the prescribed
type and then takes their conjugation quotient.
Consequently the map
\[
 q_{\mathrm B}:Y_{\mathrm B}
     =T_0^{2g}\times\prod_\nu B_{z_\nu}\longrightarrow\Bet
\]
is the finite orbit quotient. The action multiplies each handle lift
using all the projections of its entry of $F_0$.

\emph{Higgs lifts and the finite quotient in families.}
Put $N=\operatorname{ord}(f)$ and let $\mathcal G_N$ be the gerbe of
$N$th roots of the line bundle $\mathcal O_C(p)$. In the circle bundle
of this degree-one line bundle the lifted surface word is the fiber
generator, with the chosen orientation. The root gerbe takes the quotient
of that fiber group by $N\mathbb Z$. Thus the lifted word on
$\mathcal G_N$ is $\delta=\tau$, with $\tau$ the marked central generator of order
$N$. Consider semiharmonic $\widetilde G$-Higgs bundles with inertia
$\tau\mapsto f$. The torus factor has trivial inertia and its rational
degrees vanish, so it descends to $C$ with degree zero.
For $n_\nu=\operatorname{ord}(z_\nu)$
the map of root gerbes $\mathcal G_N\to\mathcal G_{n_\nu}$ sends a
root line $M$ to $M^{N/n_\nu}$ and preserves the marking of the
surface word. Its relative inertia
$\mu_{N/n_\nu}$ acts trivially in the $\nu$th factor. Descent on
neutralizing charts gives precisely the bundles on $\mathcal G_{n_\nu}$
with the marked inertia $z_\nu$. The Higgs fields descend too, since
the canonical bundle on each gerbe is pulled back from $C$. This includes
$n_\nu=1$ and $N=1$.

After extension by $\rho$ the entire inertia acts trivially. Descent to
$C$ therefore gives an algebraic morphism
\[
 q_{\mathrm D}:Y_{\mathrm D}
     =(J(T_0)\times V(T_0))\times\prod_\nu X_{z_\nu}
       \longrightarrow\Dol .
\]
Semistability is preserved in both directions under a finite central
isogeny. Parabolic reductions correspond via the isomorphisms of flag
varieties, and a positive power of each testing character kills the
kernel, so the degree inequalities agree. Rational characteristic
classes correspond since $BF_0$ has trivial positive rational
cohomology. On the gerbe these tests can be made on a finite \'etale
curve cover with a root line. Indeed a cyclic cover of $C$ of degree $N$
exists for $g\geq1$, and the pulled-back degree-$N$ line has an $N$th
root by divisibility of the degree-zero Picard variety.
A destabilizing reduction pulls back along a finite \'etale cover.
Conversely, if a pullback is unstable, its Harder--Narasimhan reduction
on a Galois refinement is invariant by uniqueness and descends. Trace
gives injectivity of pullback on rational characteristic classes.

For a family of $G$-Higgs bundles of this type over $C\times U$, let
$\mathcal L$ be its $F_0$-gerbe of local lifts of the underlying bundle.
The differential $d\rho$ lifts the Higgs field uniquely. A lift on
$\mathcal G_N\times U$ with the prescribed inertia is an equivalence
of $\mathcal L$ with the pushout of that root gerbe along $\tau\mapsto f$.
On local objects such an equivalence assigns a lift with its descent
isomorphisms. On each geometric fiber the class of $\mathcal L$ in
$H^2_{\mathrm{\acute et}}(C,F_0)\simeq F_0$ is the image of the clutching
class, namely $f$. The pushed-out gerbe has the same class because
$\mathcal O_C(p)$ has degree one and its marked inertia maps to $f$.
For $\pi_U:C\times U\to U$, the sheaf associated to the presheaf
$U'\mapsto H^j_{\mathrm{\acute et}}(C\times U',F_0)$ is
$R^j\pi_{U*}F_0$. Proposition~\ref{prop:proper-base-change} identifies
it with the constant sheaf of fiber cohomology. In degree two this
gives equality of the two gerbe classes \'etale locally on $U$, hence the
desired lifts. Two lifts with identified image differ by an $F_0$-torsor.
Their inertia actions agree, so this torsor descends to $C\times U$. In
degree one the same argument identifies that torsor, locally on $U$, with a fixed member
of $\Gamma$.

It follows by \'etale descent that a $\Gamma$-invariant map from the
upstairs moduli to an algebraic space descends uniquely to the
downstairs moduli. Indeed it has the same value on any two local lifts,
and their automorphisms act trivially on maps to an algebraic space.
By the universal property of the coarse spaces this identifies
$\Dol=Y_{\mathrm D}/\Gamma$. Thus $q_{\mathrm D}$ is finite, including
at points with a twist stabilizer.

\emph{The harmonic identification.}
On $\mathcal G_N$ the local harmonic operators for a product of groups
are the products of the factor operators. They pull back on neutralizing
charts and commute with extension by $\rho$
(Proposition~\ref{prop:harmonic-gerbe}). A trivial-inertia local system
descends to $C$, where its holonomies are the $\rho$-images of the lifted
generators. A twist by an $F_0$-torsor has finite unitary holonomy and
zero Higgs field. The product harmonic homeomorphism is consequently
$\Gamma$-equivariant and satisfies
\[
 \Psi\, q_{\mathrm D}
   = q_{\mathrm B}\bigl(\Psi_{T_0}\times\prod_\nu\Psi_\nu\bigr),
\]
where $\Psi_\nu:X_{z_\nu}\to B_{z_\nu}$ and $\Psi_{T_0}$ are the
factor comparisons. The identification of the invariant intersection
complex in Lemma~\ref{lem:components-finite-summand} is normalized by
pulling back constants. By Proposition~\ref{prop:intersection-invariance}
the square transports the rational intersection complexes and their
averaging projectors. The two smooth covering loci meet after transport
in a dense open in the classical topology. There both inclusions send
$1$ to $1$ on every sheet. On each irreducible support the middle
extension of the rank-one constant system has scalar endomorphisms, so the inclusions agree on
the invariant intersection cohomologies.

\emph{The defect of the product Hitchin map.}
The invariant polynomials for $\widetilde G$ and $G$ agree under
$d\rho$. Inertia is central on each factor and acts trivially on its
adjoint bundle. Thus the Higgs invariants take values in the ordinary
powers of $K_C$, and the identification of $\Hit$ with the product of
factor bases takes $h q_{\mathrm D}$ to the product of the factor
Hitchin maps $h_i$. The group $\Gamma$ acts over this base.
Proposition~\ref{prop:ordinary-projectivity} gives projectivity of $h$.
Its composite with $q_{\mathrm D}$ is projective, and fixing a point in
every other factor gives projectivity of each $h_i$.

The map
\[
 Y_{\mathrm D}\times_{\Hit}Y_{\mathrm D}
       \longrightarrow \Dol\times_{\Hit}\Dol
\]
is finite surjective, since lifts of two points over the same base
point still have the same Higgs invariants. Dimensions are preserved
both here and on the sources of the Hitchin maps. The upstairs relative
square is the product of the factor relative squares, giving
$d_h=\sum_i d_{h_i}$. In particular, for $g\geq2$ the same finite
quotient for $G_\nu\to G_\nu/Z(G_\nu)$ takes $X_{z_\nu}$ onto the
ordinary adjoint component over the identical base. With
$R_\nu=(g-1)\dim G_\nu$, Proposition~\ref{prop:positive-twist}
for $K_C$ gives total dimension $2R_\nu$ and fibers of dimension
$R_\nu$ there \cite[Propositions~3.27(ii) and~3.28(i)]{decataldo2025}.
Its relative square has dimension $3R_\nu$, so $d_{h_\nu}=R_\nu$.
The torus contributes $g\dim T_0$ by
Lemma~\ref{lem:components-torus-projection}.

\emph{Convolution on the invariant summands.}
Write $Z_i^{\mathrm D},Z_i^{\mathrm B}$ for the Higgs and Betti spaces of
the factors, including the torus. Lemma~\ref{lem:components-intersection-kunneth}
identifies the intersection complex on each product of irreducible
components with the exterior product of their intersection complexes.

Set $K_i=(Rh_{i*}\IC_{Z_i^{\mathrm D}})[-d_{h_i}]$, so that
truncation at $k$ computes the normalized filtration on that factor.
Proper K\"unneth and additivity of the defects identify the corresponding
product complex with $\boxtimes_i K_i$. By
Proposition~\ref{prop:projective-hodge} each $K_i$ splits into its
perverse cohomology sheaves shifted to their degrees. External products
of perverse sheaves are perverse by the product support and cosupport
inequalities. A tensor term from degrees $j_i$ is therefore retained
by truncation at $k$ exactly when $\sum_i j_i\leq k$. Under K\"unneth
this gives the convolution of the factor image filtrations, independently
of the chosen splittings.

For each finite quotient Lemma~\ref{lem:components-finite-summand}
identifies the downstairs intersection complex with the averaging
summand of the upstairs direct image, taking the sum over the components
above each irreducible component. Perverse truncation and the image on
hypercohomology commute with this projector. On the Betti side it is a
Hodge projector. By Lemma~\ref{lem:components-intersection-kunneth} the
Betti cross product identifies each multidegree summand with its tensor
product mixed Hodge structure, whose weight filtration is the convolution
of the factor weights. Thus in degree $m$ the
two subspaces identify with
\[
 \begin{aligned}
 P_k\IH^m(\Dol)&\simeq
 \left(\bigoplus_{\sum_i m_i=m}\ \sum_{\sum_i k_i\leq k}
       \bigotimes_i P_{k_i}\IH^{m_i}(Z_i^{\mathrm D})\right)^\Gamma,\\
 W_\ell\IH^m(\Bet)&\simeq
 \left(\bigoplus_{\sum_i m_i=m}\ \sum_{\sum_i \ell_i\leq\ell}
       \bigotimes_i W_{\ell_i}\IH^{m_i}(Z_i^{\mathrm B})\right)^\Gamma .
 \end{aligned}
\]
Naturality of external products in the harmonic square makes $\Psi^*$
the restriction of the tensor product of the factor comparisons.
Lemma~\ref{lem:components-torus-projection} with $\beta=\id$ gives the
torus jumps at $m$ and $2m$, respectively.
\end{proof}

In particular, if $W_{2a}$ and $W_{2a+1}$ both pull back to $P_a$ in
every factor, each tensor term can use the even weight indices $2k_i$.
The cutoffs $2k$ and $2k+1$ then both retain exactly the terms with
$\sum_i k_i\leq k$, also after taking $\Gamma$-invariants.

\section{The intersection-cohomology comparison}\label{sec:10-comparison}

We work in a fixed flat type, with \(P\) normalized by the Hitchin defect
\(d_h\) of that component. In genus at least two the comparison descends
from the torus and simple factors of a central cover. Its description on
a projective compactification uses the following weight formula of
Saito \cite[Theorems~2.14 and~3.21, formulas (4.2.11)--(4.2.12) and (4.5.1)--(4.5.2)]{saito1990}.

\begin{proposition}\label{prop:projective-weights}
Let $j:B\hookrightarrow\overline B$ be an affine open immersion of complex varieties with $\overline B$ projective, and let $E$ be a mixed Hodge module on $B$. Then $j_*E$ is a mixed Hodge module. For all $a,t\in\mathbb Z$, the image of $H^t(\overline B,W_a j_*E)$ in $H^t(B,E)$ is $W_{a+t}H^t(B,E)$.
\end{proposition}

Here the cutoff \(W_a\) is taken on the extension \(j_*E\) in
\(\MHM(\overline B)\). For fixed \(a,t\), its image in cohomology depends
only on \(B\) and \(E\).

\begin{theorem}\label{thm:main}
Let $C$ be a smooth projective connected complex curve and let $G$ be a connected complex reductive group. In each flat topological type, for every $m,k\in\mathbb Z$,
\[
 P_k\IH^m(\Dol)=\Psi^*W_{2k}\IH^m(\Bet)
                 =\Psi^*W_{2k+1}\IH^m(\Bet).
\]
\end{theorem}

\begin{proof}
In genera zero and one, Proposition~\ref{prop:small-genus} gives zero for
each of the three subspaces when \(k<m\) and all of \(\IH^m(\Dol)\) when
\(k\geq m\). Suppose \(g\geq2\). We compare the filtrations on the factors
of a central isogeny and then pass to invariants in their tensor product.

\emph{Comparison on the factors.}
Let \(T_0=Z(G)^\circ\) and write \(\prod_{\nu=1}^s G_\nu\) for the simply
connected cover of \([G,G]\), decomposed into simple factors. Multiplication
gives a central isogeny \(T_0\times\prod_{\nu=1}^s G_\nu\to G\) with
finite kernel \(F_0\). For a representation in our component, lift the
holonomies of the surface generators through this isogeny. The product
of their commutators lies in \(F_0\) and has torus coordinate \(1\).
Since \(F_0\) is central, this product is independent of the lifts.
Write \((1,(z_\nu))\) for the resulting obstruction. On the full intersection cohomology of
each scalar pair \((X_{z_\nu},B_{z_\nu})\), Theorem~\ref{thm:common-lowering}
identifies \(P_a\) with both \(\Psi^*W_{2a}\) and \(\Psi^*W_{2a+1}\) for
every \(a\). On the torus factor Proposition~\ref{prop:central-descent}
places degree \(m_0\) at perversity \(m_0\) and weight \(2m_0\), giving
the same two equalities.

\emph{Descent to the chosen component.}
Fix a multidegree \(m_0+\cdots+m_s=m\), numbering the torus factor by
\(0\). Let \(V_\nu\) be the degree-\(m_\nu\) intersection cohomology of
factor \(\nu\), identifying the two sides by harmonic pullback. On this
space \(W_jV_\nu=P_{\lfloor j/2\rfloor}V_\nu\). If
\(\sum_\nu j_\nu\leq 2k+1\), then
\(\sum_\nu\lfloor j_\nu/2\rfloor\leq k\). Conversely, if
\(\sum_\nu a_\nu\leq k\), the indices \(j_\nu=2a_\nu\) have sum at most
\(2k\). Thus the convolution filtrations satisfy
\[
 W_{2k+1}\!\left(\bigotimes_{\nu=0}^s V_\nu\right)
 \ \subseteq\
 \sum_{a_0+\cdots+a_s\leq k}\ \bigotimes_{\nu=0}^s P_{a_\nu}V_\nu
 \ \subseteq\
 W_{2k}\!\left(\bigotimes_{\nu=0}^s V_\nu\right).
\]
The middle term is the perverse step \(P_k\), and both inclusions are
equalities since \(W\) is increasing. By Proposition~\ref{prop:central-descent},
summing over the multidegrees and taking \(H^1(C,F_0)\)-invariants gives
the filtration steps on the chosen component. The tensor product of the
factor pullbacks induces \(\Psi^*\) there.
\end{proof}

The odd weight gradeds of \(\IH^m(\Bet)\) therefore vanish. This accounts
for the two consecutive cutoffs in the compactified description.

\begin{corollary}\label{cor:compactified-images}
Let $g\geq2$ and fix a flat component with $\dim\Bet=2d$ and $d_h=d$. Choose an affine open immersion $j:\Bet\hookrightarrow\overline B$ with $\overline B$ projective, and put $E=\IC_{\Bet}(d)$ in $\MHM(\Bet)$. For every $m,k$, the harmonic image of $P_k\IH^m(\Dol)(d)$ in $\IH^m(\Bet)(d)$ equals the image of
\[
 H^{m-2d}\bigl(\overline B,W_a(j_*E)\bigr)\longrightarrow
                  \IH^m(\Bet)(d)
\]
both for $a=2k-m$ and for $a=2k+1-m$.
\end{corollary}

\begin{proof}
Since \(d_h=d\), the truncation defining \(P_k\) on \(Rh_*\IC_{\Dol}\)
is \(\ptau_{\leq k-d}\). On the Betti side put \(t=m-2d\). The normalization
\(I_{\Bet}=\IC_{\Bet}[-2d]\) gives the identifications
\[
 H^t(\overline B,j_*E)=H^t(\Bet,E)=\IH^m(\Bet)(d)
\]
of mixed Hodge structures. By Proposition~\ref{prop:projective-weights}
the image in the corollary is \(W_{a+t}\bigl(\IH^m(\Bet)(d)\bigr)\).
The Tate factor \(\QQ(d)\) has weight \(-2d\), which takes the weight
\(2d\) of \(\IC_{\Bet}\) to zero. On cohomology this twist gives
\[
 W_{a+t}\bigl(\IH^m(\Bet)(d)\bigr)
 =\bigl(W_{a+t+2d}\IH^m(\Bet)\bigr)(d)
 =\bigl(W_{a+m}\IH^m(\Bet)\bigr)(d).
\]
At \(a=2k-m\) and \(a=2k+1-m\) the untwisted bounds are \(2k\) and
\(2k+1\), respectively. By Theorem~\ref{thm:main} the pullback
\(\Psi^*\otimes\id_{\QQ(d)}\) carries both images onto
\(\bigl(P_k\IH^m(\Dol)\bigr)(d)\).
\end{proof}

\appendix
\section{Details of the use of generative AI}\label{app:ai}

This manuscript was produced by the Pharos project \texttt{piwi-reductive}.
Pharos is built on Rethlas~\cite{Ju+26}. The project recorded separately
the mathematical target, the expert's guidance, the accepted proof
dependencies and the review of the assembled manuscript.

\subsection{How the system was run}\label{app:ai-run}

The project was initialized on 22 November 2026 at 07:01:10 UTC. The
first research run began at 07:06:38 UTC. The main agent used
\texttt{gpt-6.2-astra} at the \texttt{ultra} reasoning setting.
Seven proof workers used the same model, four at \texttt{max} and three
at \texttt{xhigh}. Separate model sessions provided exploratory reading
and proof audits. A verifier using \texttt{gpt-6.2-astra} at
\texttt{max} evaluated proof submissions before they entered the
project's graph of accepted results.

The verifier accepted the exact target at 12:18:56 UTC, approximately
five hours and twelve minutes after launch. Its dependency graph contains
45 results, with eight results on a longest chain. The same run produced
a separate proof of the scalar lowering theorem. The eight technical
manuscript sections then underwent individual review. A whole-paper
review required explicit marked-interval gluing, earlier placement of
the fixed-curve determinant identity and a family comparison along the
full lifted coroot loop. The revised whole-paper review passed on
22 November 2026. These reviews were automated. No human referee or
proof-assistant certification is recorded for this manuscript.

\subsection{The problem as posed}\label{app:ai-problem}

The following is the wording of the project question. The two references
to the supplied conversations are printed by their link captions.

\begin{Verbatim}[breaklines,breakanywhere,breakautoindent=false,breakindent=0pt,breaksymbolleft={},fontsize=\footnotesize]
# PI=WI for connected complex reductive groups

Prove the intersection-cohomology \(PI=WI\) conjecture for the untwisted coarse moduli spaces of a smooth projective complex curve \(C\) and a connected complex reductive group \(G\).

Let (M_B=\operatorname{Hom}(\pi_1\(C\),G)/\!/G) be the character variety and \(M_{\mathrm{Dol}}\) the corresponding coarse moduli space of polystable \(G\)-Higgs bundles in the topological types matched by nonabelian Hodge theory. Let \(\Psi:M_{\mathrm{Dol}}\to M_B\) be the nonabelian Hodge homeomorphism and \(h:M_{\mathrm{Dol}}\to\mathcal A_G\) the Hitchin map. With rational coefficients, establish in each degree \(m\) and at every filtration index \(k\)
$$
P_k IH^m(M_{\mathrm{Dol}};\mathbf Q)
=\Psi^* W_{2k} IH^m(M_B;\mathbf Q)
=\Psi^* W_{2k+1} IH^m(M_B;\mathbf Q).
$$
Here \(P\) is the normalized perverse Leray filtration for (h) with intersection-complex coefficients, and \(W\) is the mixed Hodge weight filtration of the Betti intersection cohomology.

The formulation comes from the first shared conversation. The even and odd weight indexing and the proposed filtered comparison are discussed in the second shared conversation. The conversations provide research context for this goal.
\end{Verbatim}

\subsection{Guidance given during the run}\label{app:ai-guidance}

The launch record of 21 November 2026 includes the following instruction.
\begin{quote}
First run is 10 hours.
\end{quote}
The proof workers were stopped after the target was accepted, within that
limit.

The launch record also transcribes the following question from the
second supplied discussion.
\begin{quote}
For the PI=WI conjecture, what approach can be used to deduce the final comparison besides cameral cover and cocharacter induction? I am considering a structure like mixed hodge module containing multiple filtrations where non-abelian Hodge will interchange two of them.
\end{quote}
The investigation used this question to formulate comparisons in terms of
actual filtered images. Corollary~\ref{cor:compactified-images} describes
the Hitchin step on coarse intersection cohomology as an image from the
weight filtration of a compactified Betti mixed Hodge module.

\end{document}